\documentclass[10pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools,booktabs,enumitem}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={Equivariant Stringy Defects of Quasihomogeneous Hypersurface Singularities},
  pdfauthor={Taejun Kim},
  pdfsubject={Algebraic geometry},
  pdfkeywords={stringy E-function, intersection cohomology, quasihomogeneous hypersurfaces, finite monodromy, motivic integration, Deligne-Mumford stacks}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Hst}{\mathsf{H}_{\mathrm{st}}}
\newcommand{\IH}{\mathsf{IH}}
\newcommand{\Hd}{\mathsf{H}}
\newcommand{\hst}{h_{\mathrm{st}}}
\newcommand{\Est}{E_{\mathrm{st}}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAf}{\mathbb{A}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\LL}{\mathbb{L}}
\newcommand{\pair}[2]{\langle #1,#2\rangle_G}
\newcommand{\pairH}[3]{\langle #1,#2\rangle_{#3}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\Fitt}{\operatorname{Fitt}}
\newcommand{\age}{\operatorname{age}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\id}{\mathrm{id}}

\newcommand{\coker}{\operatorname{coker}}

\title[Equivariant stringy defects]{Equivariant Stringy Defects of
Quasihomogeneous Hypersurface Singularities}
\author{Taejun Kim}
\date{December 2026}

\begin{document}

\begin{abstract}
A finite symmetry of a hypersurface singularity can reveal a pole that
disappears on taking dimensions. We compute the difference between the
local stringy contribution and the intersection cohomology stalk as a
signed Hodge character for isolated canonical quasihomogeneous
hypersurfaces of dimension at least three. The finite linear group
commutes with the positive grading and may act on the equation by a
character. Free cyclic quotients recover the full character from the
weighted Jacobian ring and the inertia strata of the weighted blowup.
The log discrepancy gives a common denominator before cancellation.
The primitive stalk term is the monodromy-invariant part of reduced
rational Milnor cohomology up to Tate twist. We use the formula to
test polynomiality for projective free isotrivial quotients.
\end{abstract}
\maketitle

\section{Introduction}

Consider the threefold node $z_1^2+z_2^2+z_3^2+z_4^2=0$.
Its local stringy contribution and its intersection cohomology stalk
have the same signed Hodge polynomial $1+t$, where $t=uv$.
The reflection $g$ changing the sign of $z_1$ exchanges the rulings
of the exceptional quadric. For $C_2=\langle g\rangle$ with sign
character $\varepsilon$, the difference becomes
\[
 \Delta_{\mathrm{loc}}^{C_2}
 =\frac{t^2}{1+t}(\one-\varepsilon).
\]
Its value at the identity is zero, but its trace at $g$ has a pole at
$t=-1$. The Milnor monodromy acts trivially on the middle cohomology
of the affine Milnor fibre in this example
(Remark~\ref{rem:monodromy-discrepancy-distinction}).
Which data determine the difference as a character, and when can the
pole survive in a projective family?

\subsection*{The local formula}
Let $x$ be an isolated singular point of a complex quasi-projective
Gorenstein variety $X$ of dimension $n=r-1\ge3$. Suppose a finite
group $G$ fixes $x$ and the germ is analytically $G$-equivariantly
isomorphic to $\{f=0\}\subset\AAf^r$ at the origin. Here $f$ has degree
$d$ for primitive positive weights $w_i$, and the linear action of $G$
commutes with the grading, with $f(gz)=\chi_f(g)f(z)$. We assume
$A=\sum_i w_i-d>0$, exactly the canonical range
(Proposition~\ref{prop:general-r-canon}).

Write $S_x^G$ for the signed stringy contribution supported at $x$
and $I_x^G$ for the signed Hodge polynomial of the intersection complex
stalk, normalized in degree zero on the smooth locus. Our convention
is $\Hd(V;u,v)=E(V;-u,-v)$, with right actions by pullback.
Let $D_\ast=\{f=0\}\subset\PP(w)$, and write $B^G$ for the Hodge
character of its primitive middle cohomology. For $k\ge1$ put $[k]_t=1+t+\cdots+t^{k-1}$.

Theorem~\ref{thm:general-r-defect} computes $S_x^G-I_x^G$ by combining
the identities
\[
 \begin{aligned}
 I_x^G &= \one_G+B^G,\\
 [A]_t S_x^G &= [r-1]_t\one_G+B^G+
   \sum_{\alpha\in\mathcal A_{\mathrm{all}}}
   t^{\kappa(\alpha)}\Hd^G(Z_{I(\alpha)};u,v).
 \end{aligned}
\]
Here $\alpha\in(0,1)$ runs over fractions for which some $\alpha w_i$
is integral. The locus $Z_{I(\alpha)}$ is cut out on $D_\ast$ by
retaining just the coordinates with integral $\alpha w_i$.
The shift $\kappa(\alpha)$ is the positive integer in
\eqref{eq:kappa-def}. The weighted Jacobian ring computes $B^G$ with
a determinant and a power of $\chi_f$ in each bidegree. In particular,
the factor $[A]_t$ clears the denominator of
$\Delta_{\mathrm{loc}}^G=S_x^G-I_x^G$. Cancellation depends on the
character value. The cleared numerator has zero constant term and
satisfies the duality~\eqref{eq:M-pd}.

\subsection*{Relation to earlier work}
Batyrev introduced the stringy $E$-function~\cite{bat98}.
Schepers computed ordinary contributions for simple singularities
and studied strictly canonical nondegenerate singularities
\cite{ade,strict}. For Brieskorn singularities the denominator bound
$[A]_t$ already occurs in Schepers and Veys~\cite[Corollary~4.4]{schep}.
Le\'on-Cardenal, Mart\'in-Morales, Veys and Viu-Sos~\cite{lmvv20}
developed motivic zeta functions on $\QQ$-Gorenstein varieties.
Chen, Shi and Zuo~\cite{csz24} use embedded $\QQ$-resolutions to compute
ordinary stringy $E$-functions, including the semi-quasihomogeneous case.

Stapledon defines an equivariant stringy invariant and discusses
resolution independence in~\cite[Definition~5.1 and Remark~5.4]{sta}. Our contribution is the explicit
$R(G)$-valued local difference above, including its semi-invariant
residue twists, and a way to recover it from ordinary supported
invariants. We require neither Newton nondegeneracy nor a crepant
resolution. The Berglund--H\"ubsch--Krawitz mirror construction pairs
an invertible potential and its transpose using dual groups
\cite{krawitz}. Here the two terms are attached to the same germ,
and $G$ can be nonabelian. The questions about purity of partial
complements in~\cite{kimpc} and reduced denominators of symmetric
powers in~\cite{kimsp} concern different global constructions.
Our global application tests cancellation on free diagonal quotients.

\subsection*{Proof and applications}
Section~\ref{sec:descent-recovery} tests a character on free cyclic
covers built from an elliptic curve and powers of a Fermat curve.
Their traces give an invertible Vandermonde system. This proves
independence of the total supported character among orbit-disjoint
equivariant log resolutions.
Section~\ref{sec:qh-models} describes the grading stabilizers.
In Section~\ref{sec:stack-descent}, the scheme calculation of
Lemma~\ref{lem:formal-descent} uses the Jacobian ideal and
Denef--Loeser integration~\cite{dl99} to pass to the affine model.
Proposition~\ref{prop:stack-integral} compares the descended log pairs
in Yasuda's semiring~\cite{yas} and extracts signed Hodge coefficients.
Weighted residues~\cite{steen77,cox} and mixed Hodge modules~\cite{saito90}
then identify the stalk.

Section~\ref{sec:milnor-ade} distinguishes the action of the base
group from weighted Milnor monodromy. The invariant part of rational
Milnor cohomology gives the primitive term up to twist. The examples
$D_5,D_6,E_7$ test the relation between a primitive fifth-root
eigenvalue and a factor $\Phi_5(t)$ in the reduced denominator.
Section~\ref{sec:bands} pairs each local defect with the base-cover
character and tests polynomiality after summing over singular orbits.
Section~\ref{sec:dim3-weights} gives the ordinary weight dependence and
counts the shifts of threefold curve sectors.

\section{Equivariant stringy invariants, free descent, and character recovery}
\label{sec:descent-recovery}

\subsection{Signed Hodge--Deligne characters and orbit-disjoint resolutions}

All varieties and Deligne--Mumford (DM) stacks are defined over $\CC$.
Put $t := uv$, $[k]_t := 1 + t + \cdots + t^{k-1}$ for $k \ge 1$, and
$[0]_t := 0$. For a separated complex algebraic variety $V$, define the
\emph{signed Hodge--Deligne polynomial}
\[
 \Hd(V;u,v) := E(V;-u,-v)
 = \sum_{p,q\ge 0} \left[\sum_{i\ge 0}(-1)^{i+p+q}
   h^{p,q}\bigl(H_c^i(V;\CC)\bigr)\right] u^p v^q.
\]
Here $h^{p,q}(H_c^i(V;\CC)) = \dim_\CC \operatorname{Gr}_F^p
\operatorname{Gr}^W_{p+q} H_c^i(V;\CC)$. For $\AAf^1$ we have
$\Hd(\AAf^1;u,v) = uv = t$, and for a smooth projective variety or
quasi-smooth projective orbifold ($V$-manifold) $V$, purity of
$H^i(V;\CC) = H_c^i(V;\CC)$ forces $p+q = i$, so
$\Hd(V;u,v) = \sum_{p,q} h^{p,q}(V) u^p v^q$ has nonnegative
coefficients.

When a finite group $G$ acts algebraically on the left on $V$, pullback
$a \cdot g := g^*a$ makes each graded piece
$\operatorname{Gr}_F^p\operatorname{Gr}^W_{p+q} H_c^i(V;\CC)$ a finite-dimensional
complex \emph{right} $G$-representation (and likewise on polynomials,
$(P \cdot g)(x) = P(g\cdot x)$). We write $\Hd^G(V;u,v) \in R(G)[u,v]$
for the resulting virtual right character polynomial, where $R(G)$ is the
ring of virtual complex right representations of $G$ and $\one_G \in R(G)$
is the trivial character. Define the symmetric $\ZZ$-bilinear pairing
\[
 \pair{V}{W} := \dim_\CC (V \otimes_\CC W)^G
 = \frac{1}{|G|} \sum_{g \in G} \chi_V(g)\,\chi_W(g),
\]
extended bilinearly to polynomials and rational functions with
coefficients in $R(G)$ (characters are multiplied at the same group
element and averaged over $G$). For a $G$-stable constructible subset,
extend $\Hd^G$ by summing over a finite partition into invariant locally
closed subvarieties. Such partitions exist by successively taking the
open part in the closure, and equivariant additivity and common refinement
give independence of the partition.

If $V$ is a smooth projective $G$-variety
or quasi-smooth projective $G$-orbifold of pure dimension $d$,
complex conjugation gives an antilinear
$G$-equivariant isomorphism $H^{p,q}(V)\to H^{q,p}(V)$, so $\overline{\Hd^G(V;u,v)} = \Hd^G(V;v,u)$ (where
overline replaces each representation by its dual/conjugate character).
Holomorphic automorphisms preserve complex orientations and may permute
the connected components. Thus $H^{2d}(V;\QQ)$ is the permutation
representation on $\pi_0(V)$ twisted by $(-d)$. Cup product followed by
the invariant sum of component traces $H^{2d}(V;\QQ)\to\QQ(-d)$
is perfect by componentwise Poincar\'e duality. The resulting pairing
$H^{p,q}(V) \otimes H^{d-p,d-q}(V) \to \one_G$
yields $H^{d-p,d-q}(V) \cong (H^{p,q}(V))^\vee \cong \overline{H^{p,q}(V)}
\cong H^{q,p}(V)$, which gives \emph{equivariant Poincar\'e duality}
\begin{equation}
 t^{\dim V}\Hd^G(V;v^{-1},u^{-1}) = \Hd^G(V;u,v)
 \qquad \text{in } R(G)[u,v].
 \label{eq:equiv-pd}
\end{equation}

Let $X$ be a quasi-projective $G$-variety and let $W_0 \subset X$ be a
$G$-stable constructible subset such that $X$ is Gorenstein with at worst
canonical singularities on some $G$-stable Zariski open neighborhood
$U \subset X$ of $W_0$ (for example, $U = X$ when $X$ is globally
Gorenstein canonical). We take log resolutions with quasi-projective
source throughout. By functorial resolution of singularities over
$\CC$, $U$ admits a projective $G$-equivariant log resolution
$h \colon \widetilde{X} \to U$ that is an isomorphism over
$U_{\mathrm{reg}}$ and has a simple normal crossings (snc) exceptional
divisor $E$. We say $h$ is \emph{orbit-disjoint} if distinct irreducible
components of $E$ lying in the same $G$-orbit are disjoint. Any
$G$-equivariant log resolution can be refined to an orbit-disjoint one by
\emph{barycentric subdivision}. Let $m$ be the maximum number of
irreducible components of $E$ meeting at any point, and for
$k = m, m-1, \dots, 2$ successively blow up the disjoint union of the
smooth $k$-fold intersections of the strict transforms of the original
components. At step $k$, each connected component of the blowup centre is
a smooth subvariety indexed by a $k$-element subset of original
components (together with its connected-component label). Distinct
connected components of the centre are disjoint, and two final snc
components intersect only when their index sets are strictly nested.
Because $G$-translates have the same index-set size (and distinct
connected components with the same index set are already disjoint),
distinct components in the same $G$-orbit are disjoint. The refinement
remains an isomorphism over $U_{\mathrm{reg}}$.

On an orbit-disjoint $G$-equivariant log resolution $h \colon
\widetilde{X} \to U$, index the $G$-orbits of irreducible components of
$E$ by $a$, let $D_a$ be the disjoint union of the components in orbit
$a$, and let $b_a \in \ZZ_{\ge 0}$ be their common discrepancy (nonnegative
because $U$ is Gorenstein canonical). For each subset $J$ of orbit
indices (including $J = \emptyset$), put
\[
 D_J^\circ := \bigcap_{a \in J} D_a \setminus \bigcup_{a \notin J} D_a,
\]
with $D_\emptyset^\circ := \widetilde{X} \setminus E$ and empty product
equal to $1$. Define
\begin{equation}
 \Hst^G(X;W_0)_h := \sum_J
 \Hd^G\bigl(D_J^\circ \cap h^{-1}(W_0); u,v\bigr)
 \prod_{a \in J} [b_a + 1]_t^{-1}
 \in R(G)[u,v]\bigl[\{[b_a+1]_t^{-1}\}\bigr].
 \label{eq:hst-def}
\end{equation}
Notice that~\eqref{eq:hst-def} depends only on $h^{-1}(W_0)$ and the
discrepancies along components meeting it, hence is unchanged upon
shrinking $U$ around $W_0$ (in particular, if $X$ is globally canonical,
we take $U = X$). We write $\Hst^G(X)_h$ when $W_0 = U = X$. This agrees with the signed
specialization of Stapledon~\cite[Definition~5.1]{sta} restricted to
$W_0$. Indeed, if $E_K^\circ$ is a nonempty open stratum indexed by a set $K$ of
individual components of $E$, then orbit-disjointness implies that any
$g \in G$ stabilizing $E_K^\circ$ fixes every component in $K$
individually (every cycle has length $1$), while strata moved by $g$
contribute zero to its trace.

Write $\IH^G(X;u,v)$ for the signed Hodge character of compactly
supported intersection cohomology. We normalize the middle-perversity
intersection complex to degree zero on $X_{\mathrm{reg}}$. For projective
$X$, purity makes the coefficients actual representations of $G$.

\subsection{Free descent, Vandermonde character recovery, and resolution independence}

\begin{proposition}[Free descent]
\label{prop:free-descent}
Let $X$ be a quasi-projective Gorenstein canonical $G$-variety, let
$W_0 \subset X$ be a $G$-stable constructible subset, and let
$h \colon \widetilde{X} \to X$ be an orbit-disjoint $G$-equivariant log
resolution. Let $T \to S = T/G$ be a connected finite \'etale Galois
$G$-cover of smooth projective varieties, and set $Y := (T \times X)/G$
and $W := (T \times W_0)/G$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The descended morphism $\bar{h} \colon \widetilde{Y} :=
(T \times \widetilde{X})/G \to Y$ is a log resolution whose exceptional
divisors $\overline{D}_a := (T \times D_a)/G$ are smooth, irreducible,
and simple normal crossings with discrepancies $b_a$.
\item The ordinary supported signed stringy invariant of $(Y;W)$ satisfies
\begin{equation}
 \Hst(Y;W;u,v) := \Est(Y;W;-u,-v)
 = \pair{\Hd^G(T;u,v)}{\Hst^G(X;W_0;u,v)_h}.
 \label{eq:free-descent}
\end{equation}
\item For every subgroup $H \le G$, $h$ remains orbit-disjoint for $H$,
and~\eqref{eq:free-descent} holds for $H$-covers with $\Res^G_H
\Hst^G(X;W_0)_h$ in place of $\Hst^G(X;W_0)_h$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Since $T$ is smooth projective and $X$, $\widetilde{X}$ are
quasi-projective with a free $G$-action on $T \times X$ and
$T \times \widetilde{X}$, the quotients $Y$ and $\widetilde{Y}$ are
quasi-projective varieties and the quotient maps
$q \colon T \times X \to Y$ and $\tilde{q} \colon T \times \widetilde{X}
\to \widetilde{Y}$ are finite \'etale Galois $G$-covers. For an orbit $a$
with representative component $E_\alpha \subset D_a$ and stabilizer
$H_\alpha = \Stab_G(E_\alpha)$, orbit-disjointness gives
$D_a = \bigsqcup_{g \in G/H_\alpha} g E_\alpha$, whence
$\overline{D}_a = (T \times D_a)/G \cong (T \times E_\alpha)/H_\alpha$.
Because $D_a = \bigsqcup_{g \in G/H_\alpha} g E_\alpha$ is a disjoint
union of smooth divisors, $D_a$ is smooth, so
$\tilde{q}^{-1}(\overline{D}_a) = T \times D_a$ is smooth. Since
$\tilde{q} \colon T \times \widetilde{X} \to \widetilde{Y}$ is finite
\'etale, the closed subscheme $\overline{D}_a \subset \widetilde{Y}$ is
smooth (in particular, without self-intersections), and it is irreducible
as the quotient $(T \times E_\alpha)/H_\alpha$ of the connected variety
$T \times E_\alpha$.
Since $\tilde{q}$ is \'etale, $\sum_a \overline{D}_a$ is snc and
$\tilde{q}^*(K_{\widetilde{Y}} - \bar{h}^* K_Y) = K_{T\times\widetilde{X}}
- (\id_T \times h)^* K_{T\times X} = \sum_a b_a (T \times D_a)$,
preserving every discrepancy $b_a$.

(2) Because each $D_a$ and $W_0$ is $G$-stable, we have
$\tilde{q}^{-1}(\overline{D}_J^\circ \cap \bar{h}^{-1}(W))
= T \times (D_J^\circ \cap h^{-1}(W_0))$ for every orbit subset $J$.
For a quasi-projective $G$-variety $V$ over $\CC$, the averaging operator
$\frac{1}{|G|}\sum_{g\in G} g^*$ identifies $H_c^i(V/G;\CC)$ with
$H_c^i(V;\CC)^G$ compatibly with mixed Hodge structures. Apply this to
$V=T\times U'$ for each invariant locally closed piece $U'$ of
$D_J^\circ\cap h^{-1}(W_0)$. Under K\"unneth, $(g_T\times g_X)^*$ acts
as $g_T^*\otimes g_X^*$ and the signs multiply. Summing over the
pieces gives
\[
 \Hd\bigl(\overline{D}_J^\circ \cap \bar{h}^{-1}(W); u,v\bigr)
 = \pair{\Hd^G(T;u,v)}{\Hd^G\bigl(D_J^\circ \cap h^{-1}(W_0); u,v\bigr)}.
\]
Summing over $J$ with weights $\prod_{a\in J} [b_a+1]_t^{-1}$ gives
\eqref{eq:free-descent}.

(3) Every $H$-orbit of components of $E$ is contained in a single
$G$-orbit, so distinct components in the same $H$-orbit remain disjoint.
Every $G$-orbit $D_a$ splits into disjoint $H$-orbits of equal
discrepancy $b_a$, and no two distinct $H$-orbits within the same $D_a$
can intersect, so the $H$-orbit sum coincides with
$\Res^G_H \Hst^G(X;W_0)_h$.
\end{proof}

\begin{lemma}[Fermat--Vandermonde character recovery]
\label{lem:vandermonde}
Let $C = \langle g \rangle$ be a finite cyclic group of order $m \ge 1$.
Let $E$ be a complex elliptic curve with a free $C$-action by translation
of order~$m$. For $m \ge 3$, let $F_m := \{x_0^m + x_1^m + x_2^m = 0\} \subset \PP^2$
with $g \cdot [x_0:x_1:x_2] = [\zeta_m x_0 : x_1 : x_2]$
($\zeta_m = e^{2\pi i/m}$). For $m = 2$, let $F_2$ be an elliptic curve
with inversion $x \mapsto -x$. For $m = 1$, let $F_1 := \Spec\CC$.
For $0 \le N < m$, set $T_N := E \times F_m^N$ with the diagonal
$C$-action. Then each $T_N$ is a connected smooth projective variety on
which $C$ acts freely, and if $R \in R(C) \otimes_\ZZ \CC(u,v)$ satisfies
\[
 \pairH{\Hd^C(T_N;u,v)}{R}{C} = 0
 \qquad \text{for all } 0 \le N < m,
\]
then $R = 0$.
\end{lemma}

\begin{proof}
Because $C$ acts freely on the connected factor $E$, the diagonal action
on $T_N = E \times F_m^N$ is free and $T_N$ is smooth, projective, and
connected. Translation on $E$ is homotopic to the identity, so $C$ acts
trivially on $H^*(E;\CC)$, giving $\Hd^C(E;u,v) = (1+u+v+uv)\one_C$.
Since $1+u+v+uv \neq 0$ in $\CC(u,v)$, dividing by
$\frac{1}{m}(1+u+v+uv)$ reduces the system to
\begin{equation}
 \sum_{s=0}^{m-1} \lambda_s(u,v)^N \, R(g^s) = 0
 \qquad (0 \le N < m),
 \label{eq:vandermonde-sys}
\end{equation}
where $\lambda_s(u,v) := \Tr(g^s \mid \Hd^C(F_m;u,v)) \in \CC[u,v]$ and
$R(g^s) \in \CC(u,v)$ is the character value of $R$ at $g^s$.

For $m = 1$, \eqref{eq:vandermonde-sys} reads $R(1) = 0$. For $m \ge 2$,
$F_m$ is a smooth projective curve, so
$\lambda_s(u,v) = 1 + uv + u\tau_s + v\overline{\tau_s}$ with
$\tau_s := \Tr(g^s \mid H^{1,0}(F_m))$. For $m = 2$, inversion acts by
$-1$ on $H^{1,0}(F_2)$, so $\tau_0 = 1$ and $\tau_1 = -1$ are distinct.
For $m \ge 3$, Poincar\'e residues identify $H^{1,0}(F_m)$ with
$\CC[x_0,x_1,x_2]_{m-3} \cdot \Omega / (x_0^m + x_1^m + x_2^m)$, where
$g^*\Omega = \zeta_m \Omega$. A monomial $x_0^{j-1} x_1^b x_2^c$ of
degree $m-3$ ($1 \le j \le m-2$, $b+c = m-2-j$) has eigenvalue
$\zeta_m^j$ under $g^*$, and there are $m-1-j$ pairs $(b,c)$ for each
$j$. Hence $\tau_0 = \binom{m-1}{2} \ge 1$, while for $1 \le s < m$
setting $z := \zeta_m^s \neq 1$ gives
\begin{align*}
 (z - 1)\tau_s
 &= (z - 1)\sum_{j=1}^{m-1}(m-1-j)z^j
  = -(m-2)z + \sum_{k=2}^{m-1} z^k \\
 &= -(m-1)z + \sum_{k=1}^{m-1} z^k
  = -(m-1)z - 1
  = (z - 1) - mz,
\end{align*}
using $\sum_{k=1}^{m-1} z^k = -1$. Thus
\[
 \tau_s = 1 - \frac{m\zeta_m^s}{\zeta_m^s - 1}
 \qquad (1 \le s < m).
\]
Since $z \mapsto 1 - mz/(z-1)$ is an invertible M\"obius transformation
sending the unit circle $\{|z|=1, z\neq 1\}$ onto the vertical line
$\operatorname{Re}(w) = 1 - m/2 < 0$, the values $\tau_1,\dots,\tau_{m-1}$
are pairwise distinct and all distinct from $\tau_0 > 0$. Consequently
the $m$ polynomials $\lambda_0(u,v),\dots,\lambda_{m-1}(u,v)$ have
pairwise distinct $u$-coefficients and are therefore pairwise distinct in
$\CC(u,v)$. The Vandermonde determinant of \eqref{eq:vandermonde-sys} is
nonzero in $\CC(u,v)$, forcing $R(g^s) = 0$ for every $0 \le s < m$.
\end{proof}

\begin{corollary}[Resolution independence]
\label{cor:res-indep}
In the setting of Proposition~\ref{prop:free-descent}, the virtual
character $\Hst^G(X;W_0)_h$ is independent of the choice of
orbit-disjoint $G$-equivariant log resolution $h \colon \widetilde{X} \to X$.
\end{corollary}

\begin{proof}
Let $h_1, h_2$ be two orbit-disjoint $G$-equivariant log resolutions of
$X$. Fix any $g \in G$, put $C = \langle g \rangle$ of order $m$, and set
$R := \Res^G_C\bigl(\Hst^G(X;W_0)_{h_1} - \Hst^G(X;W_0)_{h_2}\bigr)$.
For each $0 \le N < m$, let $Y_N = (T_N \times X)/C$ and
$W_N = (T_N \times W_0)/C$ using the free $C$-varieties $T_N$ of
Lemma~\ref{lem:vandermonde}. By Proposition~\ref{prop:free-descent}(2)--(3),
$\pairH{\Hd^C(T_N)}{R}{C}$ is the difference of the ordinary supported
stringy invariants $\Hst(Y_N; W_N)$ computed on the two log resolutions
$(T_N \times \widetilde{X}_1)/C$ and $(T_N \times \widetilde{X}_2)/C$ of
$Y_N$. For each descended resolution $\bar h_i\colon\widetilde Y_i\to Y_N$
use the boundary $\bar h_i^*K_{Y_N}-K_{\widetilde Y_i}$. On a common resolution the log canonical divisors have equal
pullbacks and the supports have equal inverse images. Ordinary supported invariance~\cite{bat98,dl99} follows here
by applying the coarse-space and Hodge realizations to the two snc
integrals~\cite[Propositions~3.12 and~3.14, Definition~4.16 and
Theorem~4.19]{yas} (we use \texttt{arXiv:math/0312115v5} numbering).
Indeed, for $J\ne\emptyset$ and $m_a\ge1$ the unshifted
representative is
$(D_J^\circ\cap\bar h_i^{-1}(W_N))\times(\CC^*)^{|J|}$, of dimension
at most $\dim Y_N$. Its shift is $-\sum_{a\in J}(b_a+1)m_a$.
The zero-contact term is finite. Thus each weight comparison takes
only finitely many terms, as in Step~5 of
Proposition~\ref{prop:stack-integral}. The difference is zero for every
$0 \le N < m$. Lemma~\ref{lem:vandermonde}
yields $R = 0$, so the character values of $\Hst^G(X;W_0)_{h_1}$ and
$\Hst^G(X;W_0)_{h_2}$ agree at every $g \in G$.
\end{proof}

We therefore drop the subscript $h$ and write simply $\Hst^G(X;W_0)$
(when $X$ is Gorenstein canonical only on a $G$-stable open neighborhood
$U$ of $W_0$, this is $\Hst^G(U;W_0)$, independent of both $h$ and $U$
by restricting to $U_1 \cap U_2$).

\begin{remark}[Resolution dependence versus invariant totals]
\label{rem:res-dep}
Corollary~\ref{cor:res-indep} asserts independence only for the
\emph{total sum} $\Hst^G(X;W_0)$. The individual summands
$\Hd^G(D_J^\circ \cap h^{-1}(W_0))$, the number of exceptional orbits,
and the discrepancy multiset $\{b_a\}$ all depend on the chosen
resolution $h$. Under~\ref{hyp:weights}--\ref{hyp:germ} with $A>0$,
$S_x^G := \Hst^G(X;\{x\})$ depends only on the equivariant analytic germ.
Lemma~\ref{lem:formal-descent} compares the ordinary invariants after
descent, and Step~1 of Theorem~\ref{thm:general-r-defect} recovers the
character. The global invariant $\Hst((T \times X)/G)$ also incorporates the cohomology
of $T$, the global intersection cohomology of $X$, and all other singular
orbits of $X$ (Section~\ref{sec:bands}).
\end{remark}

\section{Quasihomogeneous models, inertia dichotomy, and canonicality}
\label{sec:qh-models}

\subsection{Setup and fixed loci of the grading action}

We work in dimension $n:=r-1\ge3$ under the following hypotheses.
\begin{enumerate}[label=\textup{(H\arabic*)}]
\item \label{hyp:weights}
$w = (w_1,\dots,w_r) \in \ZZ_{>0}^r$ is a primitive weight vector
($\gcd(w_1,\dots,w_r) = 1$), and $f \in \CC[x_1,\dots,x_r]$ is weighted
homogeneous of degree $d > 0$ (with $\deg_w x_i = w_i$) defining an
isolated singularity at $0 \in X_{\mathrm{loc}} := \{f=0\} \subset \AAf^r$.
\item \label{hyp:group}
$G \le \GL_r(\CC)$ is a finite group preserving $\{f=0\}$ and commuting
with the grading $\CC^*$-action $\lambda \cdot x_i = \lambda^{w_i} x_i$.
The hypersurface is reduced by isolation, so $g^*$ preserves the
radical principal ideal $(f)$. Its generators differ by a unit, giving
$f(g\cdot x)=\chi_f(g) f(x)$ for a character $\chi_f\colon G\to\CC^*$.
\item \label{hyp:germ}
$X$ is a quasi-projective Gorenstein $(r-1)$-fold equipped with an
algebraic left $G$-action fixing an isolated singular point $x \in X$,
together with a $G$-equivariant complex-analytic isomorphism of germs
$(X,x)^{\mathrm{an}} \cong (X_{\mathrm{loc}},0)^{\mathrm{an}}$. (In
particular, $X$ may be projective or the affine model $X_{\mathrm{loc}}$
itself.)
\end{enumerate}

We use quasihomogeneity in Saito's sense~\cite{saito71}, retaining the
chosen tangent weights $w$. Since $0$ is an isolated singularity of
$X_{\mathrm{loc}}$ and $f$ is weighted homogeneous with $w_i > 0$, we
have $f \in \mathfrak{m}^2$, Euler's identity $d f = \sum_i w_i x_i
\partial_i f$, and the \emph{quasi-smoothness} condition
\[
 \{df = 0\} = \{df = 0\} \cap \{f = 0\} = \{0\} \subset \AAf^r.
\]
If some variable $x_i$ did not occur in $f$, the entire $x_i$-axis would
lie in $\{df = 0\}$, contradicting isolation. Since $f \in \mathfrak{m}^2$
and all $w_j > 0$, it follows that $d > \max_i w_i$. Set
\[
 W := \sum_{i=1}^r w_i, \qquad
 A := W - d, \qquad
 D_\ast := \{f = 0\} \subset \PP(w_1,\dots,w_r).
\]
For the finite set of nontrivial grading fractions
\[
 \mathcal{A}_{\mathrm{all}} := \bigcup_{i=1}^r
 \left\{\frac{k}{w_i} : 1 \le k < w_i\right\} \subset (0,1),
\]
put $I=I(\alpha):=\{i:\alpha w_i\in\ZZ\}$ for each such $\alpha$, and set
\[
 V_I := \bigoplus_{i\in I}\CC e_i,\qquad
 Z_I := \{f|_{V_I}=0\}\subset\PP(V_I),
\]
where $\PP(V_I)$ has weights $w_i$ for $i\in I$. Primitivity implies
$1\le |I|\le r-1$. The fixed space $V_I$ of $e^{2\pi i\alpha}$ is
$G$-stable because the group commutes with the grading. Hence $G$
acts on $Z_I$. The involution $\alpha\mapsto1-\alpha$ preserves $I$
and the corresponding $G$-variety $Z_I$.

For a two-element subset $I = \{i_1, i_2\}$ with $f|_{V_I} \not\equiv 0$,
put $g_I := \gcd(w_{i_1}, w_{i_2})$ (then $g_I \mid d$),
$u_0 := w_{i_1}/g_I$, $v_0 := w_{i_2}/g_I$, $D_0 := d/g_I$,
$\varepsilon_1 := \mathbf{1}_{v_0 \nmid D_0}$, and
$\varepsilon_2 := \mathbf{1}_{u_0 \nmid D_0}$.

\begin{lemma}[Quasi-Smooth Inertia Dichotomy]
\label{lem:dichotomy}
Assume~\ref{hyp:weights}--\ref{hyp:group}, and let
$\alpha \in \mathcal{A}_{\mathrm{all}}$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $f|_{V_{I(\alpha)}} \equiv 0 \iff \alpha d \notin \ZZ$.
\item \textup{(Case A: $\alpha d \in \ZZ$.)} The restriction
$f_I := f|_{V_{I(\alpha)}}$ is quasi-smooth on
$V_{I(\alpha)} \setminus \{0\}$. For $|I(\alpha)| = 1$,
$Z_{I(\alpha)} = \emptyset$. For $|I(\alpha)| = 2$, $Z_{I(\alpha)}$ is a
reduced finite $G$-set of cardinality
\[
 n(I) = \varepsilon_1 + \varepsilon_2
 + \frac{D_0 - \varepsilon_1 u_0 - \varepsilon_2 v_0}{u_0 v_0} \ge 1.
\]
For $|I(\alpha)| \ge 3$, $Z_{I(\alpha)}$ is a connected quasi-smooth
projective hypersurface of dimension $|I(\alpha)| - 2$.
\item \textup{(Case B: $\alpha d \notin \ZZ$.)} $Z_{I(\alpha)} = \PP(V_{I(\alpha)})$
satisfies $1 \le |I(\alpha)| \le \lfloor r/2 \rfloor$ and
$\Hd^G(Z_{I(\alpha)}; u, v) = [|I(\alpha)|]_t \cdot \one_G$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $I=I(\alpha)$. A degree-$d$ monomial supported on $I$
satisfies $\alpha d=\sum_{i\in I}a_i(\alpha w_i)\in\ZZ$,
so $\alpha d \notin \ZZ$ forces $f|_{V_{I(\alpha)}} \equiv 0$. Conversely,
if $\alpha d \in \ZZ$, then for every $k \notin I(\alpha)$ we have
$\alpha(d - w_k) \notin \ZZ$, so $(\partial_k f)|_{V_{I(\alpha)}} \equiv 0$.
Hence $f|_{V_{I(\alpha)}} \equiv 0$ would imply $df|_{V_{I(\alpha)}} \equiv 0$,
contradicting $\{df=0\} = \{0\}$ since $|I(\alpha)| \ge 1$.

(2) Since $(\partial_k f)|_{V_{I(\alpha)}} \equiv 0$ for all
$k \notin I(\alpha)$, quasi-smoothness of $f$ implies quasi-smoothness of
$f_I$ on $V_{I(\alpha)} \setminus \{0\}$. For $|I(\alpha)| = 1$,
$f_I = c x_i^{d/w_i}$ with $c \neq 0$ by~(1), so $Z_{I(\alpha)} = \emptyset$.
For $|I(\alpha)| = 2$, write $x = x_{i_1}$, $y = x_{i_2}$ and factor out
maximal coordinate powers to obtain
\[
 f_I(x,y) = x^{e_1} y^{e_2} \tilde{f}(x^{v_0}, y^{u_0}),
\]
where $\tilde f(X,Y)$ is homogeneous and divisible by neither
variable. Its degree is $m=(D_0-e_1u_0-e_2v_0)/(u_0v_0)\ge0$.
Quasi-smoothness on $\AAf^2 \setminus \{0\}$ forbids repeated roots
along the axes or off them, so $e_1, e_2 \in \{0,1\}$ and $\tilde{f}$ has
$m$ distinct roots in $\CC^*$. Reducing
$e_1 u_0 + e_2 v_0 + m u_0 v_0 = D_0$ modulo $v_0$ gives
$e_1 u_0 \equiv D_0 \pmod{v_0}$. As $\gcd(u_0, v_0) = 1$, this forces
$e_1 = \varepsilon_1$ whenever $v_0 > 1$, whereas when $v_0 = 1$ the term
$e_1$ cancels in $e_1 + (D_0 - e_1 u_0 - e_2)/u_0$. The same argument
applies to $e_2$ with the weights interchanged. The coordinate
$x^{v_0}/y^{u_0}$ on the dense torus of $\PP(u_0,v_0)$ gives $m$
points there. Adding the axis roots gives $e_1+e_2+m=n(I)$ reduced
points, at least one since $D_0>0$. The equivariant class
$\Hd^G(Z_{I(\alpha)})$ is the permutation representation of $G$ on this
finite set (including any axis roots) and need not be trivial. For
$|I(\alpha)| \ge 3$, $Z_{I(\alpha)}$ is an ample quasi-smooth divisor in
$\PP(V_{I(\alpha)})$ and has dimension $|I(\alpha)|-2\ge1$, hence is
connected by weak Lefschetz. We recall the argument for all the
weighted hypersurfaces used below~\cite[proof of Proposition~10.8]{cox}.
If $Z$ is such a hypersurface in a weighted projective space $P$
of dimension $m$, its complement is affine (a standard Proj open)
and a rational homology manifold. Affine vanishing above degree $m$
and Poincar\'e duality give $H_c^j(P\setminus Z;\QQ)=0$ for $j<m$.
Thus restriction $H^k(P;\QQ)\to H^k(Z;\QQ)$ is an isomorphism for
$k<m-1$ and injective for $k=m-1$. For hard Lefschetz we use that
on projective rational homology manifolds ordinary cohomology equals
intersection cohomology, to which hard Lefschetz applies.

(3) In Case~B, $\alpha(d - w_i) \notin \ZZ$ for all $i \in I(\alpha)$, so
$(\partial_i f)|_{V_{I(\alpha)}} \equiv 0$ for $i \in I(\alpha)$. On the
other hand, $d > w_k$ forces $\partial_k f(0) = 0$ for all $k \notin I(\alpha)$.
Thus $\{df = 0\} \cap V_{I(\alpha)} = \{0\}$ is cut out inside
$V_{I(\alpha)} \cong \AAf^{|I(\alpha)|}$ by $r - |I(\alpha)|$ equations
vanishing at $0$. Krull's principal ideal theorem gives
$|I(\alpha)| - (r - |I(\alpha)|) \le 0$, so
$|I(\alpha)| \le \lfloor r/2 \rfloor$. If $|I|=1$, $\PP(V_I)$ is a
single point. For $|I|\ge2$,
$H^*(\PP(V_I);\QQ) \cong \QQ[h]/(h^{|I|})$ with $h \in H^{1,1}(\PP(V_I);\QQ)$
ample~\cite[\S 1]{steen77}. Any finite-order algebraic automorphism
preserves the ample ray $\RR_{>0} h$, hence acts trivially on $h$ and on
the entire cohomology ring, yielding $\Hd^G(\PP(V_I);u,v) = [|I|]_t\cdot\one_G$.
\end{proof}

\subsection{Stacky weighted blowup, canonicality, and shift positivity}

The \emph{stacky weighted blowup} of $\AAf^r$ with weights $w$ is
\[
 \mathcal{Y} := \bigl[((\AAf^r \setminus \{0\}) \times \AAf^1_{u_0}) / \CC^*\bigr],
 \qquad
 \lambda \cdot (x_1,\dots,x_r; u_0) := (\lambda^{w_1} x_1,\dots,\lambda^{w_r} x_r; \lambda^{-1} u_0),
\]
equipped with the $G$-action $g \cdot (x; u_0) := (g\cdot x; u_0)$ (which
commutes with $\CC^*$ by~\ref{hyp:group}) and the $G$-equivariant
blowup morphism
\[
 \pi \colon \mathcal{Y} \longrightarrow \AAf^r,
 \qquad
 \pi(x_1,\dots,x_r; u_0) := (u_0^{w_1} x_1,\dots,u_0^{w_r} x_r).
\]
Since $f(u_0^w x) = u_0^d f(x)$, the strict transform of $X_{\mathrm{loc}}$
is the closed substack
\[
 \widetilde{\mathcal{X}} := \bigl[((\{f(x)=0\}\setminus\{0\}) \times \AAf^1_{u_0}) / \CC^*\bigr]
 \subset \mathcal{Y},
\]
meeting $\{u_0 = 0\}$ along the smooth Cartier divisor
$\mathcal{D}_\ast := [(\{f(x)=0\}\setminus\{0\})/\CC^*]$ with coarse
moduli space $D_\ast$. Because $\{f=0\}\setminus\{0\}$ is smooth and
all $w_i > 0$, the $\CC^*$-action has finite cyclic stabilizers
everywhere, trivial on $\{u_0 \neq 0\} \cong X_{\mathrm{loc}} \setminus \{0\}$.
Hence $\widetilde{\mathcal{X}}$ is a smooth separated DM stack of
dimension $r - 1$ with trivial generic stabilizer. Its coarse moduli
space is the projective weighted blowup
$\widetilde{X}_{\mathrm{coarse}} \to X_{\mathrm{loc}}$, so
$\pi \colon \widetilde{\mathcal{X}} \to X_{\mathrm{loc}}$ is proper and
birational.

\begin{proposition}[Canonicality criterion and positivity of shifts]
\label{prop:general-r-canon}
Assume~\ref{hyp:weights}--\ref{hyp:germ}.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item On the stacky weighted blowup $\pi \colon \widetilde{\mathcal{X}}
\to X_{\mathrm{loc}}$, the canonical divisor satisfies
\begin{equation}
 K_{\widetilde{\mathcal{X}}} = \pi^* K_{X_{\mathrm{loc}}} + (A - 1)\mathcal{D}_\ast,
 \label{eq:stack-canon}
\end{equation}
and the coarse moduli space map
$\widetilde{\mathcal{X}} \to \widetilde{X}_{\mathrm{coarse}}$ is
unramified in codimension~$1$.
\item The singularity $(X,x)$ is canonical \textup{(}equivalently, klt
or rational\textup{)} if and only if $A > 0$.
\item When $A > 0$, every $\alpha \in \mathcal{A}_{\mathrm{all}}$ has
strictly positive integral weighted log-discrepancy shift
\begin{equation}
 \kappa(\alpha)
 := A + \lfloor \alpha d \rfloor - \sum_{i=1}^r \lfloor \alpha w_i \rfloor
 = \sum_{i=1}^r \{\alpha w_i\} - \{\alpha d\} + A(1 - \alpha) \ge 1.
 \label{eq:kappa-def}
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By Lemma~\ref{lem:dichotomy}, every nontrivial stabilizer locus on
$\widetilde{\mathcal{X}}$ is contained in $\mathcal{D}_\ast$ and has
dimension $\dim Z_{I(\alpha)} \le \max(r-3, \lfloor r/2 \rfloor - 1)
= r - 3 = \dim \widetilde{\mathcal{X}} - 2$ (using $r \ge 4$). Hence
$\widetilde{\mathcal{X}} \to \widetilde{X}_{\mathrm{coarse}}$ is
unramified in codimension~$1$.

Let $\mathcal{E} = \sum_{i=1}^r w_i x_i \partial_i$ be the weighted
Euler vector field on $\AAf^r$. Then the infinitesimal generator of the
$\CC^*$-action on $(\AAf^r\setminus\{0\}) \times \AAf^1_{u_0}$ is
$\mathcal{E}_{\mathcal{Y}} = \mathcal{E} - u_0 \partial_{u_0}$. Put
$\eta=dx_1\wedge\cdots\wedge dx_r$. Pullback under $\pi$ gives
\[
 \pi^*\eta
 = u_0^W\left(\eta+\frac{du_0}{u_0}\wedge\iota_{\mathcal E}\eta\right)
 = -u_0^{W-1}\iota_{\mathcal E_{\mathcal Y}}(du_0\wedge\eta).
\]
The horizontal $r$-form $\omega_{\mathcal{Y}} :=
\iota_{\mathcal{E}_{\mathcal{Y}}}(du_0 \wedge dx_1 \wedge \cdots \wedge dx_r)$
is a nowhere-vanishing $\CC^*$-eigen-form of weight $W - 1$ on
$(\AAf^r \setminus \{0\}) \times \AAf^1_{u_0}$, hence restricts to a
nowhere-vanishing local generator of $K_{\mathcal{Y}}$ on every local
$\CC^*$-slice (and the product $-u_0^{W-1}\omega_{\mathcal{Y}}$ has
$\CC^*$-weight~$0$). Dividing by $\pi^* f = u_0^d f(x)$ and taking the
Poincar\'e residue along $\{f(x) = 0\}$ gives
\[
 \pi^*\!\left(\Res_{X_{\mathrm{loc}}} \frac{dx_1\wedge\cdots\wedge dx_r}{f}\right)
 = -u_0^{W-d-1}\,\Res_{\widetilde{\mathcal{X}}}
   \!\left(\frac{\omega_{\mathcal{Y}}}{f(x)}\right),
\]
where $\Res_{\widetilde{\mathcal{X}}}(\omega_{\mathcal{Y}}/f(x))$ is a
nowhere-vanishing $\CC^*$-eigen-$(r-1)$-form of weight $A - 1$ giving a
local generator of $K_{\widetilde{\mathcal{X}}}$ on every local slice,
while $u_0$ is a local equation of $\mathcal{D}_\ast$ of weight~$-1$.
This proves $K_{\widetilde{\mathcal{X}}} = \pi^* K_{X_{\mathrm{loc}}} + (A-1)\mathcal{D}_\ast$.

(3) Substituting $\lfloor y \rfloor = y - \{y\}$ gives the second
equality in~\eqref{eq:kappa-def}, while the first shows
$\kappa(\alpha) \in \ZZ$. Assume $A \ge 1$ and
$\alpha \in \mathcal{A}_{\mathrm{all}}$. If $Z_{I(\alpha)} \neq \emptyset$,
lift a point of $Z_{I(\alpha)}$ to $\tilde{p} \in (V_{I(\alpha)} \cap
\{f=0\})\setminus\{0\}$. By quasi-smoothness, $\partial_k f(\tilde{p}) \neq 0$
for some $k$. Since $e^{2\pi i \alpha w} \tilde{p} = \tilde{p}$ and
$\partial_k f$ has degree $d - w_k$, we obtain
$e^{2\pi i \alpha(d-w_k)} \partial_k f(\tilde{p}) = \partial_k f(\tilde{p}) \neq 0$,
forcing $\{\alpha w_k\} = \{\alpha d\}$. Therefore
$\kappa(\alpha) = \sum_{i\neq k} \{\alpha w_i\} + A(1-\alpha) > 0$.
If $Z_{I(\alpha)} = \emptyset$, then Lemma~\ref{lem:dichotomy} places
$\alpha$ in Case~A, so $\{\alpha d\} = 0$ and again
$\kappa(\alpha) = \sum_{i=1}^r \{\alpha w_i\} + A(1-\alpha) > 0$. Being
an integer, $\kappa(\alpha) \ge 1$.

(2) By~\ref{hyp:germ}, canonicality, klt, and rationality of $(X,x)$ are
equivalent to the same properties for $(X_{\mathrm{loc}}, 0)$. By~(1),
the prime divisor $D_\ast \subset \widetilde{X}_{\mathrm{coarse}}$ has
discrepancy $A - 1$ over $X_{\mathrm{loc}}$, so $A \le 0$ implies that
$(X_{\mathrm{loc}}, 0)$ is neither canonical nor klt. Conversely, assume
$A \ge 1$. It suffices to check nonnegative discrepancies on local
resolutions of the coarse pair
$(\widetilde X_{\mathrm{coarse}},-(A-1)D_\ast)$ near $D_\ast$.
At a point of $D_\ast$ with stabilizer $\mu_m$, choose a lift $p$ on
the punctured affine cone $X_{\mathrm{loc}}^\circ$.
A transverse slice to the grading orbit, with the normal coordinate
$u_0$ adjoined, gives the analytic quotient model
$[\AAf^{r-1}/\mu_m]$ at the origin. Indeed one can average local
parameters on the slice to linearize this finite group action.
Part~(1) excludes pseudoreflections. The exact sequences
\begin{equation}
 \begin{aligned}
 0 &\to \CC\cdot\mathcal E_p\to T_p X_{\mathrm{loc}}^\circ
 \to T_{[p]}\mathcal D_\ast\to 0,\\
 0 &\to T_p X_{\mathrm{loc}}^\circ\to T_p\AAf^r
 \xrightarrow{\;df_p\;}\CC_f\to 0
 \end{aligned}
 \label{eq:tangent-exact-seq}
\end{equation}
show that an element $e^{2\pi i\alpha} \in \mu_m$ acts on the $(r-2)$
tangential coordinates along $\mathcal{D}_\ast$ with fractional weights
consisting of $\{\{\alpha w_1\},\dots,\{\alpha w_r\}\}$ minus one~$0$
(from $\mathcal{E}_p$) and $\{\alpha d\}$ (from the target of $df_p$,
which is surjective by quasi-smoothness), summing to
$\sum_{i=1}^r \{\alpha w_i\} - \{\alpha d\}$, and on the normal
coordinate $u_0$ with fractional weight $\{-\alpha\}$. In the toric model
$\AAf^{r-1}/\mu_m$ with boundary $-(A-1)\{u_0 = 0\}$ (whose cone
$\RR_{\ge 0}^{r-1}$ has primitive edge generators $e_1,\dots,e_{r-1}$ in
the toric lattice $N$ because $\mu_m$ contains no pseudoreflections),
every nonzero lattice vector $v = (v_1,\dots,v_{r-1}) \in N \cap \RR_{\ge 0}^{r-1}$
either lies in $\ZZ_{\ge 0}^{r-1}\setminus\{0\}$ (in which case
$\sum_{j=1}^{r-2} v_j + A v_{r-1} \ge 1$ since $A \ge 1$) or represents a
nontrivial element $e^{2\pi i\alpha} \in \mu_m\setminus\{1\}$
($\alpha \in \mathcal{A}_{\mathrm{all}}$) modulo $\ZZ^{r-1}$, in which
case its log discrepancy satisfies
\[
 \sum_{j=1}^{r-2} v_j + A v_{r-1}
 \ge \sum_{i=1}^r \{\alpha w_i\} - \{\alpha d\} + A(1-\alpha)
 = \kappa(\alpha) \ge 1
\]
by~(3). A smooth toric resolution $\mu \colon W \to \AAf^{r-1}/\mu_m$ of
each local chart therefore satisfies
$K_W - (\pi \circ \mu)^* K_{X_{\mathrm{loc}}}
= (A - 1)\widetilde{D}_\ast + \sum_l b_l E_l \ge 0$
(with $A - 1 \ge 0$ and every $b_l \ge 0$), so
further blowups of smooth centres preserve nonnegativity.
This proves canonicality of $(X_{\mathrm{loc}},0)$.
Finally, for a Gorenstein singularity in characteristic zero,
canonicality, klt, and rationality are equivalent~\cite{elkik,km98}
(matching also the graded $a$-invariant criterion
$a(R) = d - W = -A < 0$ of Flenner~\cite{flenner81},
Watanabe~\cite{watanabe83}, and~\cite[Theorem~5.1]{kssw}).
\end{proof}

\section{Hodge realization and the local defect}
\label{sec:stack-descent}

Throughout this section we assume~\ref{hyp:weights}--\ref{hyp:germ} and
$A > 0$. By Proposition~\ref{prop:general-r-canon}, $(X,x)$ is canonical.
Since $x$ is an isolated singularity fixed by $G$, let
\[
 X^\circ := X \setminus \bigl(\Sing(X) \setminus \{x\}\bigr)
\]
be the $G$-stable quasi-projective open neighborhood of $x$ on which the
sole singularity is the canonical hypersurface point $x$. Thus $X^\circ$
is everywhere Gorenstein, canonical, and a local complete intersection
(lci). We define the equivariant local stringy contribution by
$S_x^G := \Hst^G(X^\circ;\{x\})$. By the local-neighborhood convention of
Section~\ref{sec:descent-recovery}, this coincides with
$\Hst^G(X;\{x\})$ whenever $X$ is globally canonical (any orbit-disjoint
$G$-equivariant log resolution of $X$ restricts to one of $X^\circ$ with
the identical fibre over $x$), and passing to $X^\circ$ changes neither
the analytic germ $(X,x)^{\mathrm{an}}$ nor the intersection-cohomology
stalk $I_x^G$.

\subsection{Formal neighborhoods after descent}

We first work with schemes. In the localized Grothendieck ring
$\mathcal M_\CC=K_0(\mathrm{Var}_\CC)[\LL^{-1}]$, put
\[
 \operatorname{Fil}^m\mathcal M_\CC
 =\big\langle[V]\LL^{-k}:\dim V-k\le -m\big\rangle_{\ZZ}.
\]
Write $\widehat{\mathcal M}_\CC$ for the completion. On the Hodge
side we use the following filtration of $\ZZ[u,v,u^{-1},v^{-1}]$
\[
 F^m := \bigoplus_{\max(a,b) \le -m} \ZZ\, u^a v^b
 \qquad (m \in \ZZ),
\]
satisfying $F^{m_1}\cdot F^{m_2} \subset F^{m_1+m_2}$,
$\bigcup_m F^m = \ZZ[u,v,u^{-1},v^{-1}]$, and $\bigcap_m F^m = \{0\}$.
Since every monomial $u^p v^q$ in $\Hd(V;u,v)$ satisfies
$0 \le p,q \le \dim V$, the signed Hodge--Deligne homomorphism
$\Hd \colon \mathcal{M}_\CC \to \ZZ[u,v,u^{-1},v^{-1}]$ ($\LL \mapsto t=uv$)
maps $\operatorname{Fil}^m \mathcal{M}_\CC$ into $F^m$ and therefore
extends uniquely to a continuous ring homomorphism
\[
 \Hd \colon \widehat{\mathcal{M}}_\CC
 \longrightarrow \widehat{\ZZ[u,v,u^{-1},v^{-1}]}
 := \varprojlim_m \ZZ[u,v,u^{-1},v^{-1}]/F^m.
\]
The localization of $\ZZ[u,v]$ at all $[b+1]_t$ ($b\ge0$) embeds
in this completion. Indeed,
$[b+1]_t^{-1} = (1 - t^{-1})\sum_{n\ge 0} t^{-b - n(b+1)}$,
and clearing denominators reduces injectivity to that for polynomials.
We use $\widehat{\mathcal M}_\CC$ for calculations with schemes.
The stack comparison in Proposition~\ref{prop:stack-integral} will
take place in Yasuda's target and pass to signed Hodge coefficients.

\begin{lemma}[Formal-neighborhood comparison after descent]
\label{lem:formal-descent}
Assume~\ref{hyp:weights}--\ref{hyp:germ} and $A > 0$. Let $C \le G$ be a
subgroup, let $T$ be a connected smooth projective variety of dimension
$s$ with a free $C$-action, and set
\[
 \begin{aligned}
 Y^\circ &:= (T \times X^\circ)/C, & W &:= (T \times \{x\})/C,\\
 Y_{\mathrm{loc}} &:= (T \times X_{\mathrm{loc}})/C, &
 W_{\mathrm{loc}} &:= (T \times \{0\})/C.
 \end{aligned}
\]
The supported ordinary stringy invariants satisfy
\[
 \Hst(Y^\circ; W; u,v) = \Hst(Y_{\mathrm{loc}}; W_{\mathrm{loc}}; u,v).
\]
\end{lemma}

\begin{proof}
Set $N_Y := \dim Y^\circ = \dim Y_{\mathrm{loc}} = s + r - 1$. Both
$Y^\circ$ and $Y_{\mathrm{loc}}$ are Gorenstein canonical lci varieties
with singular loci $\Sing(Y^\circ) = W$ and
$\Sing(Y_{\mathrm{loc}}) = W_{\mathrm{loc}}$.

\emph{Step 1 (Infinitesimal neighborhoods).}
The $G$-equivariant analytic isomorphism $(X^\circ, x)^{\mathrm{an}} \cong
(X_{\mathrm{loc}}, 0)^{\mathrm{an}}$ induces a compatible system of
$C$-equivariant isomorphisms of Artinian schemes
$\phi_k \colon X^{(k)} \xrightarrow{\sim} X_{\mathrm{loc}}^{(k)}$
($k \ge 0$), where $X^{(k)} = \Spec(\mathcal{O}_{X^\circ,x}/\mathfrak{m}_x^{k+1})$
and $X_{\mathrm{loc}}^{(k)} = \Spec(\mathcal{O}_{X_{\mathrm{loc}},0}/\mathfrak{m}_0^{k+1})$.
Since the quotient map $q \colon T \times X^\circ \to Y^\circ$ is finite
\'etale, $q^*\mathcal{I}_W^{k+1} = \mathcal{I}_{T\times\{x\}}^{k+1}$ and
$\mathcal{O}_{Y^\circ}/\mathcal{I}_W^{k+1} \cong
(q_*(\mathcal{O}_{T\times X^\circ}/\mathcal{I}_{T\times\{x\}}^{k+1}))^C$,
so $W^{(k)} := (W, \mathcal{O}_{Y^\circ}/\mathcal{I}_W^{k+1}) =
(T \times X^{(k)})/C$. The same holds for $W_{\mathrm{loc}}^{(k)} =
(T \times X_{\mathrm{loc}}^{(k)})/C$. Thus $\id_T \times \phi_k$ descends
to a compatible system of scheme isomorphisms
$\overline{\phi}_k \colon W^{(k)} \xrightarrow{\sim} W_{\mathrm{loc}}^{(k)}$
for all $k \ge 0$.

\emph{Step 2 (Intrinsic determination of centred jets and the Jacobian ideal).}
For either pair $(Y, W) \in \{(Y^\circ, W), (Y_{\mathrm{loc}}, W_{\mathrm{loc}})\}$,
let $J_k Y$ be the $k$-th jet scheme with truncation maps
$\pi_{k',k} \colon J_{k'} Y \to J_k Y$ and $\pi_k \colon J_\infty Y \to J_k Y$.
Any $R$-valued $k$-jet $\gamma_k \colon \Spec R[t]/(t^{k+1}) \to Y$ with
$\gamma_k(0) \in W$ sends $\mathcal{I}_W$ into $(t)$ and hence sends
$\mathcal{I}_W^{k+1}$ to $0$, factoring uniquely through $W^{(k)}$. Thus
$\overline{\phi}_k$ induces scheme isomorphisms
$\pi_{k,0}^{-1}(W) \xrightarrow{\sim} \pi_{k,0}^{-1}(W_{\mathrm{loc}})$
for all $k \ge 0$, compatible with all truncations $\pi_{k',k}$.

Because $Y$ is lci of pure dimension $N_Y$, its Gorenstein Jacobian ideal
$\mathcal{J}_Y := \operatorname{Im}(\Omega_Y^{N_Y} \otimes \omega_Y^{-1}
\to \mathcal{O}_Y)$ coincides with the Fitting ideal
$\Fitt_{N_Y}(\Omega^1_{Y/\CC})$. For the closed immersion
$W^{(k+1)} \hookrightarrow Y$ defined by $\mathcal{I}_W^{k+2}$, the
conormal sequence reads
\[
 \mathcal{I}_W^{k+2}/\mathcal{I}_W^{2k+4}
 \xrightarrow{\;d\;}
 \Omega^1_{Y/\CC} \otimes_{\mathcal{O}_Y} \mathcal{O}_{W^{(k+1)}}
 \longrightarrow \Omega^1_{W^{(k+1)}/\CC} \longrightarrow 0.
\]
By the Leibniz rule, $d(\mathcal{I}_W^{k+2}) \subset \mathcal{I}_W^{k+1}
\Omega^1_{Y/\CC}$, so after base change to
$\mathcal{O}_{W^{(k)}} = \mathcal{O}_Y / \mathcal{I}_W^{k+1}$ the map $d$
vanishes identically, giving a canonical isomorphism
$\Omega^1_{Y/\CC} \otimes_{\mathcal{O}_Y} \mathcal{O}_{W^{(k)}}
\xrightarrow{\sim} \Omega^1_{W^{(k+1)}/\CC} \otimes_{\mathcal{O}_{W^{(k+1)}}}
\mathcal{O}_{W^{(k)}}$. Since Fitting ideals commute with base change,
\[
 (\mathcal{J}_Y + \mathcal{I}_W^{k+1})/\mathcal{I}_W^{k+1}
 = \Fitt_{N_Y}\!\bigl(\Omega^1_{W^{(k+1)}/\CC}
   \otimes_{\mathcal{O}_{W^{(k+1)}}} \mathcal{O}_{W^{(k)}}\bigr)
\]
depends solely on $W^{(k+1)}$. Consequently, for every $k \ge e \ge 0$,
the locally closed subscheme
$A_{k,e}(Y;W) := \{\gamma_k \in \pi_{k,0}^{-1}(W) :
\ord_{\gamma_k}(\mathcal{J}_Y) = e\}$ is mapped isomorphically onto
$A_{k,e}(Y_{\mathrm{loc}}; W_{\mathrm{loc}})$ by $\overline{\phi}_k$.

\emph{Step 3 (Arc measure and convergence).}
For each $e \ge 0$, put
$B_e(Y;W) := \{\gamma \in \pi_0^{-1}(W) : \ord_\gamma(\mathcal{J}_Y) = e\}$.
By Greenberg approximation and stabilization away from arcs of
unbounded Jacobian order~\cite{dl99},
for each $e \ge 0$ and $k \gg e$ the constructible image $\pi_k(B_e(Y;W))$
equals $\pi_{k',k}(A_{k',e}(Y;W))$ for $k' \gg k$, and the geometric
motivic measure
\[
 \mu_Y\bigl(B_e(Y;W)\bigr)
 = \bigl[\pi_k\bigl(B_e(Y;W)\bigr)\bigr]\LL^{-k N_Y} \in \mathcal{M}_\CC
\]
stabilizes. Because $\overline{\phi}_{k'}$ and $\overline{\phi}_k$ commute with
$\pi_{k',k}$ and map $A_{k',e}(Y^\circ;W)$ isomorphically onto
$A_{k',e}(Y_{\mathrm{loc}}; W_{\mathrm{loc}})$, we obtain for every $e\ge0$
\[
 \mu_{Y^\circ}(B_e(Y^\circ;W))
 = \mu_{Y_{\mathrm{loc}}}(B_e(Y_{\mathrm{loc}};W_{\mathrm{loc}}))
 \quad\text{in }\mathcal M_\CC.
\]

Now choose a log resolution $h \colon \widetilde{Y} \to Y$ that is an
isomorphism over $Y \setminus W$, has snc exceptional divisor
$\sum_a D_a$ of discrepancies $b_a \ge 0$, and also principalizes
$\mathcal{J}_Y$, so
$h^{-1}\mathcal{J}_Y \cdot \mathcal{O}_{\widetilde{Y}} =
\mathcal{O}_{\widetilde{Y}}(-\sum_a c_a D_a)$ with integers $c_a \ge 1$
for every component $D_a$ (and $h^{-1}(W) = \bigcup_a D_a$ set-theoretically,
since $V(\mathcal{J}_Y) = W$). Put $K_{\mathrm{rel}} := K_{\widetilde{Y}} - h^* K_Y$
and
\[
 \widetilde{B}_e(Y;W) := \Bigl\{\tilde{\gamma} \in \tilde{\pi}_0^{-1}(h^{-1}(W)) :
 \sum_a c_a \ord_{D_a}(\tilde{\gamma}) = e\Bigr\}.
\]
Since
$\operatorname{Im}(h^*\Omega_Y^{N_Y} \to \Omega_{\widetilde{Y}}^{N_Y})
= (h^{-1}\mathcal{J}_Y \cdot \mathcal{O}_{\widetilde{Y}}) \cdot
\mathcal{O}_{\widetilde{Y}}(-K_{\mathrm{rel}}) \cdot \Omega_{\widetilde{Y}}^{N_Y}$,
the scheme change-of-variables formula~\cite[arXiv version, Lemma~3.3]{dl99}
applies to the cylinder $B_e$ with integrand $1$. Indeed, finite $e$
excludes arcs contained in $W$, and the contacts upstairs are bounded
since all $c_a\ge1$. Rescaling both measures by $\LL^{N_Y}$ to use
the normalization $\LL^{-kN_Y}$ and multiplying by $\LL^e$ gives in
$\mathcal M_\CC$
\[
 \LL^e \mu_Y(B_e(Y;W))
 = \int_{\widetilde{B}_e(Y;W)}
   \LL^{-\ord(K_{\mathrm{rel}})}\, d\mu_{\widetilde{Y}}.
\]
Every stratum contributing to the right-hand side has
$\sum_a \ord_{D_a}(\tilde{\gamma}) \ge e / \max_a c_a$ and $b_a + 1 \ge 1$,
so
\[
 \LL^e \mu_Y(B_e(Y;W)) \in
 \operatorname{Fil}^{\lfloor e/\max c_a \rfloor - N_Y}\mathcal{M}_\CC.
\]
Thus $\sum_{e\ge 0} \LL^e \mu_Y(B_e(Y;W))$ converges in
$\widehat{\mathcal{M}}_\CC$ to
\[
 \int_{\tilde{\pi}_0^{-1}(h^{-1}(W))} \LL^{-\ord(K_{\mathrm{rel}})}\, d\mu_{\widetilde{Y}}
 = \sum_J \bigl[D_J^\circ \cap h^{-1}(W)\bigr]
   \prod_{a\in J} \frac{\LL - 1}{\LL^{b_a+1} - 1}
\]
(the locus $J_\infty(h^{-1}(W))$ of arcs contained in $h^{-1}(W)$ has
measure zero). Applying the continuous ring homomorphism
$\Hd \colon \widehat{\mathcal{M}}_\CC \to \widehat{\ZZ[u,v,u^{-1},v^{-1}]}$
to the equal sums for $(Y^\circ;W)$ and $(Y_{\mathrm{loc}};W_{\mathrm{loc}})$
gives $\Hst(Y^\circ; W; u,v) = \Hst(Y_{\mathrm{loc}}; W_{\mathrm{loc}}; u,v)$.
\end{proof}

\subsection{The supported stack integral}
We now compute the contribution on the affine model after free cyclic
descent. The next proposition is an identity of signed Hodge functions.
Its proof compares log pairs in Step~3, counts exact-contact jets in
Step~4 and passes to Hodge coefficients in Step~5. In particular, the
quotient fibres that occur in Step~4 need only have the compactly
supported rational cohomology of affine space.

\begin{proposition}[Descended supported stack integral and Hodge realization]
\label{prop:stack-integral}
Assume~\ref{hyp:weights}--\ref{hyp:group} and $A > 0$. Let $C \le G$ be a
finite cyclic subgroup, let $T$ be a connected smooth projective variety
of dimension $s$ with a free $C$-action, and set
$Y_{\mathrm{loc}} := (T \times X_{\mathrm{loc}})/C$ and
$W_{\mathrm{loc}} := (T \times \{0\})/C$. Then
\begin{equation}
 \begin{aligned}
 [A]_t \Hst(Y_{\mathrm{loc}}; W_{\mathrm{loc}};u,v)
 &= \pairH{\Hd^C(T)}{\Hd^C(D_\ast)}{C}\\
 &\quad+\sum_{\alpha\in\mathcal A_{\mathrm{all}}}
 t^{\kappa(\alpha)}\pairH{\Hd^C(T)}{\Hd^C(Z_{I(\alpha)})}{C}.
 \end{aligned}
 \label{eq:descended-stack-integral}
\end{equation}
\end{proposition}

\begin{proof}
Put $N_Y := s + r - 1$. We carry out the reconstruction in five steps.

\emph{Step 1 (Descended stacky weighted blowup and canonical divisor).}
Using the $G$-equivariant stacky weighted blowup $\pi \colon
\widetilde{\mathcal{X}} \to X_{\mathrm{loc}}$ of Section~\ref{sec:qh-models},
define the quotient stack
\[
 \widetilde{\mathcal{Y}} := \bigl[(T \times \widetilde{\mathcal{X}})/C\bigr]
 = \Bigl[\bigl(T \times (\{f=0\}\setminus\{0\}) \times \AAf^1_{u_0}\bigr)
   \big/ (C \times \CC^*)\Bigr],
\]
where $(c,\lambda) \in C \times \CC^*$ acts by
$(c,\lambda)\cdot(t_0, x; u_0) = (c\cdot t_0, \lambda^w(c\cdot x); \lambda^{-1} u_0)$.
The morphism $\id_T \times \pi$ descends to
\[
 \pi_C \colon \widetilde{\mathcal{Y}} \longrightarrow Y_{\mathrm{loc}}
 = (T \times X_{\mathrm{loc}})/C.
\]
Because $C$ acts freely on $T$, the natural projection
$q_C \colon T \times \widetilde{\mathcal{X}} \to \widetilde{\mathcal{Y}}$
is a finite \'etale Galois $C$-torsor of DM stacks. Therefore
$\widetilde{\mathcal{Y}}$ is a smooth separated DM stack of pure
dimension $N_Y$ with trivial generic stabilizer, $\pi_C$ is proper and
birational and an isomorphism over $Y_{\mathrm{loc}} \setminus W_{\mathrm{loc}}$,
and the reduced preimage $(\pi_C^{-1}(W_{\mathrm{loc}}))_{\mathrm{red}}$
is the smooth Cartier divisor
\[
 \mathcal{D}_{C,\ast} := \{u_0 = 0\}
 = \bigl[(T \times \mathcal{D}_\ast)/C\bigr]
 \subset \widetilde{\mathcal{Y}}
\]
with coarse moduli space $D_{C,\ast} := (T \times D_\ast)/C$. Pulling
back along the finite \'etale covers $q_C$ and
$T \times X_{\mathrm{loc}} \to Y_{\mathrm{loc}}$, equation~\eqref{eq:stack-canon}
descends to
\begin{equation}
 K_{\widetilde{\mathcal{Y}}}
 = \pi_C^* K_{Y_{\mathrm{loc}}} + (A - 1)\mathcal{D}_{C,\ast}.
 \label{eq:descended-canon}
\end{equation}

\emph{Step 2 (Stabilizers and inertia sectors).}
Since $C$ is cyclic and commutes with $\CC^*$, the group $C \times \CC^*$
is abelian. Hence conjugation is trivial and the inertia stack
$I\widetilde{\mathcal{Y}}$ decomposes over elements
$(c,\lambda) \in C \times \CC^*$. Because $C$ acts freely on $T$, every
fixed point $(t_0, x; u_0)$ of $(c,\lambda)$ must satisfy $c = 1$. Thus
\[
 \Stab_{C\times\CC^*}(t_0, x; u_0) = \{1\} \times \Stab_{\CC^*}(x; u_0),
\]
so the sectors are indexed by grading elements alone.
\begin{itemize}
\item $\lambda = 1$ gives the untwisted sector $\widetilde{\mathcal{Y}}$,
whose intersection with $(\pi_C^{-1}(W_{\mathrm{loc}}))_{\mathrm{red}}$ is
$\mathcal{D}_{C,\ast}$ (coarse space $D_{C,\ast} = (T \times D_\ast)/C$).
\item $\lambda = e^{2\pi i\alpha} \neq 1$ forces $u_0 = 0$ (since
$\lambda^{-1} u_0 = u_0$) and $x \in (V_{I(\alpha)} \cap \{f=0\})\setminus\{0\}$,
which is nonempty precisely when $\alpha \in \mathcal{A}_{\mathrm{all}}$
and $Z_{I(\alpha)} \neq \emptyset$. Each such $\alpha$ gives a twisted
sector
\[
 \mathcal{Z}_{C,\alpha} := \bigl[(T \times \mathcal{Z}_{I(\alpha)})/C\bigr]
 \subset \mathcal{D}_{C,\ast},
\]
where $\mathcal{Z}_{I(\alpha)} = [((V_{I(\alpha)}\cap\{f=0\})\setminus\{0\})/\CC^*]$,
with coarse moduli space $Z_{C,\alpha} := (T \times Z_{I(\alpha)})/C$
(taking coarse moduli spaces commutes with finite quotients by the
universal property of coarse spaces).
\end{itemize}

\emph{Step 3 (Comparison of log pairs, sector shifts and integrality).}
We use Yasuda's transformation rule and its log-pair formulation
\cite[Theorems~3.41 and~4.19, Definitions~4.1 and~4.16]{yas}.
Write $\mathfrak R^{1/e}$ for his semiring of convergent stacks with
fractional Tate powers, taking $e$ divisible by all stabilizer orders.
The comparison takes place in
$\overline{\mathfrak R}^{1/e}=\mathfrak R^{1/e}\cup\{\infty\}$.
Its equivalence relation includes a geometric fibre relation
\cite[Definition~3.3 and \S 3.8]{yas}. We claim no lift of this
comparison to $\widehat{\mathcal M}_\CC$.

Compare $(Y_{\mathrm{loc}},0)$ supported on $W_{\mathrm{loc}}$ with
$(\widetilde{\mathcal Y},-(A-1)\mathcal D_{C,\ast})$ supported on
$\mathcal D_{C,\ast}$. The smooth common stack is
$\widetilde{\mathcal Y}$ itself, with proper birational maps $\pi_C$
and $\id$. Their inverse images of the supports agree set-theoretically,
and~\eqref{eq:descended-canon} identifies the log canonical pullbacks.
Thus the two supported invariants $\Sigma$ agree. On the variety side
we may compute $\Sigma$ on an ordinary log resolution with boundary
$-K_{\mathrm{rel}}$ as in Lemma~\ref{lem:formal-descent}. On the smooth
stack side we integrate over twisted arcs centered on $\mathcal D_{C,\ast}$,
omitting the negligible locus contained in the divisor
\cite[Propositions~3.24 and~3.25]{yas}.

Fix a sector $\alpha \in \{0\} \cup \mathcal{A}_{\mathrm{all}}$ with
$Z_{I(\alpha)} \neq \emptyset$ (writing $Z_{I(0)} := D_\ast$), and let
$l := \ord(e^{2\pi i\alpha}) \ge 1$. A twisted arc in sector $\alpha$ is
a representable morphism
$\tilde{\gamma} \colon \mathcal{D}_l := [\Spec \CC[[t^{1/l}]]/\mu_l]
\to \widetilde{\mathcal{Y}}$ sending the canonical generator
$\zeta_l = e^{2\pi i/l} \in \mu_l$ to $(1, e^{2\pi i\alpha})$.
For $\alpha \in \mathcal{A}_{\mathrm{all}}$, at any point
$p \in \mathcal{Z}_{C,\alpha}$ the tangent space splits $\mu_l$-equivariantly
as $T_p \widetilde{\mathcal{Y}} = T_p \mathcal{D}_{C,\ast} \oplus
\mathcal{N}_{\mathcal{D}_{C,\ast}/\widetilde{\mathcal{Y}}, p}$.
The $\mu_l$-action on the normal line $\CC_{u_0}$ is multiplication by
$e^{-2\pi i\alpha} = e^{2\pi i\nu(\alpha)}$, where $\nu(\alpha) := 1 - \alpha
\in (0,1)$, while on $T_p \mathcal{D}_{C,\ast} \cong T_{t_0} T \oplus
T_{[x]} \mathcal{D}_\ast$ the exact sequences~\eqref{eq:tangent-exact-seq}
(together with the trivial $\mu_l$-action on the $s$-dimensional factor
$T_{t_0} T$) show that the multiset of fractional $\mu_l$-weights on
$T_p \mathcal{D}_{C,\ast}$ consists of $s$ zeros together with
$\{\{\alpha w_1\},\dots,\{\alpha w_r\}\}$ minus one~$0$ (from
$\mathcal{E}_p$) and $\{\alpha d\}$ (from $\CC_f$). Hence the codimension
of $\mathcal{Z}_{C,\alpha}$ in $\widetilde{\mathcal{Y}}$ is
$c(\alpha) + 1$ with $c(\alpha) := (r-2) - \dim Z_{I(\alpha)}$
(independent of $s$), and its tangent age is $b(\alpha) + \nu(\alpha)$
with $b(\alpha) := \sum_{i=1}^r \{\alpha w_i\} - \{\alpha d\}$.
In the codimension-minus-age shift convention of~\cite[\S 3.9]{yas},
the sector shift is
\[
 s(\alpha) := \bigl(c(\alpha) + 1\bigr) - \bigl(b(\alpha) + \nu(\alpha)\bigr)
 = \age\bigl(e^{-2\pi i\alpha} \mid T_p\widetilde{\mathcal{Y}}\bigr),
\]
which is unchanged by product with $T$ and free $C$-descent. Because
$\mu_l$ acts on $u_0$ by $e^{2\pi i\nu(\alpha)}$, the order
$\ord_{\mathcal{D}_{C,\ast}}(\tilde{\gamma})$ equals $n + \nu(\alpha)$
for an integer $n \ge 0$ (when $\alpha \in \mathcal{A}_{\mathrm{all}}$)
or $n \ge 1$ (when $\alpha = 0$, where $\nu(0) = 0$ and $s(0) = 0$).
Let $\mu_{\alpha,n}$ be Yasuda's measure of this exact-contact
cylinder in sector $\alpha$. Expanding the stack integral gives
\begin{equation}
 \Sigma_{W_{\mathrm{loc}}}(Y_{\mathrm{loc}},0)
 = \sum_{n\ge 1} \LL^{-(A-1)n}\mu_{0,n}
 + \sum_{\substack{\alpha\in\mathcal{A}_{\mathrm{all}} \\ Z_{I(\alpha)}\neq\emptyset}}
   \sum_{n\ge 0} \LL^{s(\alpha) - (A-1)(n + \nu(\alpha))}\mu_{\alpha,n}.
 \label{eq:yasuda-expanded}
\end{equation}
The shift and boundary order must be combined before taking signed
Hodge coefficients. For $\alpha\ne0$, Lemma~\ref{lem:dichotomy} gives
$\dim Z_{I(\alpha)} = |I(\alpha)| - 2$ in
Case~A ($|I(\alpha)| \ge 2$) and $|I(\alpha)| - 1$ in Case~B, so in both
cases $c(\alpha) = r - |I(\alpha)| - \mathbf{1}_{\alpha d \notin \ZZ}$.
Applying $\{-y\} = \mathbf{1}_{y\notin\ZZ} - \{y\}$ to $y = \alpha w_i$
and $y = \alpha d$ together with $\nu(\alpha) = 1 - \alpha$ yields
\[
 c(\alpha) - b(\alpha) + A\alpha
 = \sum_{i=1}^r \{(1-\alpha)w_i\} - \{(1-\alpha)d\} + A\bigl(1 - (1-\alpha)\bigr)
 = \kappa(1 - \alpha) \in \ZZ_{\ge 1},
\]
and hence
\begin{equation}
 s(\alpha) - (A - 1)\bigl(n + \nu(\alpha)\bigr)
 = \kappa(1 - \alpha) + 1 - A - (A - 1)n \in \ZZ.
 \label{eq:yasuda-int-exp}
\end{equation}

\emph{Step 4 (Twisted jets and stabilization).}
We first restrict the stack of jets to each stratum of fixed stabilizer
order and then pass to the coarse space. This order of operations
matters because a closed stratum need not be flat over the sector.
On the exact-contact locus a nonzero leading coefficient will remove
the stabilizer, allowing stabilization one coefficient at a time.

\emph{4a. Stabilizer strata and contact conditions.}
Fix $\alpha \in \{0\} \cup \mathcal{A}_{\mathrm{all}}$ with
$Z_{I(\alpha)} \neq \emptyset$ (writing $Z_{I(0)} := D_\ast$,
$\mathcal{Z}_{I(0)} := \mathcal{D}_\ast$, $\mathcal{Z}_{C,0} := \mathcal{D}_{C,\ast}$,
and $Z_{C,0} := D_{C,\ast}$), set $a := \dim Z_{I(\alpha)}$
(so $a = r - 2$ when $\alpha = 0$), and recall
$l := \ord(e^{2\pi i\alpha}) \ge 1$. Because $C$ commutes with $\CC^*$,
the $\CC^*$-stabilizer $\mu_m = \Stab_{\CC^*}(x)$ is constant on
$C$-orbits and satisfies $l \mid m$ for every $[x] \in Z_{I(\alpha)}$.
Stratify $Z_{I(\alpha)} = \bigsqcup_m Z_{I(\alpha)}^{(m)}$ into the
finitely many nonempty $C$-stable smooth locally closed subvarieties
$Z_{I(\alpha)}^{(m)} := \{[x] \in Z_{I(\alpha)} : \Stab_{\CC^*}(x) = \mu_m\}$
with $l\mid m$. Here the indices $m,m'$ of stabilizer strata divide at least one weight. For $m = 1$ (which occurs only when $\alpha = 0$),
$Z_{I(0)}^{(1)} = D_\ast \setminus \bigcup_{m'\ge 2} Z_{I(1/m')}$, while
for $m \ge 2$, $Z_{I(\alpha)}^{(m)}$ is obtained from the quasi-smooth
closed locus $Z_{I(1/m)}$ of Lemma~\ref{lem:dichotomy} by removing the
strictly larger stabilizer loci $Z_{I(1/m')}$ for $m \mid m'$, $m' > m$.
Each nonempty stratum has pure dimension $a'\le a$ by
Lemma~\ref{lem:dichotomy}. Its smoothness also follows from the
fixed-locus chart in Step~4b below.
At the stack level, let $\mathcal{Z}_{I(\alpha)}^{(m)} \subset
\mathcal{Z}_{I(\alpha)} \subset \mathcal{D}_\ast$ be the corresponding
smooth locally closed substack with exact $\CC^*$-stabilizer $\mu_m$, and
set
\[
 \mathcal{Z}_{C,\alpha}^{(m)} := \bigl[(T \times \mathcal{Z}_{I(\alpha)}^{(m)})/C\bigr]
 \subset \mathcal{Z}_{C,\alpha} \subset \mathcal{D}_{C,\ast}.
\]
Passing to coarse moduli spaces gives a finite smooth stratification
\[
 Z_{C,\alpha} = \bigsqcup_m Z_{C,\alpha}^{(m)},
 \qquad
 Z_{C,\alpha}^{(m)} := \bigl(T \times Z_{I(\alpha)}^{(m)}\bigr)/C,
\]
with $\dim Z_{C,\alpha}^{(m)} = s + a'$, and the coarse-space map
$\mathcal{Z}_{C,\alpha}^{(m)} \to Z_{C,\alpha}^{(m)}$ is a $\mu_m$-gerbe
(an isomorphism when $m = 1$).

For $q\in\frac1l\ZZ_{\ge0}$ define the truncated disc by
\[
 D_{l,q}=\Spec(\CC[\tau]/(\tau^{lq+1})),\qquad \tau=t^{1/l}.
\]
The action on points is $\tau\mapsto\zeta_l\tau$, so the left action
on functions sends $\tau$ to $\zeta_l^{-1}\tau$. Let
$\mathcal{J}_q^{(\alpha)}(\widetilde{\mathcal{Y}})$ be the Deligne--Mumford
stack of representable twisted $q$-jets in sector $\alpha$,
\[
 \tilde{\gamma}_q \colon \bigl[D_{l,q} / \mu_l\bigr]
 \longrightarrow \widetilde{\mathcal{Y}},
\]
sending $\zeta_l \in \mu_l$ to $(1, e^{2\pi i\alpha})$ on stabilizers at~$0$,
with coarse moduli space $J_q^{(\alpha)}(\widetilde{\mathcal{Y}})$.
Fix an integer $n$ ($n \ge 1$ if $\alpha = 0$, $n \ge 0$ if $\alpha \neq 0$)
and an integer $K > n$. For every $q \in \frac{1}{l}\ZZ$ with $q \ge K$,
let $\mathcal{J}_q^{(\alpha, \ge n)}(\widetilde{\mathcal{Y}}) \subset
\mathcal{J}_q^{(\alpha)}(\widetilde{\mathcal{Y}})$ be the closed substack
where the pullback of the ideal sheaf $\mathcal{O}_{\widetilde{\mathcal{Y}}}(-\mathcal{D}_{C,\ast})$
maps into $(t^{n + \nu(\alpha)})$ (that is,
$\ord_{\mathcal{D}_{C,\ast}}(\tilde{\gamma}_q) \ge n + \nu(\alpha)$, and the same
definition gives $\mathcal{J}_q^{(\alpha,\ge n+1)}(\widetilde{\mathcal{Y}})$,
where for $\alpha \neq 0$ and $q = K = n + 1$ the ideal $(t^{K+\nu(\alpha)})$
vanishes in $\mathcal{O}(D_{l,K})$ and imposes $u_0 \equiv 0$ on $D_{l,K}$),
and let $J_q^{(\alpha,\ge n)}(\widetilde{\mathcal{Y}})$ be its coarse moduli
space. Since $n + \nu(\alpha) > 0$, restriction to $B\mu_l \hookrightarrow
[D_{l,q}/\mu_l]$ yields an evaluation morphism
$\mathrm{ev}_0 \colon \mathcal{J}_q^{(\alpha,\ge n)}(\widetilde{\mathcal{Y}})
\to \mathcal{Z}_{C,\alpha}$. For each nonempty stratum
$\mathcal{Z}_{C,\alpha}^{(m)} \hookrightarrow \mathcal{Z}_{C,\alpha}$,
define the locally closed restricted substack
\[
 \mathcal{J}_K^{(\alpha,\ge n)}(\widetilde{\mathcal{Y}})\big|_{\mathcal{Z}_{C,\alpha}^{(m)}}
 := \mathcal{J}_K^{(\alpha,\ge n)}(\widetilde{\mathcal{Y}})
    \times_{\mathcal{Z}_{C,\alpha}} \mathcal{Z}_{C,\alpha}^{(m)},
\]
and let $E_n^{(m)}$ (written $E_n$ when $m$ is fixed) be its coarse moduli
space, with induced morphism
\[
 f_n \colon E_n^{(m)} \longrightarrow Z_{C,\alpha}^{(m)}.
\]
We show that $f_n$ is an \'etale-locally trivial fibre bundle with fibre
$\AAf^{D_K(n)}/\mu_m$, where
\begin{equation}
 D_K(n) := \begin{cases}
  N_Y K - n + 1 & \text{if } \alpha = 0 \quad (n \ge 1), \\
  N_Y K - n     & \text{if } \alpha \in \mathcal{A}_{\mathrm{all}} \quad (n \ge 0),
 \end{cases}
 \label{eq:fiber-dim}
\end{equation}
and likewise $f_{n+1} \colon E_{n+1}^{(m)} \to Z_{C,\alpha}^{(m)}$ (the coarse
moduli space of
$\mathcal{J}_K^{(\alpha,\ge n+1)}(\widetilde{\mathcal{Y}})|_{\mathcal{Z}_{C,\alpha}^{(m)}}$)
has fibre $\AAf^{D_K(n)-1}/\mu_m$ with $D_K(n) - 1 \ge 2$ (since $N_Y \ge 3$
and $K \ge n + 1$).

\emph{4b. Local quotient charts.}
We record the local quotient presentation of twisted $q$-jets on any
smooth $\mu_{m'}$-variety $M$ with $l \mid m'$ and fixed inclusion
$\iota_\alpha \colon \mu_l \hookrightarrow \mu_{m'}$ ($\zeta_l \mapsto e^{2\pi i\alpha}$).
For an arbitrary $\CC$-scheme $S$ and any $q \in \frac{1}{l}\ZZ_{\ge 0}$, an
$S$-object of $\mathcal{J}_q^{(\alpha)}([M/\mu_{m'}])$ consists of a
$\mu_l$-equivariant (right) $\mu_{m'}$-torsor $P \to S \times D_{l,q}$ together
with a $\mu_{m'}$-equivariant, $\mu_l$-invariant morphism
$\tilde{\gamma} \colon P \to M$ in sector $\alpha$. By topological invariance
of the \'etale site for the nilpotent closed immersion
$S \times \{0\} \hookrightarrow S \times D_{l,q}$, $P$ is canonically
isomorphic to $P_0 \times D_{l,q}$ for $P_0 := P|_{S\times\{0\}} \to S$. Since
$\mu_{m'}$ is abelian and $D_{l,q}$ is connected, $\zeta \in \mu_l$ acts on
$P_0 \times D_{l,q}$ by $(p_0, \tau) \mapsto (p_0 \cdot \iota_\alpha(\zeta), \zeta\tau)$.
By adjunction, $\tilde{\gamma}$ corresponds functorially to a
$\mu_{m'}$-equivariant morphism $P_0 \to J_q^{(\alpha)}(M)$, where
$J_q^{(\alpha)}(M) := \underline{\operatorname{Hom}}^{\mu_l}(D_{l,q}, M)$ is
the scheme parametrizing $\mu_l$-equivariant morphisms $D_{l,q} \to M$
(i.e., $\tilde{\gamma}(p_0, \zeta\tau) = \iota_\alpha(\zeta)\cdot\tilde{\gamma}(p_0,\tau)$).
This gives a canonical equivalence of stacks
\begin{equation}
 \mathcal{J}_q^{(\alpha)}\bigl([M/\mu_{m'}]\bigr)
 \xrightarrow{\;\sim\;}
 \bigl[J_q^{(\alpha)}(M) / \mu_{m'}\bigr].
 \label{eq:local-jet-quotient}
\end{equation}

Now pick any point of $Z_{C,\alpha}^{(m)}$ and lift it to
$(t_0, [x_0]) \in T \times Z_{I(\alpha)}^{(m)}$. Let
$J := \{i : (x_0)_i \neq 0\}$. Since $\Stab_{\CC^*}(x_0) = \mu_m$, we
have $\gcd_{i\in J} w_i = m$, so there exist $e_i \in \ZZ$ with
$\sum_{i\in J} e_i w_i = m$. On the affine Zariski open set
$V_J := \{x \in \AAf^r : x_i \neq 0 \;\forall i\in J\}$, the Laurent
monomial $M(x) := \prod_{i\in J} x_i^{e_i}$ is nowhere vanishing of
weighted degree~$m$. After rescaling the lift $x_0$ in its $\CC^*$-orbit so
that $M(x_0) = 1$, the slice
$S_J := \{x \in V_J \cap \{f=0\} : M(x) = 1\}$ is smooth and affine of
dimension $r - 2$, contains $x_0$, and gives an open substack
$\mathcal{U}_J := [((V_J \cap \{f=0\})\times \AAf^1_{u_0})/\CC^*]
\cong [(S_J \times \AAf^1_{u_0})/\mu_m] \subset \widetilde{\mathcal{X}}$.
Because $x_i \neq 0$ for all $i \in J$, every $x \in S_J$ has
$\Stab_{\CC^*}(x) \subset \mu_m$. Hence the constant-stabilizer locus
$S_J^{(m)} := \{x \in S_J : \Stab_{\CC^*}(x) = \mu_m\}$ equals the
exact fixed locus $S_J^{\mu_m}$ and is smooth, as is the fixed locus of any finite group on a smooth
complex variety. Averaging functions gives a surjection
$\mathcal{O}(S_J)^{\mu_m}\twoheadrightarrow\mathcal{O}(S_J^{\mu_m})$.
Thus the fixed locus embeds as a reduced closed subscheme of the
slice quotient. Its image is exactly the part of $Z_{I(\alpha)}^{(m)}$
with $x_i\ne0$ for all $i\in J$, with the reduced structure.
This also supplies the asserted smooth charts for the stratum.
Diagonalizing the finite abelian action of $\mu_m$ on $T_{x_0} S_J$
refines the $\mu_l$-eigenspace decomposition into the trivial $\mu_m$-space
(dimension $a'$), the $\mu_l$-trivial but $\mu_m$-nontrivial directions
(dimension $a - a'$), and the $\mu_l$-nontrivial directions (dimension
$c(\alpha) = r - 2 - a$). Choosing $\mu_m$-eigenvector functions in
$\mathcal{O}_{S_J, x_0}$ whose differentials form a dual basis produces a
$\mu_m$-invariant Zariski open neighborhood $U_0 \subset S_J$ of $x_0$
and a $\mu_m$-equivariant \'etale morphism
\[
 \psi \colon U_0 \longrightarrow \AAf^{a'} \times \AAf^{a - a'} \times \AAf^{c(\alpha)},
\]
where $\mu_m$ acts trivially on $\AAf^{a'}$ and diagonally on
$\AAf^{a-a'} \times \AAf^{c(\alpha)}$. Because $U_0^{\mu_m} = U_0 \cap S_J^{(m)}$
is smooth of pure dimension $a'$, it is an open-and-closed union of
connected components of the smooth $a'$-dimensional preimage
$\psi^{-1}(\AAf^{a'}\times\{0\}\times\{0\})$. Shrinking $U_0$ by deleting
the closed $\mu_m$-stable complement
$\psi^{-1}(\AAf^{a'}\times\{0\}\times\{0\}) \setminus U_0^{\mu_m}$
(which does not contain $x_0$) ensures
$\psi^{-1}(\AAf^{a'}\times\{0\}\times\{0\}) = U_0^{\mu_m} = U_0 \cap S_J^{(m)}$
scheme-theoretically (when $m = 1$, $a' = a = r - 2$, $c(0) = 0$, and
$U_0^{\mu_1} = U_0$).

Choose an affine open neighborhood $U_T \subset T$ of $t_0$ with an
\'etale map $\phi_T \colon U_T \to \AAf^s$, and set
\[
 M_1 := U_T \times U_0 \times \AAf^1_{u_0},
 \qquad
 Z_1 := M_1^{\mu_m} \cap \{u_0 = 0\} = U_T \times U_0^{\mu_m} \times \{0\}
\]
(noting $Z_1 = M_1^{\mu_m}$ when $m \ge 2$, whereas intersecting with
$\{u_0 = 0\}$ restricts inside $\mathcal{D}_{C,\ast}$ when $m = 1$).
Because $q_C \colon T \times \widetilde{\mathcal{X}} \to \widetilde{\mathcal{Y}}$
is a finite \'etale $C$-torsor and $[M_1/\mu_m] \hookrightarrow T \times \widetilde{\mathcal{X}}$
is an open substack, the composite $[M_1/\mu_m] \to \widetilde{\mathcal{Y}}$ is
representable and \'etale, the map $U_T \times U_0^{\mu_m} \to Z_{C,\alpha}^{(m)}$
is \'etale, and $[Z_1/\mu_m] \xrightarrow{\sim} \mathcal{Z}_{C,\alpha}^{(m)}
\times_{Z_{C,\alpha}^{(m)}} (U_T \times U_0^{\mu_m})$ is a $2$-Cartesian
diagram of $\mu_m$-gerbes (for all $m \ge 1$). For any $\CC$-scheme $S$,
pulling back $[M_1/\mu_m] \to \widetilde{\mathcal{Y}}$ along
$S \times [D_{l,K}/\mu_l] \to \widetilde{\mathcal{Y}}$ and passing to the
finite \'etale $\mu_l$-cover $S \times D_{l,K} \to S \times [D_{l,K}/\mu_l]$,
the infinitesimal lifting criterion for \'etale morphisms across
$S \times \{0\} \hookrightarrow S \times D_{l,K}$ yields unique
$\mu_l$-equivariant lifts that descend to $S \times [D_{l,K}/\mu_l]$.
Thus the stack pullback of
$\mathcal{J}_K^{(\alpha,\ge n)}(\widetilde{\mathcal{Y}})|_{\mathcal{Z}_{C,\alpha}^{(m)}}$
along the \'etale morphism $U_T \times U_0^{\mu_m} \to Z_{C,\alpha}^{(m)}$ is
canonically equivalent to
\[
 \mathcal{J}_K^{(\alpha,\ge n)}([M_1/\mu_m])\big|_{[Z_1/\mu_m]}
 := \mathcal{J}_K^{(\alpha,\ge n)}([M_1/\mu_m])
    \times_{[(M_1^{\mu_l}\cap\{u_0=0\})/\mu_m]} [Z_1/\mu_m].
\]
Coarse spaces of tame DM stacks commute with flat base change.
Thus the coarse space of this restricted stack is the pullback of
$E_n^{(m)}$ to $U_T\times U_0^{\mu_m}$.
Apply~\eqref{eq:local-jet-quotient} with $M=M_1$, $m'=m$ and
$q=K$. Restriction of the centre to $[Z_1/\mu_m]$ then gives
\[
 \mathcal{J}_K^{(\alpha,\ge n)}([M_1/\mu_m])\big|_{[Z_1/\mu_m]}
 \xrightarrow{\;\sim\;}
 \bigl[J_K^{(\alpha,\ge n)}(M_1; Z_1) / \mu_m\bigr],
\]
where $J_K^{(\alpha,\ge n)}(M_1; Z_1) := J_K^{(\alpha,\ge n)}(M_1)
\times_{M_1^{\mu_l}\cap\{u_0=0\}} Z_1$ is the scheme parametrizing
$\mu_l$-equivariant morphisms $D_{l,K} \to M_1$ centered in $Z_1$ with
$\ord(u_0) \ge n + \nu(\alpha)$. Passing to coarse moduli spaces gives
$E_n^{(m)} \times_{Z_{C,\alpha}^{(m)}} (U_T \times U_0^{\mu_m})
\xrightarrow{\sim} J_K^{(\alpha,\ge n)}(M_1; Z_1)/\mu_m$.

\emph{4c. Fibre dimension and reduction.}
Put
\[
 \begin{aligned}
 M_2 &:= \AAf^s \times \AAf^{a'} \times \AAf^{a-a'} \times \AAf^{c(\alpha)} \times \AAf^1_{u_0},\\
 Z_2 &:= M_2^{\mu_m} \cap \{u_0 = 0\}
      = \AAf^s \times \AAf^{a'} \times \{0\} \times \{0\} \times \{0\}.
 \end{aligned}
\]
The morphism $\Phi := \phi_T \times \psi \times \id_{\AAf^1_{u_0}} \colon M_1 \to M_2$
is $\mu_m$-equivariant and \'etale with $\Phi^{-1}(Z_2) = Z_1$
scheme-theoretically for all $m \ge 1$. For any $\CC$-scheme $T'$, the
infinitesimal lifting criterion for $\Phi$ across
$T' \times \{0\} \hookrightarrow T' \times D_{l,K}$ yields a canonical
$\mu_m$-equivariant scheme isomorphism
$J_K^{(\alpha,\ge n)}(M_1; Z_1) \xrightarrow{\sim}
Z_1 \times_{Z_2} J_K^{(\alpha,\ge n)}(M_2; Z_2)$.
We count the coefficients through level $K$.
\begin{itemize}
\item each of the $s + a'$ coordinates on $\AAf^s \times \AAf^{a'}$ has
fixed $t^0$-term (the base point) and $K$ free coefficients ($t^1,\dots,t^K$);
\item each of the $a - a'$ coordinates on $\AAf^{a-a'}$ is $\mu_l$-invariant
and vanishes at $t = 0$ (since the $0$-jet lies in $Z_1$),
contributing $K$ free coefficients ($t^1,\dots,t^K$);
\item each of the $c(\alpha)$ coordinates on $\AAf^{c(\alpha)}$ has
nonzero $\mu_l$-weight $a_j \in (0,1)$, contributing $K$ free coefficients
($t^{a_j}, t^{1+a_j}, \dots, t^{K-1+a_j}$);
\item the normal coordinate $u_0$ has expansion
$\sum_{j=0}^{K-1} c_j t^{j + \nu(\alpha)}$ (for $\alpha \neq 0$) or
$\sum_{j=1}^K c_j t^j$ (for $\alpha = 0$, since $c_0 = 0$ on
$\mathcal{D}_{C,\ast}$). Imposing $\ord(u_0) \ge n + \nu(\alpha)$ sets
$c_0 = \cdots = c_{n-1} = 0$ (for $\alpha \neq 0$, leaving $K - n$ free
coefficients) or $c_1 = \cdots = c_{n-1} = 0$ (for $\alpha = 0$, leaving
$K - n + 1$ free coefficients). The same count at $n + 1$ leaves $K - n - 1$
(even when $K = n + 1$, where $c_0 = \cdots = c_n = 0$ leaves $0$) or
$K - n$ free coefficients.
\end{itemize}
The tangential count is
\[
 (s+a'+(a-a')+c(\alpha))K=(s+r-2)K=(N_Y-1)K.
\]
Adding the normal coefficients gives
total fibre dimension $D_K(n)$ as in~\eqref{eq:fiber-dim} (and
$D_K(n+1) = D_K(n) - 1$)---independent of both $m$ and $a'$. Since $\mu_m$
acts trivially on the base $Z_1 \cong U_T \times U_0^{\mu_m}$ and linearly
on $\AAf^{D_K(n)}$, taking the $\mu_m$-quotient yields the \'etale local
trivialization
\[
 E_n^{(m)} \times_{Z_{C,\alpha}^{(m)}} (U_T \times U_0^{\mu_m})
 \xrightarrow{\;\sim\;}
 (U_T \times U_0^{\mu_m}) \times \bigl(\AAf^{D_K(n)}/\mu_m\bigr).
\]
Affineness descends along the \'etale cover of the base, so
$E_n^{(m)}$ and $E_{n+1}^{(m)}$ are schemes. Furthermore, because
$\mathcal{J}_K^{(\alpha,\ge n)}(\widetilde{\mathcal{Y}})|_{\mathcal{Z}_{C,\alpha}^{(m)}}
\hookrightarrow \mathcal{J}_K^{(\alpha,\ge n)}(\widetilde{\mathcal{Y}})$
is a locally closed immersion of tame DM stacks (closed over the open
preimage of an open subset $U_m \subset Z_{C,\alpha}$ in which
$Z_{C,\alpha}^{(m)}$ is closed) and taking coarse moduli spaces preserves
closed immersions in characteristic~$0$ (exactness of finite-group invariants
on \'etale charts), the induced morphism
$E_n^{(m)} \hookrightarrow J_K^{(\alpha,\ge n)}(\widetilde{\mathcal{Y}})$ is a
locally closed immersion bijective on $\CC$-points onto the preimage of
$Z_{C,\alpha}^{(m)}$. Since $E_n^{(m)}$ is \'etale-locally isomorphic to the
normal (hence reduced) variety
$(U_T \times U_0^{\mu_m}) \times (\AAf^{D_K(n)}/\mu_m)$, $E_n^{(m)}$ is
reduced and therefore coincides canonically with the reduced fibre product
\[
 E_n^{(m)} \xrightarrow{\;\sim\;}
 \bigl(J_K^{(\alpha,\ge n)}(\widetilde{\mathcal{Y}})
   \times_{Z_{C,\alpha}} Z_{C,\alpha}^{(m)}\bigr)_{\mathrm{red}}
\]
(and similarly
$E_n^{(m)} \setminus E_{n+1}^{(m)} \xrightarrow{\sim}
(J_K^{(\alpha,n)}(\widetilde{\mathcal{Y}}) \times_{Z_{C,\alpha}} Z_{C,\alpha}^{(m)})_{\mathrm{red}}$,
where $J_K^{(\alpha,n)} := J_K^{(\alpha,\ge n)} \setminus J_K^{(\alpha,\ge n+1)}$).

\emph{4d. Exact contact and elementary truncations.}
We now prove stabilization on the open substack
$\mathcal{J}_q^{(\alpha,n)}(\widetilde{\mathcal{Y}}) :=
\mathcal{J}_q^{(\alpha,\ge n)}(\widetilde{\mathcal{Y}}) \setminus
\mathcal{J}_q^{(\alpha,\ge n+1)}(\widetilde{\mathcal{Y}})$ for every
$q \in \frac{1}{l}\ZZ$ with $q \ge K > n$. Cover $T \times \mathcal{Z}_{I(\alpha)}$
by open substacks $U_T \times \mathcal{U}_J \cong [M_J/\mu_{m_J}] \subset
T \times \widetilde{\mathcal{X}}$, where $M_J := U_T \times S_J \times \AAf^1_{u_0}$
is smooth and affine (every chart meeting $T \times \mathcal{Z}_{I(\alpha)}$
satisfies $l \mid m_J$). By~\eqref{eq:local-jet-quotient},
$\mathcal{J}_q^{(\alpha,\ge n)}([M_J/\mu_{m_J}]) \simeq
[J_q^{(\alpha,\ge n)}(M_J)/\mu_{m_J}]$ with $J_q^{(\alpha,\ge n)}(M_J)$ affine.
Since $q \ge K > n$ implies $n + \nu(\alpha) \le q$, the leading coefficient
$c_n$ of $u_0$ at $t^{n+\nu(\alpha)}$ appears in $D_{l,q}$, and on the
principal open locus $J_q^{(\alpha,n)}(M_J) := \{c_n \neq 0\} \subset
J_q^{(\alpha,\ge n)}(M_J)$ the faithful
action $\xi \cdot c_n = \xi^{-1} c_n$ of $\mu_{m_J} \subset \CC^*$ is free.
Hence $\mathcal{J}_q^{(\alpha,n)}([M_J/\mu_{m_J}])$ is represented by the
affine scheme $J_q^{(\alpha,n)}(M_J)/\mu_{m_J}$. Thus
$\mathcal{J}_q^{(\alpha,n)}(T \times \widetilde{\mathcal{X}})$ is a scheme
whose $0$-jet projection to the projective variety $T \times Z_{I(\alpha)}$ is
affine, hence quasi-projective. Because $T \times \widetilde{\mathcal{X}}
\xrightarrow{\sim} \widetilde{\mathcal{Y}} \times_{T/C} T$ and topological
invariance of the \'etale site for $S \hookrightarrow S \times (D_{l,q}/\mu_l)$
pulls every $C$-torsor on $S \times (D_{l,q}/\mu_l)$ back from $S$, we obtain
a representable finite \'etale $C$-torsor
$\mathcal{J}_q^{(\alpha,n)}(T \times \widetilde{\mathcal{X}})
\xrightarrow{\sim} \mathcal{J}_q^{(\alpha,n)}(\widetilde{\mathcal{Y}}) \times_{T/C} T$.
Since the quotient of a quasi-projective scheme by a free finite group action
is a quasi-projective scheme, $\mathcal{J}_q^{(\alpha,n)}(\widetilde{\mathcal{Y}})$
has trivial stabilizers everywhere, coincides with its quasi-projective coarse
moduli scheme $J_q^{(\alpha,n)}(\widetilde{\mathcal{Y}})$, and carries a
universal representable twisted $q$-jet
$\tilde{\gamma}_q^{\mathrm{univ}} \colon J_q^{(\alpha,n)}(\widetilde{\mathcal{Y}})
\times [D_{l,q}/\mu_l] \to \widetilde{\mathcal{Y}}$.

Let $\tilde\gamma_0^{\mathrm{univ}}$ denote the restriction of the
universal $K$-jet to $B\mu_l\hookrightarrow[D_{l,K}/\mu_l]$ over the
level-$K$ base. At higher levels we use its pullback by $\tau_{q,K}$.

For integers $K'>K>n$ factor the map from level $K'$ to level $K$
into $l(K'-K)$ elementary
$(1/l)$-step truncations
\[
 \tau_{q+1/l,q} \colon J_{q+1/l}^{(\alpha,n)}(\widetilde{\mathcal{Y}})
 \longrightarrow J_q^{(\alpha,n)}(\widetilde{\mathcal{Y}}),
 \qquad q \in \tfrac{1}{l}\ZZ,\quad K \le q < K'.
\]
For each such $q$, the ideal
$I_q := (t^{q+1/l})/(t^{q+2/l}) = \CC \cdot t^{q+1/l} \subset
\CC[t^{1/l}]/(t^{q+2/l})$ satisfies both $I_q^2 = 0$ (since
$2(q + 1/l) \ge q + 2/l$) and $(t^{1/l}) \cdot I_q = 0$. Hence its
$\mathcal{O}(D_{l,q})$-module structure factors through
$\mathcal{O}(D_{l,q})/(t^{1/l}) = \CC$ (pushforward along
$B\mu_l \hookrightarrow [D_{l,q}/\mu_l]$) and is one-dimensional. With the left action on sections, $(g\cdot f)(z)=f(g^{-1}z)$,
its character is $\chi_{lq+1}^{-1}$, where $\chi_k(\zeta_l)=\zeta_l^k$.
Thus a tangent line of character $\chi_w$ contributes to the invariant
derivations exactly for $w\equiv lq+1\bmod l$, in agreement with
the coefficient of $(t^{1/l})^{lq+1}$ in~\eqref{eq:local-jet-quotient}.
The sector and exact contact are already fixed at level $q\ge K$.
Work on an affine scheme $S$ mapping to a chart
$J_q^{(\alpha,n)}(M_J)/\mu_{m_J}$ in the \'etale cover above.
By~\eqref{eq:local-jet-quotient} we have a finite \'etale
$\mu_{m_J}$-torsor $P_0\to S$ and a $\mu_{m_J}$-equivariant,
$\mu_l$-invariant map $P_0\times D_{l,q}\to M_J$.
Smoothness of $M_J$ and affineness of $P_0$ give a lift to
$P_0\times D_{l,q+1/l}$. Since the thickening is square-zero, the
lifts form an affine torsor under derivations into
$\mathcal O_{P_0}\otimes_\CC I_q$. Averaging a lift over the finite
group $\mu_{m_J}\times\mu_l$ in this affine space gives a lift with
the required equivariance. Differences of equivariant lifts are
precisely the invariant derivations. These descriptions agree on
overlaps by \'etale pullback of differentials.
Therefore $\tau_{q+1/l,q}$ is an \'etale torsor under the locally free sheaf
\[
 \begin{aligned}
 \mathcal{F}_q
 &:= \mathcal{H}om_{\mu_l}\bigl(
   (\tilde{\gamma}_0^{\mathrm{univ}})^* \Omega^1_{\widetilde{\mathcal{Y}}}, I_q\bigr)\\
 &\cong \bigl((\tilde{\gamma}_0^{\mathrm{univ}})^* T_{\widetilde{\mathcal{Y}}}
   \otimes_\CC I_q\bigr)^{\mu_l}
 \cong \tau_{q,K}^* \mathcal{W}_{lq+1 \bmod l},
 \end{aligned}
\]
where for each $k \in \ZZ/l\ZZ$ we define the locally free sheaf
$\mathcal{W}_k := ((\tilde{\gamma}_0^{\mathrm{univ}})^* T_{\widetilde{\mathcal{Y}}}
\otimes_\CC \chi_k^{-1})^{\mu_l}$ on $J_K^{(\alpha,n)}(\widetilde{\mathcal{Y}})$.
By Step~3, the multiset of $\mu_l$-eigenvalues on $T_p\widetilde{\mathcal{Y}}$
is constant on $\mathcal{Z}_{C,\alpha}$, so each $\mathcal{W}_k$ has constant
rank $\rho_k := \operatorname{rank}(\mathcal{W}_k)$, and the isotypic decomposition
$(\tilde{\gamma}_0^{\mathrm{univ}})^* T_{\widetilde{\mathcal{Y}}}
\cong \bigoplus_{k \in \ZZ/l\ZZ} \mathcal{W}_k \otimes \chi_k$ yields
$\sum_{k \in \ZZ/l\ZZ} \rho_k = N_Y$.
Cover $J_K^{(\alpha,n)}(\widetilde{\mathcal{Y}})$ by affine Zariski opens
$U$ simultaneously trivializing $\mathcal{W}_0, \dots, \mathcal{W}_{l-1}$.
We induct over the $l(K'-K)$ elementary steps. If
$U_q := \tau_{q,K}^{-1}(U) \cong U \times \AAf^{d_q}$ (hence affine), then
$\mathcal{F}_q|_{U_q}$ is trivial of rank $\rho(q) := \rho_{lq+1 \bmod l}$
and $H^1_{\text{\'et}}(U_q, \mathcal{F}_q|_{U_q}) =
H^1_{\mathrm{Zar}}(U_q, \mathcal{F}_q|_{U_q}) = 0$, giving
$U_{q+1/l} \cong U_q \times \AAf^{\rho(q)} \cong U \times \AAf^{d_q + \rho(q)}$.
Over each full integer step ($l$ consecutive residue classes $lq + 1 \pmod l$)
the ranks sum to $N_Y$, so $\tau_{K',K}^{-1}(U) \cong U \times \AAf^{N_Y(K'-K)}$
and $\tau_{K',K}$ is a Zariski-locally trivial $\AAf^{N_Y(K'-K)}$-bundle.

\emph{4e. The cylinder measure.}
Over any algebraically closed extension $L/\CC$, lift the centre to
an affine chart $M_J$ and trivialize the finite torsor there.
Successive lifts exist by the preceding argument. They give an
equivariant arc because
$L[[\tau]]=\varprojlim_q L[\tau]/(\tau^{lq+1})$ and $M_J$ is affine.
Thus the truncation map from $\{\tilde{\gamma} \in \mathcal{J}_\infty^{(\alpha)}(\widetilde{\mathcal{Y}}) :
\ord_{\mathcal{D}_{C,\ast}}(\tilde{\gamma}) = n + \nu(\alpha)\}$ onto
$J_K^{(\alpha,n)}(\widetilde{\mathcal{Y}})$ is surjective. Thus
$\mu_{\alpha,n}$ is represented by the scheme
$J_K^{(\alpha,n)}(\widetilde{\mathcal{Y}})$ with shift $-N_YK$
\cite[Definition~3.16 and Remark~3.17]{yas}. Independently, the bundle
calculation proves that the ordinary source class
\[
 M_{\alpha,n}:=[J_K^{(\alpha,n)}(\widetilde{\mathcal{Y}})]\LL^{-N_Y K}
 \in\mathcal M_\CC
\]
is independent of the integer $K>n$. Since
$\dim J_K^{(\alpha,n)}(\widetilde{\mathcal{Y}})\le N_Y-1+D_K(n)$,
equations~\eqref{eq:yasuda-int-exp} and~\eqref{eq:fiber-dim} bound
the dimension including all shifts in each term of~\eqref{eq:yasuda-expanded}
by $C_\alpha-An$, where $C_0=N_Y$ and
$C_\alpha=N_Y-A+\kappa(1-\alpha)$ for $\alpha\ne0$.
There are finitely many sectors and $A\ge1$. Thus the right side
converges in $\mathfrak R^{1/e}$. The same estimate gives convergence
for the separate series of shifted scheme classes $M_{\alpha,n}$
in $\widehat{\mathcal M}_\CC$. This estimate alone gives no comparison
of that series with the ordinary resolution in this ring.

\emph{Step 5 (Hodge realization and summation).}
Fix $m$, put $D := D_K(n)$, and consider the \'etale-locally trivial
bundle $f_n \colon E_n := E_n^{(m)} \to B := Z_{C,\alpha}^{(m)}$ with
fibre $F := \AAf^D/\mu_m$ (noting $D > D_K(n) - 1 \ge 2$). Since
$\mu_m$ acts linearly on $\AAf^D$ (hence preserves the complex
orientation of $\AAf^D$),
\[
 H_c^q(F; \QQ) \cong H_c^q(\AAf^D; \QQ)^{\mu_m}
 = \begin{cases} \QQ(-D) & \text{if } q = 2D, \\ 0 & \text{if } q \neq 2D. \end{cases}
\]
By compactly supported base change and the local product charts,
the underlying constructible complex of $R(f_n)_!\QQ_{E_n}^H$ has
only one ordinary cohomology sheaf, a rank-one local system in
degree $2D$. On the smooth base $B$ its perverse degree is
$2D+\dim B$, since a local system shifted by $[\dim B]$ is perverse.
The associated variation $\mathcal V$ is pure of type $(D,D)$.
Because $F = \AAf^D/\mu_m$ is an
irreducible normal complex variety of dimension $D$, its singular locus
has complex dimension $\le D - 1$ (real dimension $\le 2D - 2$), so
excision gives
\[
 H_c^{2D}(F; \ZZ) \xleftarrow{\;\sim\;} H_c^{2D}(F_{\mathrm{reg}}; \ZZ)
 \cong \ZZ,
\]
canonically generated by the complex orientation class of the connected
complex $D$-manifold $F_{\mathrm{reg}}$. Every biholomorphic transition
automorphism of $F$ preserves this orientation and therefore acts as $+1$
on $H_c^{2D}(F;\ZZ)$. Hence the underlying $\QQ$-local system of $\mathcal{V}$ has trivial
monodromy, forcing $R(f_n)_! \QQ_{E_n}^H \cong \QQ_B^H(-D)[-2D]$ in
$D^b\mathrm{MHM}(B)$. Taking compactly supported hypercohomology gives
isomorphisms of mixed Hodge structures
$H_c^i(E_n;\QQ) \cong H_c^{i-2D}(B;\QQ)(-D)$ for all $i$, and hence
\[
 \Hd(E_n; u,v) = t^{D_K(n)} \Hd(Z_{C,\alpha}^{(m)}; u,v).
\]
The same argument for $E_{n+1} = E_{n+1}^{(m)}$ (with fibre
$\AAf^{D_K(n)-1}/\mu_m$ of dimension $D_K(n) - 1 \ge 2$)
gives $\Hd(E_{n+1}; u,v) = t^{D_K(n)-1} \Hd(Z_{C,\alpha}^{(m)}; u,v)$.
Because the open complements
$E_n^{(m)} \setminus E_{n+1}^{(m)} \cong
(J_K^{(\alpha,n)}(\widetilde{\mathcal{Y}}) \times_{Z_{C,\alpha}} Z_{C,\alpha}^{(m)})_{\mathrm{red}}$
partition $J_K^{(\alpha,n)}(\widetilde{\mathcal{Y}})$ into finitely many
locally closed subschemes, subtracting $E_{n+1}^{(m)}$ from $E_n^{(m)}$,
summing over the finitely many stabilizer strata $m$ (using additivity of
$\Hd$ and independence of $D_K(n)$ from $m$), and dividing by $t^{N_Y K}$ yields
\[
 \Hd(M_{\alpha,n})
 = \begin{cases}
  (t - 1) t^{-n} \Hd(D_{C,\ast}; u,v) & \text{if } \alpha = 0 \;(n \ge 1), \\
  (1 - t^{-1}) t^{-n} \Hd(Z_{C,\alpha}; u,v) & \text{if } \alpha \in \mathcal{A}_{\mathrm{all}} \;(n \ge 0).
 \end{cases}
\]

To realize~\eqref{eq:yasuda-expanded}, use the composite
\[
 \mathfrak R^{1/e}\longrightarrow\mathfrak S^{1/e}
 \longrightarrow \widehat K_0(\mathrm{MHS}^{1/e}),
 \qquad
 \{\mathcal V\}\LL^a\longmapsto
 \sum_i(-1)^i[H_c^i(V;\QQ)\otimes\QQ(-a)],
\]
where $V$ is the coarse space of a finite-type stack $\mathcal V$
and the completion is by weight
\cite[Propositions~3.12 and~3.14, \S 3.8]{yas}.
On the ordinary resolution $h$ we have
$h^{-1}(W_{\mathrm{loc}})=\bigcup_aD_a$ set-theoretically.
Thus the term $J=\emptyset$ vanishes. Each contact vector
$(m_a)_{a\in J}$ with $m_a\ge1$ contributes the class of
$(D_J^\circ\cap h^{-1}(W_{\mathrm{loc}}))\times(\CC^*)^{|J|}$
with shift $-\sum_{a\in J}(b_a+1)m_a$, by the ordinary normal
coordinate count of Lemma~\ref{lem:formal-descent}. On the right,
Step~4 gives the schemes defining $M_{\alpha,n}$. All total
shifts are integral by~\eqref{eq:yasuda-int-exp}.

\emph{Coefficient comparison.}
For a scheme of dimension $d'$ with integral shift $j$, the
bidegrees satisfy $\max(p,q)\le d'+j$ and $p+q\le2(d'+j)$.
On the ordinary side $d'+j\le N_Y-\sum_{a\in J}(b_a+1)m_a$.
On the stack side $d'+j\le C_\alpha-An$ by Step~4e.
These bounds prove convergence in Yasuda's semiring on both sides,
so the common value in Step~3 is finite. They also give convergence
of both signed series for $F^\bullet$.

Fix integers $p,q$. Only finitely many terms on either side can
satisfy $2(d'+j)\ge p+q$. Project the equality of Hodge realizations
to weight $p+q$ and evaluate the additive functional
\[
 [H]\longmapsto (-1)^{p+q}
 \dim_\CC\operatorname{Gr}_F^p\operatorname{Gr}_{p+q}^W H_\CC .
\]
Here $\operatorname{Gr}_F$ refers to the Hodge filtration. All
summands under comparison have integral bidegrees, since the
\emph{total} shift is integral. The sign is unchanged by shifting
both indices by $j$. Together with the alternating cohomological
sign in the realization this gives exactly the coefficient of $u^pv^q$.
Thus the two signed series agree in the $F^\bullet$-completion
coefficient by coefficient. This argument requires no continuous map
from the whole weight completion to the Laurent series completion.

The left side is precisely the expansion of
$\Hst(Y_{\mathrm{loc}};W_{\mathrm{loc}};u,v)$ from the ordinary
resolution, and on the right each $\mu_{\alpha,n}$ contributes
$\Hd(M_{\alpha,n})$ times the indicated power of $t$.

The untwisted sector contributes
\[
 (t - 1)\sum_{n\ge 1} t^{-n A} \Hd(D_{C,\ast}; u,v)
 = \frac{t - 1}{t^A - 1} \Hd(D_{C,\ast}; u,v)
 = \frac{1}{[A]_t} \Hd(D_{C,\ast}; u,v).
\]
Each nonempty twisted sector $\alpha \in \mathcal{A}_{\mathrm{all}}$
contributes, by~\eqref{eq:yasuda-int-exp} and
$(1 - t^{-1})t^{1-A}/(1 - t^{-A}) = (t-1)/(t^A - 1) = 1/[A]_t$,
\[
 (1 - t^{-1})\sum_{n\ge 0} t^{\kappa(1-\alpha) + 1 - A - A n}
 \Hd(Z_{C,\alpha}; u,v)
 = \frac{t^{\kappa(1-\alpha)}}{[A]_t}\,\Hd(Z_{C,\alpha}; u,v).
\]
Reindex by $\alpha\mapsto1-\alpha$, which preserves $Z_{I(\alpha)}$
and $Z_{C,\alpha}$. By K\"unneth and passage to $C$-invariants,
\[
 \begin{aligned}
 \Hd(D_{C,\ast})&=\pairH{\Hd^C(T)}{\Hd^C(D_\ast)}{C},\\
 \Hd(Z_{C,\alpha})&=\pairH{\Hd^C(T)}{\Hd^C(Z_{I(\alpha)})}{C}.
 \end{aligned}
\]
Empty sectors contribute zero. Injectivity of the localization map
proved before Lemma~\ref{lem:formal-descent} now gives
\eqref{eq:descended-stack-integral} as an identity of rational functions.
\end{proof}

\subsection{The local defect}

For $A > 0$, recall $S_x^G := \Hst^G(X^\circ;\{x\})$ for the local stringy
contribution, write $I_x^G$ for the signed Hodge polynomial of the stalk
$i_x^* \mathrm{IC}_X^H[-n]$ at $x$, and
$\Delta_{\mathrm{loc}}^G(X,x;u,v) := S_x^G - I_x^G$. For the weighted
Jacobian algebra $R_f := \CC[x_1,\dots,x_r]/(\partial_1 f,\dots,\partial_r f)$,
define right $G$-representations
\[
 B_{r-1-\sigma,\sigma-1}
 := (R_f)_{\sigma d - W} \otimes \bigl(\det(G \mid \AAf^r) \cdot \chi_f^{-\sigma}\bigr)
 \qquad (2 \le \sigma \le r - 2),
\]
and for each Case~A stratum with $|I| \ge 3$ and reduced data
$g_I = \gcd_{i\in I} w_i$, $w'_I = w_I/g_I$, $d'_I = d/g_I$,
$W'_I = \sum_{i\in I} w'_i$, define
\[
 B^{(I)}_{|I|-1-\tau,\tau-1}
 := (R_{f_I})_{\tau d'_I - W'_I} \otimes \bigl(\det(G \mid V_I) \cdot \chi_f^{-\tau}\bigr)
 \qquad (1 \le \tau \le |I| - 1),
\]
where the grading on $R_{f_I}$ uses the reduced weights $w'_I$.

\begin{theorem}[Closed-form equivariant local defect]
\label{thm:general-r-defect}
Assume~\ref{hyp:weights}--\ref{hyp:germ} with $A>0$.
In the localization of $R(G)[u,v]$ at the polynomials $[k]_t$
for $k\ge1$, the local equivariant defect is
\begin{align}
 \Delta_{\mathrm{loc}}^G(X,x;u,v)
 &= \left(\frac{[r-1]_t}{[A]_t} - 1\right)\one_G
    - \frac{t[A-1]_t}{[A]_t}
      \sum_{\sigma=2}^{r-2} B_{r-1-\sigma,\,\sigma-1}\,u^{r-1-\sigma}v^{\sigma-1}
    \nonumber\\
 &\quad + \frac{1}{[A]_t}\sum_{\alpha \in \mathcal{A}_{\mathrm{all}}}
      t^{\kappa(\alpha)} \Hd^G(Z_{I(\alpha)}; u,v),
 \label{eq:general-r-defect}
\end{align}
where the empty sectors give zero and Case~B contributes as in
Lemma~\ref{lem:dichotomy}. In Case~A with $|I|=2$ use the permutation
character on $Z_I$ (its trace at $g$ is $\#Z_I^g$). For $|I|\ge3$
in Case~A use
\[
 \Hd^G(Z_{I(\alpha)}; u,v)
 = [|I(\alpha)| - 1]_t \cdot \one_G
 + \sum_{\tau=1}^{|I(\alpha)|-1} B^{(I(\alpha))}_{|I(\alpha)|-1-\tau,\,\tau-1}\,
   u^{|I(\alpha)|-1-\tau} v^{\tau-1}.
\]
Moreover, $M^G(u,v) := [A]_t \Delta_{\mathrm{loc}}^G(X,x;u,v) \in R(G)[u,v]$
satisfies $M^G(0,0)=0$ and the duality relation
\begin{equation}
 t^{A+r-2} M^G(v^{-1}, u^{-1}) = M^G(u,v)
 \qquad \text{in } R(G)[u,v].
 \label{eq:M-pd}
\end{equation}
\end{theorem}

For Brieskorn singularities the comparison with
\cite[Theorem~4.2]{schep} requires a sign change. Their local stringy
$E$-function is the dimension of $(\Delta_{\mathrm{loc}}^G+I_x^G)(-u,-v)$.

\begin{proof}
\emph{Step 1 (Equivariant local stringy contribution).}
Set
\[
 P_x^G(u,v) := \Hd^G(D_\ast; u,v)
 + \sum_{\alpha \in \mathcal{A}_{\mathrm{all}}}
   t^{\kappa(\alpha)} \Hd^G(Z_{I(\alpha)}; u,v)
 \in R(G)[u,v].
\]
For any element $g \in G$, let $C = \langle g \rangle$ of order $m$ and
take the free $C$-varieties $T_N = E \times F_m^N$ ($0 \le N < m$) of
Lemma~\ref{lem:vandermonde}. Combining
Proposition~\ref{prop:free-descent}(2)--(3) (applied to $X^\circ$ with
centre $W_0 = \{x\}$), Lemma~\ref{lem:formal-descent}, and
Proposition~\ref{prop:stack-integral} gives, for every $0 \le N < m$,
\[
 \begin{aligned}
 \pairH{\Hd^C(T_N)}{\Res^G_C S_x^G}{C}
 &= \Hst(Y_N^\circ; W_N)\\
 &= \Hst(Y_{N,\mathrm{loc}}; W_{N,\mathrm{loc}})\\
 &= \pairH{\Hd^C(T_N)}{\Res^G_C (P_x^G / [A]_t)}{C}.
 \end{aligned}
\]
Hence $R := \Res^G_C([A]_t S_x^G - P_x^G)$ satisfies
$\pairH{\Hd^C(T_N)}{R}{C} = 0$ for all $0 \le N < m$, so
Lemma~\ref{lem:vandermonde} forces $R = 0$. Since $g \in G$ was
arbitrary, $S_x^G = P_x^G / [A]_t$.

\emph{Step 2 (Griffiths--Steenbrink residues).}
On $D_\ast \subset \PP(w_1,\dots,w_r)$, the Lefschetz results recalled
in the proof of Lemma~\ref{lem:dichotomy} and invariance of the ample
class under $G$ give the non-primitive
cohomology $[r-1]_t \cdot \one_G$. For the weighted Euler field
$\mathcal{E} = \sum_{i=1}^r w_i x_i \partial_i$, put
$\Omega := \iota_{\mathcal{E}}(dx_1 \wedge \cdots \wedge dx_r)$. Since
$G$ commutes with the grading, $g_*\mathcal{E} = \mathcal{E}$ and
$g^*\Omega = \det(g\mid\AAf^r)\,\Omega$. For $1\le\sigma\le r-1$,
the weighted residue isomorphism~\cite[\S 4, Lemma~5]{steen77}
(see also~\cite{cox}) is
\[
 (R_f)_{\sigma d-W}
 \xrightarrow{\ \sim\ }
 \operatorname{Gr}_F^{r-1-\sigma}H^{r-2}_{\mathrm{prim}}(D_\ast;\CC),
 \qquad [P]\longmapsto
 \left[\Res_{D_\ast}\!\left(\frac{P\Omega}{f^\sigma}\right)\right].
\]
The degree makes the form of weight zero. Changing the representative
by a Jacobian relation reduces the pole order modulo exact forms,
so the change vanishes on this associated graded piece. Purity
identifies the target with $H^{r-1-\sigma,\sigma-1}_{\mathrm{prim}}(D_\ast)$.
Pullback commutes with residue and satisfies
\[
 g^*\!\left(\frac{P\Omega}{f^\sigma}\right)
 = \det(g\mid\AAf^r)\,\chi_f(g)^{-\sigma}\,\frac{(g^* P)\Omega}{f^\sigma},
\]
giving the right $G$-representation $B_{r-1-\sigma,\sigma-1}$. Because
$A = W - d > 0$, we have $d - W < 0$, so $(R_f)_{d-W} = 0$ (the $\sigma=1$
piece vanishes), and complex conjugation forces the $\sigma = r - 1$
piece to vanish as well. Thus
\[
 \Hd^G(D_\ast; u,v) = [r-1]_t \cdot \one_G
 + \sum_{\sigma=2}^{r-2} B_{r-1-\sigma,\,\sigma-1}\,u^{r-1-\sigma} v^{\sigma-1}.
\]
Applying the same argument to $f_I$ on $V_I$ with reduced weights $w'_I$
(noting that $\mathcal{E}'_I = g_I^{-1}\mathcal{E}|_{V_I}$ is still
$G$-invariant and $f_I(g\cdot x) = \chi_f(g) f_I(x)$) yields the stated
formula for $\Hd^G(Z_{I(\alpha)};u,v)$ when $|I(\alpha)| \ge 3$ in Case~A.
Here the extreme terms $\tau = 1$ and $\tau = |I(\alpha)| - 1$ must be
retained because $d'_I - W'_I$ need not be negative.

\emph{Step 3 (Equivariant intersection-cohomology stalk).}
Put $n = r - 1$. By M.~Saito's theory of mixed Hodge
modules~\cite[Proposition~2.19 and Theorem~3.21]{saito90}, the
intersection Hodge module $\mathrm{IC}_X^H$ is the unique pure
polarizable Hodge module with strict support $X$ extending the constant
variation $\QQ^H_{X_{\mathrm{reg}}}[n]$. Its analytification and the
stalk functor $i_x^*$ are local in the complex-analytic category.
By uniqueness and functoriality, the $G$-equivariant analytic
identification $(X,x)^{\mathrm{an}} \cong (X_{\mathrm{loc}},0)^{\mathrm{an}}$
induces a $G$-equivariant isomorphism of mixed Hodge structures
$\mathcal{H}^k(i_x^* \mathrm{IC}_X^H[-n]) \cong
\mathcal{H}^k(i_0^* \mathrm{IC}_{X_{\mathrm{loc}}}^H[-n])$ for all $k$.

On $X_{\mathrm{loc}}$, let $j \colon X_{\mathrm{loc}}^\circ :=
X_{\mathrm{loc}} \setminus \{0\} \hookrightarrow X_{\mathrm{loc}}$.
Consider the adjunction map
$\mathrm{IC}_{X_{\mathrm{loc}}}^H[-n]\to Rj_*\QQ^H_{X_{\mathrm{loc}}^\circ}$.
After rational realization the isolated-point construction of the
intersection complex identifies this map with the inclusion of the
\emph{classical} truncation through degree $n-1$. Thus on applying
$i_0^*$ the map induces isomorphisms in degrees $k<n$ and the source
vanishes for $k\ge n$. These statements hold for mixed Hodge structures
because the forgetful functor is exact and faithful.
The canonical restriction morphism
$H^k(X_{\mathrm{loc}}^\circ;\QQ) \to
\mathcal{H}^k(i_0^* Rj_* \QQ^H_{X_{\mathrm{loc}}^\circ})$ is a
$G$-equivariant morphism of mixed Hodge structures. To check it on
underlying vector spaces, take a $G$-invariant Hermitian norm with
orthogonal weight spaces. Along each positive real grading orbit
the norm increases strictly from zero to infinity. Thus
$X_{\mathrm{loc}}^\circ$ is equivariantly homeomorphic to the link
times $(0,\infty)$, with the norm as second coordinate. A punctured
ball cuts out the same link times $(0,\delta)$, so restriction to
each such neighborhood and hence to the stalk is an isomorphism.

To compute $H^k(X_{\mathrm{loc}}^\circ;\QQ)$, recall that
$X_{\mathrm{loc}}^\circ = \widetilde{X}_{\mathrm{coarse}} \setminus D_\ast$
is the complement of the zero section $i \colon D_\ast \hookrightarrow
\widetilde{X}_{\mathrm{coarse}}$. Both $\widetilde{X}_{\mathrm{coarse}}$
and $D_\ast$ are $V$-manifolds (rational homology manifolds of dimensions
$n$ and $n-1$), so their constant Hodge modules are self-dual up to Tate
twist. Verdier duality in $D^b\mathrm{MHM}$ gives
$i^! \QQ^H_{\widetilde{X}_{\mathrm{coarse}}} \cong \QQ^H_{D_\ast}(-1)[-2]$.
Because $\widetilde{X}_{\mathrm{coarse}}$ deformation-retracts onto
$D_\ast$ by scaling $u_0 \mapsto s u_0$, the localization triangle yields
the $G$-equivariant Gysin sequence of mixed Hodge structures
\begin{multline*}
 \cdots \longrightarrow H^{k-2}(D_\ast;\QQ)(-1) \xrightarrow{\;\smile(-h)\;}
 H^k(D_\ast;\QQ) \longrightarrow H^k(X_{\mathrm{loc}}^\circ;\QQ) \\
 \longrightarrow H^{k-1}(D_\ast;\QQ)(-1) \xrightarrow{\;\smile(-h)\;}
 H^{k+1}(D_\ast;\QQ) \longrightarrow \cdots,
\end{multline*}
where $-h = c_1(\mathcal{O}_{\mathcal{D}_\ast}(-1)) \in H^2(D_\ast;\QQ)(1)$
is a negative rational multiple of the ample hyperplane class.
Indeed, compute the self-intersection of the zero section on the
line bundle over $\mathcal D_\ast$. Passing to coarse spaces preserves
rational cohomology by the vanishing of higher rational cohomology
of finite stabilizers. The Thom class agrees at the generic point
of the divisor, where the stabilizer is trivial by
Proposition~\ref{prop:general-r-canon}(1), fixing its normalization.
Applying weak and hard Lefschetz as in Step~2 gives the following maps
on the $(n-1)$-dimensional $V$-manifold $D_\ast$.
\begin{itemize}
\item for $0 \le k \le n - 1$, the map
$\smile(-h) \colon H^{k-1}(D_\ast)(-1) \to H^{k+1}(D_\ast)$ is injective
(trivial if $k-1$ is odd; an isomorphism onto the ambient ray if $k-1$ is
even and $< n-2$, or by hard Lefschetz when $k = n-1$ and $n$ is even);
\item $\smile(-h) \colon H^{k-2}(D_\ast)(-1) \to H^k(D_\ast)$ is an
isomorphism for $1 \le k \le n - 2$, has cokernel $H^0(D_\ast) = \one_G$
for $k = 0$, and has cokernel $H^{n-1}_{\mathrm{prim}}(D_\ast)$ for
$k = n - 1 = r - 2$.
\end{itemize}
In degree $k = r - 2$, each primitive piece $B_{r-1-\sigma,\sigma-1}$ has
bidegree $(p,q) = (r-1-\sigma, \sigma-1)$ with $p + q = r - 2 = k$, so
the sign $(-1)^{k+p+q} = (-1)^{2(r-2)} = +1$ is positive in both parities
of $r$. Hence
\[
 I_x^G(u,v) = \one_G
 + \sum_{\sigma=2}^{r-2} B_{r-1-\sigma,\,\sigma-1}\,u^{r-1-\sigma}v^{\sigma-1}.
\]
Subtracting $I_x^G$ from $S_x^G = P_x^G/[A]_t$ and using
$1/[A]_t - 1 = -t[A-1]_t/[A]_t$ gives~\eqref{eq:general-r-defect}.

\emph{Step 4 (Vanishing at the origin and equivariant Poincar\'e duality).}
Since $r - 1 \ge 3$, $A \ge 1$, and every $\kappa(\alpha) \ge 1$ by
Proposition~\ref{prop:general-r-canon}(3), evaluating $M^G = [A]_t
\Delta_{\mathrm{loc}}^G$ at $u = v = 0$ yields
$M^G(0,0) = ([r-1]_0 - [A]_0)\one_G = 0$.

Consider the involution $\mathcal{P}(u,v)\mapsto
t^{A+r-2}\mathcal{P}(v^{-1},u^{-1})$.
\begin{itemize}
\item $([r-1]_t - [A]_t)\one_G$ maps to
$(t^A[r-1]_t - t^{r-1}[A]_t)\one_G = ([r-1]_t - [A]_t)\one_G$ (verified
by multiplying by $t - 1$);
\item for $p+q=r-2$, the monomial $u^pv^q$ becomes
$t^{-(r-2)}u^pv^q$ under the variable substitution. The remaining
factor $t^A$ takes $-t^{-1}[A-1]_{t^{-1}}$ to $-t[A-1]_t$.
The whole primitive contribution is fixed, also when $A=1$.
\item for each nonempty sector $\alpha \in \mathcal{A}_{\mathrm{all}}$,
pairing $\alpha$ with $1 - \alpha$ gives
\[
 \begin{aligned}
 \kappa(\alpha)+\kappa(1-\alpha)
 &= A+r-|I(\alpha)|-\mathbf{1}_{\alpha d\notin\ZZ}\\
 &= A+r-2-\dim Z_{I(\alpha)},
 \end{aligned}
\]
so by equivariant Poincar\'e duality~\eqref{eq:equiv-pd} on the
quasi-smooth projective $G$-orbifold $Z_{I(\alpha)} = Z_{I(1-\alpha)}$
(using the sum of traces also for a finite set of points),
\begin{align*}
 t^{A+r-2} t^{-\kappa(\alpha)} \Hd^G(Z_{I(\alpha)}; v^{-1}, u^{-1})
 &= t^{\kappa(1-\alpha) + \dim Z_{I(\alpha)}} \Hd^G(Z_{I(\alpha)}; v^{-1}, u^{-1}) \\
 &= t^{\kappa(1-\alpha)} \Hd^G(Z_{I(1-\alpha)}; u,v).
\end{align*}
\end{itemize}
Summing over all terms proves~\eqref{eq:M-pd}.
\end{proof}

\section{Milnor monodromy and the projective action}
\label{sec:milnor-ade}

\subsection{Central extension and weight splitting}
If $\chi_f$ is nontrivial, an element of $G$ can carry the fibre
$\{f=1\}$ to another level of $f$. A compensating grading scalar
returns it to the original fibre. The ambiguity in that scalar is
precisely the group generated by weighted Milnor monodromy.

\begin{proposition}[Central extension and weight splitting]
\label{prop:milnor-central-ext}
Assume~\ref{hyp:weights}--\ref{hyp:group} and $A > 0$. Define
\[
 \widetilde{G} := \{(g,\lambda) \in G \times \CC^* : \lambda^d \chi_f(g) = 1\},
 \qquad
 (g,\lambda) \cdot x := \lambda^w(gx).
\]
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textup{(Central extension and weighted Milnor monodromy.)}
$\widetilde{G}$ is a finite group of order $d|G|$ fitting into the
central extension
\[
 1 \longrightarrow \mu_d \longrightarrow \widetilde{G}
 \xrightarrow{\;\pi\;} G \longrightarrow 1
 \qquad \bigl(\zeta \mapsto (1,\zeta),\;\; \pi(g,\lambda) = g\bigr),
\]
whose class in $H^2(G,\mu_d)$ is the Kummer coboundary
$\delta(\chi_f^{-1})$ of $1 \to \mu_d \to \CC^* \xrightarrow{(\cdot)^d}
\CC^* \to 1$. Hence $\pi$ splits if and only if
$\chi_f \in \operatorname{Hom}(G,\CC^*)^d$. The action of $\widetilde{G}$
preserves the affine Milnor fibre $F := \{f = 1\} \subset \AAf^r$, on
which $\mu_d$ acts faithfully as the cyclic group generated by the
weighted Milnor monodromy $m_f(x_i) = e^{2\pi i w_i/d} x_i$ ($m_f^d = \id$).
\item \textup{(Equivariant weight decomposition and identification of
$B_{r-1-\sigma,\sigma-1}$.)}
On $V_f := \widetilde{H}^{r-1}(F;\QQ) = H^{r-1}(F;\QQ)$, the monodromy
$T_f := m_f^*$ is semisimple of order dividing $d$ (so
$N_f := \log(T_f)_u = 0$), and the $\mu_d$-eigenspace splitting
$V_f = V_{f,\neq 1} \oplus V_{f,1}$ is a $\widetilde{G}$-equivariant
direct sum of pure Hodge structures of weights $r-1$ and $r$,
respectively. Moreover, $\mu_d$ acts trivially on
$V_{f,1} = H^{r-1}(F;\QQ)^{\mu_d}$, and the Poincar\'e residue along
$D_\ast = \{x_0 = 0\}$ in
$\overline{F} := \{f(x) - x_0^d = 0\} \subset \PP(1,w_1,\dots,w_r)$
induces a canonical $G$-equivariant isomorphism of pure Hodge structures
\[
 V_{f,1} \xrightarrow{\;\sim\;} H^{r-2}_{\mathrm{prim}}(D_\ast;\QQ)(-1),
\]
whose $(r-\sigma,\sigma)$-Hodge piece ($2 \le \sigma \le r-2$) is
$B_{r-1-\sigma,\sigma-1}(-1)$.
\item \textup{(Projective factorization.)}
The central subgroup $\mu_d \triangleleft \widetilde{G}$ acts trivially
on $D_\ast$, on every inertia stratum $Z_{I(\alpha)}$, and on every
representation $B_{r-1-\sigma,\sigma-1}$ and
$B^{(I)}_{|I|-1-\tau,\tau-1}$ in Theorem~\ref{thm:general-r-defect}.
Every local representation in $\Delta_{\mathrm{loc}}^G(X,x;u,v)$ factors
through the image of $G$ in $\Aut(D_\ast)$. Consequently one may compute
local characters using the $\widetilde{G}$-action preserving $f$
literally. For these representations inflated along $\pi$, invariant
dimensions are unchanged.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Because $G$ commutes with $\lambda^w$, $(g,\lambda)\cdot x = \lambda^w(gx)$
defines a homomorphism $\widetilde{G} \to \GL_r(\CC)$ satisfying
$f((g,\lambda)\cdot x) = \lambda^d \chi_f(g) f(x) = f(x)$, so
$\widetilde{G}$ preserves $F = \{f = 1\}$. As the fibre product of
$\chi_f^{-1} \colon G \to \CC^*$ and $(\cdot)^d \colon \CC^* \to \CC^*$,
$\widetilde{G}$ is finite of order $d|G|$ and realizes the Kummer
extension with class $\delta(\chi_f^{-1}) \in H^2(G,\mu_d)$, which splits
iff $\chi_f \in \operatorname{Hom}(G,\CC^*)^d$. Since $f(0) = 0$, the
polynomial $f - 1$ has nonzero constant term and is divisible by no $x_i$,
so $F \cap (\CC^*)^r \neq \emptyset$. Primitivity $\gcd(w_1,\dots,w_r)=1$
forces $\mu_d$ to act faithfully on $F$, generated by $m_f$.

(2) Since $r \ge 4$, reduced and unreduced $(r-1)$-st cohomology of $F$
coincide. Quasi-smoothness of $f$ and $d > \max_i w_i \ge 1$ imply
$\{d(f - x_0^d) = 0\} = \{df = 0, x_0^{d-1} = 0\} = \{0\} \subset \AAf^{r+1}$,
so $\overline{F} \subset \PP(1,w_1,\dots,w_r)$ is a projective
$V$-manifold~\cite[\S\S 2,4, Theorem~1]{steen77} containing the
quasi-smooth divisor $D_\ast = \{x_0 = 0\}$ with open complement
$F = \overline{F} \setminus D_\ast$. Let $\widetilde{G}$ act on
$\overline{F}$ by $(g,\lambda)\cdot[x_0:x] = [x_0:\lambda^w(gx)]$.
Because both $\overline{F}$ and $D_\ast$ are $V$-manifolds, Verdier
duality gives $i^!\QQ^H_{\overline{F}} \cong \QQ^H_{D_\ast}(-1)[-2]$ and
hence the $\widetilde{G}$-equivariant Gysin--localization exact sequence
of rational mixed Hodge structures
\begin{multline*}
 H^{r-3}(D_\ast)(-1) \xrightarrow{\;i_\ast\;} H^{r-1}(\overline{F})
 \longrightarrow H^{r-1}(F)\\
 \xrightarrow{\;\Res\;} H^{r-2}(D_\ast)(-1)
 \xrightarrow{\;i_\ast\;} H^r(\overline{F}).
\end{multline*}
By weak Lefschetz as in the proof of Lemma~\ref{lem:dichotomy} and
Poincar\'e duality on $\overline F$ and $D_\ast$, in both parities of
$r \ge 4$ we have
$\coker(i_\ast) = H^{r-1}_{\mathrm{prim}}(\overline{F};\QQ)$ and
$\ker(i_\ast) = H^{r-2}_{\mathrm{prim}}(D_\ast;\QQ)(-1)$. When $r$ is
even, $H^{r-3}(D_\ast) = 0$ while $i_\ast$ maps $h^{(r-2)/2}$ onto
$H^r(\overline{F}) \cong \QQ(-r/2)$. When $r$ is odd, $H^r(\overline{F}) = 0$
while $i_\ast$ maps $H^{r-3}(D_\ast)(-1) \cong \QQ(-(r-1)/2)$ onto the
span of $h^{(r-1)/2}$ in $H^{r-1}(\overline{F})$. Thus we obtain a
$\widetilde{G}$-equivariant short exact sequence
\[
 0 \longrightarrow H^{r-1}_{\mathrm{prim}}(\overline{F};\QQ)
 \longrightarrow V_f \xrightarrow{\;\Res\;}
 H^{r-2}_{\mathrm{prim}}(D_\ast;\QQ)(-1) \longrightarrow 0.
\]
On $\overline{F}$, $(1,\zeta) \in \mu_d$ acts by
$[x_0:\zeta^w x] = [\zeta^{-1}x_0 : x]$, so $[x_0:x] \mapsto [x]$
identifies $\overline{F}/\mu_d$ with $\PP(w_1,\dots,w_r)$.
Indeed, the invariant graded ring for the action scaling $x_0$ is
generated by $x_1,\dots,x_r$, since $x_0^d=f(x)$. Rational cohomology
of the quotient is the invariant part and consists entirely of
ambient hyperplane powers. Thus
$H^{r-1}_{\mathrm{prim}}(\overline F;\QQ)^{\mu_d}=0$.
On $D_\ast$ the action is trivial.

Since $T_f^d=1$, the operator is semisimple and $N_f=0$. The average
\[
 e_1=\frac1d\sum_{j=0}^{d-1}T_f^j
\]
is a rational Hodge projector commuting with $\widetilde G$.
Applying $1-e_1$ and $e_1$ to the short exact sequence gives
$V_{f,\neq 1} \cong H^{r-1}_{\mathrm{prim}}(\overline{F};\QQ)$ (pure of
weight $r-1$) and $\Res \colon V_{f,1} \xrightarrow{\sim}
H^{r-2}_{\mathrm{prim}}(D_\ast;\QQ)(-1)$ (pure of weight~$r$). The
identification of the $(r-\sigma,\sigma)$-piece with
$B_{r-1-\sigma,\sigma-1}(-1)$ follows from Step~2 of
Theorem~\ref{thm:general-r-defect}.

(3) On $\PP(w)$ and every $\PP(V_{I(\alpha)})$, $(g,\lambda)$ acts
identically to $g$, so $\mu_d$ acts trivially on $D_\ast$ and every
$Z_{I(\alpha)}$. Algebraically, since $\chi_f^{\widetilde{G}} \equiv 1$,
$(g,\lambda)$ acts on $(R_f)_{\sigma d - W} \otimes \det(\widetilde{G}\mid\AAf^r)$
by $\lambda^{\sigma d - W} \cdot \lambda^W (g^* \otimes \det(g\mid\AAf^r))
= \lambda^{\sigma d}(g^* \otimes \det(g\mid\AAf^r))
= \chi_f(g)^{-\sigma}(g^* \otimes \det(g\mid\AAf^r))$, recovering
$B_{r-1-\sigma,\sigma-1}$ with trivial $\mu_d$-action. The same holds on
$B^{(I)}_{|I|-1-\tau,\tau-1}$ since reduced degree $\tau d'_I - W'_I$
corresponds to $w$-degree $\tau d - g_I W'_I$ while
$\det(\lambda^w\mid V_I) = \lambda^{g_I W'_I}$. Moreover, any element of
$G$ acting trivially on $D_\ast$ fixes each $Z_{I(\alpha)} \subset D_\ast$
pointwise and acts trivially on all cohomology groups appearing in
Theorem~\ref{thm:general-r-defect}, including their primitive parts.
Finally, for any $\widetilde G$-representation $U$ one has
$U^{\widetilde G}=(U^{\mu_d})^G$. For $U=\pi^*V$ inflated from $G$
this equals $V^G$. The inflation argument does not apply to a nonzero
$V_{f,\ne 1}$.
\end{proof}

\begin{remark}[Comparison with vanishing-cycle LMHS in Kerr--Laza~\cite{kl25}]
\label{rem:kerr-laza}
Proposition~\ref{prop:milnor-central-ext}(2) aligns directly with the
vanishing-cycle limiting mixed Hodge structure (LMHS) description of
Kerr and Laza~\cite[Proposition~2.1 and Theorem~2.2]{kl25}
(\texttt{arXiv:2006.03953} numbering), which amplifies Steenbrink's
weighted-projective residue theory~\cite{steen77}. Both settings assume
an isolated quasihomogeneous hypersurface singularity with positive
weights and work with $\QQ$-coefficients. In~\cite{kl25},
Proposition~2.1 identifies Saito's shifted vanishing-cycle Hodge module
${}^p\phi_f \QQ^H_{\AAf^r}[r]$ with the skyscraper $(\iota_0)_* V_f$
carrying Deligne's rational mixed Hodge structure on the open affine
Milnor hypersurface $F = \overline{F} \setminus D_\ast$, and
Theorem~2.2 describes its Steenbrink residue basis, Hodge types from the
weighted spectrum, and triviality of the nilpotent monodromy logarithm
($N_f = 0$). In the proof of their Theorem~2.2, Kerr and Laza use
$(m_f^{-1})^*$ on classes. Our right pullback $T_f=m_f^*$ reverses
the eigenphases, preserving the invariant summand and the weights
(see Remark~\ref{rem:fermat-cubic-control}).
Proposition~\ref{prop:milnor-central-ext}(2) proves the
corresponding $\widetilde{G}$-equivariant rational weight splitting
$V_f = V_{f,\neq 1} \oplus V_{f,1}$ directly from the $V$-manifold Gysin
sequence on $\overline{F}\setminus D_\ast$. The factor $[A]_t$
in the stringy formula arises from summing contact orders in
Proposition~\ref{prop:stack-integral}, before any cancellation.
The averaging projector uses division by $d$. The example below
illustrates the resulting integral obstruction.
\end{remark}

\begin{remark}[An integral obstruction on the affine Fermat cubic]
\label{rem:fermat-cubic-control}
Outside the dimension and canonical range of
Theorem~\ref{thm:general-r-defect}, take $r=2$, $w=(1,1)$ and $d=3$.
Consider the affine curve
$F := \{x^3 + y^3 = 1\} \subset \AAf^2$ with $\zeta := e^{2\pi i/3}$ and
weighted Milnor monodromy $T(x,y) := (\zeta x, \zeta y)$. Put
$\sigma_x(x,y) := (\zeta x, y)$, $\sigma_y(x,y) := (x, \zeta y)$
($T = \sigma_x \circ \sigma_y$), and take the Jacobian-ring basis forms
\[
 \omega_{ij} := x^i y^j \frac{dx}{3y^2}
 \qquad (i, j \in \{0,1\}).
\]
Pullback gives $T^*\omega_{ij}=\zeta^{i+j-1}\omega_{ij}$, in agreement
with the volume-form shift $\zeta^{i+j+2}$. In the order
$(00,10,01,11)$ the phases are $(\zeta^2,1,1,\zeta)$. The convention
$(T^{-1})^*$ conjugates them to $(\zeta,1,1,\zeta^2)$.

Parametrizing the real path $\gamma$ from $(0,1)$ to $(1,0)$ by
$x = s^{1/3}$, $y = (1-s)^{1/3}$ ($s \in [0,1]$), the commutator chain
$\delta := (1 - \sigma_{x*})(1 - \sigma_{y*})\gamma$ is a closed
integral $1$-cycle in $H_1(F;\ZZ)$ because $\sigma_y$ fixes $(1,0)$ and
$\sigma_x$ fixes the line $x = 0$. Since
$\sigma_x^*\omega_{ij} = \zeta^{i+1}\omega_{ij}$ and
$\sigma_y^*\omega_{ij} = \zeta^{j+1}\omega_{ij}$, direct integration
gives the exact nonzero periods
\[
 \int_\delta \omega_{ij}
 = \frac{1}{9}(1 - \zeta^{i+1})(1 - \zeta^{j+1})\,
   B\!\left(\frac{i+1}{3}, \frac{j+1}{3}\right)
 \qquad (i, j \in \{0,1\}).
\]
Compactifying $F$ to the smooth projective cubic
$\overline{F} := \{X^3 + Y^3 - Z^3 = 0\} \subset \PP^2$ adds the three
punctures $P_k := [1 : -\zeta^k : 0]$ ($k = 0,1,2$) of
$D_\ast = \{Z = 0\}$, all fixed pointwise by $T([X:Y:Z]) = [X:Y:\zeta^{-1}Z]$.
In local coordinates $u = Z/X$, $v = Y/X = -\zeta^k(1-u^3)^{1/3}$ at
$P_k$, we have $\omega_{ij} = -v^{j-2} du / (3u^{i+j})$.
\begin{itemize}
\item $\omega_{00}$ is holomorphic on $\overline{F}$ (spanning
$H^{1,0}(\overline{F})$) and $\omega_{11} = \frac{\zeta^{2k}}{3u^2}du
+ O(u)\,du$ has zero residue at every $P_k$ (representing
$H^{0,1}(\overline{F})$). Hence the nontrivial phases $(\zeta^2, \zeta)$
lie entirely in pure weight~$1$, $H^1(\overline{F};\CC) = W_1 H^1(F;\CC)$,
with the nonzero periods computed above.
\item $\omega_{10}$ and $\omega_{01}$ have simple poles at $P_k$ with
linearly independent residue vectors $\Res_{P_k}(\omega_{10}) = -\zeta^k/3$
and $\Res_{P_k}(\omega_{01}) = \zeta^{2k}/3$ (summing to~$0$). Hence the
three fixed punctures contribute the entire $T$-invariant subspace
$H^1(F;\QQ)^T \cong \widetilde{H}^0(D_\ast;\QQ)(-1)$ of rank~$2$, pure
weight~$2$, and Hodge type $(1,1)$, with periods
$\int_\delta \omega_{10} = \int_\delta \omega_{01} = 2\pi/(3\sqrt{3})$.
\end{itemize}
The four forms give a basis of $H^1(F;\CC)$. Their nonzero periods
show that each class is nonzero, their joint characters for
$(\sigma_x,\sigma_y)$ are distinct, and a genus-one curve with three
punctures has first Betti number four. Let $\gamma_k$ be a positive
loop around $P_k$ and put $N=1+T_*+T_*^2$. The periods of $N[\delta]$
vanish on the two noninvariant classes. On each invariant class the
period is $3\cdot 2\pi/(3\sqrt3)$, equal to $2\pi i$ times the
difference of the residues at $P_1$ and $P_2$. Since $H_1(F;\ZZ)$
is torsion-free, this proves
\[
 N[\delta]=[\gamma_1]-[\gamma_2]\in
 L_1:=\ker\bigl(H_1(F;\ZZ)\to H_1(\overline F;\ZZ)\bigr).
\]
The sole relation among the puncture loops is $\sum_k[\gamma_k]=0$,
so $[\gamma_1]-[\gamma_2]\notin3L_1$. On a $T_*$-stable integral
complement to $L_1$, the norm $N$ would vanish, since the compact
cubic has no invariant first homology. On $L_1$ it acts by $3$.
This contradicts the displayed identity and rules out such a complement.
\end{remark}

\begin{remark}[Base monodromy, Milnor monodromy, and discrepancy]
\label{rem:monodromy-discrepancy-distinction}
For $Y=(T\times X)/G$, the cover $T\to S=T/G$ gives base
monodromy $\pi_1(S)\to G\to\Aut(X)$. Weighted Milnor monodromy
$m_f$ acts on $F=f^{-1}(1)$ and generates the central $\mu_d$ in
$\widetilde G$. A third datum, the log discrepancy $A=W-d$,
determines the candidate denominator $[A]_t = \prod_{m\mid A,\, m>1}\Phi_m(t)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Threefold $A_1$ node.} For
$q_4(z) = z_1^2 + z_2^2 + z_3^2 + z_4^2$ ($w = (1,1,1,1)$, $d = 2$,
$A = 2$), $m_f = -I_4$ acts on $S^3 \simeq F$ with degree $(-1)^4 = +1$,
so $T_f|_{H^3(F)} = +1$ ($N_f = 0$). By contrast, the reflection
$g = \operatorname{diag}(-1,1,1,1)$ acts by $-1$ on
$H^3(F) = V_{f,1} \cong H^2_{\mathrm{prim}}(Q;\QQ)(-1) \cong
\QQ(-2)\otimes\varepsilon$, swapping the two rulings of
$Q \cong \PP^1 \times \PP^1$. In the family
$\lambda z_1^2 + z_2^2 + z_3^2 + z_4^2 = \epsilon$, looping $\epsilon$
induces $m_f$ ($+1$), whereas looping $\lambda$ sends
$\sqrt{\lambda} \mapsto -\sqrt{\lambda}$ and induces $g$ ($-1$).
Theorem~\ref{thm:general-r-defect} gives
$\Delta_{\mathrm{loc}}^{C_2} = \frac{t^2}{1+t}(\one - \varepsilon)$,
whose ordinary dimension vanishes ($\dim(\one - \varepsilon) = 0$).
\item \emph{Non-split central extension.} On
$f = x_1 x_2 + x_3^3 + x_4^3$ ($w = (3,3,2,2)$, $d = 6$, $W = 10$,
$A = 4$) with $G = \langle g \rangle \cong \ZZ/2$ acting by
$g(x_1,x_2,x_3,x_4) = (-x_1, x_2, -x_4, -x_3)$, we have
$\chi_f(g) = -1$ and $\det(g) = +1$. Because $\chi_f$ is not a $6$-th
power in $\operatorname{Hom}(\ZZ/2,\CC^*)$, the extension
$1 \to \mu_6 \to \widetilde{G} \to \ZZ/2 \to 1$ is non-split
($\widetilde{G} \cong \ZZ/12$, generated by $(g, e^{\pi i/6})$).
Nevertheless, $\mu_6$ acts trivially on
$V_{f,1} \cong H^2_{\mathrm{prim}}(D_\ast;\QQ)(-1)$, whose descended
$G$-representation is
$B_{1,1} = (R_f)_2 \otimes (\det \cdot \chi_f^{-2}) = \one \oplus \varepsilon$
(spanned by $x_3 - x_4$ and $x_3 + x_4$). On the sectors
$\alpha \in \{1/3, 2/3\}$ ($Z_{\{1,2\}} = \{[1:0],[0:1]\}$, fixed by $g$,
$\kappa = 4, 2$) and $\alpha = 1/2$ ($Z_{\{3,4\}} = \{x_3^3 + x_4^3 = 0\}$,
one point $[1:-1]$ fixed and two swapped by $g$, $\kappa = 3$),
Theorem~\ref{thm:general-r-defect} yields
$M^{C_2}(1) = 0$ and $M^{C_2}(g) = 2t^2 + 2t^4 = 2t^2(1+t^2)$, hence
$\Delta_{\mathrm{loc}}^{C_2} = \frac{t^2}{1+t}(\one - \varepsilon)$.
In particular, the factor $1+t^2$ in $[4]_t=(1+t)(1+t^2)$ cancels
even at the nonidentity element.
\end{enumerate}
\end{remark}

\subsection{Threefold examples and local toric resolutions}
\label{sec:ade-verification}

For $D_5$, $D_6$ and $E_7$ the ordinary local stringy contributions
are known from~\cite[\S 5]{ade}. We compute the reflection characters
and compare the two evaluations of each character with a direct
stratum sum on an equivariant resolution.

Take $g(x,y,z,w)=(-x,y,z,w)$ and $C_2=\langle g\rangle$.
In all three cases $g$ commutes with the grading, $\chi_f(g)=1$
and $\det(g)=-1$. For a basis monomial of weighted degree $a$ in
$R_f$, the corresponding Milnor eigenvalue on $H^3(F;\CC)$ is
\[
 \exp\bigl(2\pi i(a+W)/d\bigr).
\]
Indeed, the volume form $dx\wedge dy\wedge dz\wedge dw$ contributes
the shift $W$ in the residue basis~\cite{steen77,kl25}.

For the local toric calculations, let $e_1, e_2, e_3$
be the standard basis vectors of $\RR_{\ge 0}^3$, with $e_3$
corresponding to the exceptional divisor $D_\ast = \{u_0 = 0\}$ (so the
log-discrepancy linear functional is $(1,1,A)$ on $3$-dimensional cones
and $(1,A)$ on transverse $2$-dimensional cones).
We work \'etale locally with the stabilizer of a chosen lift.
At the isolated quotient points $q$ or $q_i$ fixed by $g$, eliminate
$z$ on $w=1$ or $w$ on $z=1$ using the corresponding nonzero partial
derivative. This gives \'etale coordinates $(x,y,u_0)$ on a slice
with stabilizer $\mu_m$. In this local model $g$ acts by the torus
element $(-1,1,1)$ on the quotient and by translation on each
toric orbit of its resolution.
It preserves every orbit and induces the identity on $H_c^\bullet$
there, since a path in the torus gives a proper isotopy to the identity.
It can move points of the orbit.

At $p_\pm=[1:\pm i:0:0]$, eliminate $y$ on $x=1$ and use $(z,w,u_0)$.
Take identical fans at the two points, whose fibres are exchanged by
$g$ and together have trace zero. In $D_5$ and $E_7$ the rational curve
$C=\{w=0\}\subset D_\ast$ has $C^\circ=C\setminus\{p_+,p_-\}$ on $z\ne0$.
There at least one of $x,y$ is nonzero, so one can eliminate it on
$z=1$, leaving a curve parameter and transverse coordinates $(w,u_0)$.
Inverting $z$ at $p_\pm$ restricts the fan to the displayed wall
subdivision.

For clarity, the following monomial ideals realize the subdivisions
projectively. Give the coordinate rays height zero and each new ray
height one, with two exceptions. For $\frac14(1,1,3)$ give
$(v_1,v_2,v_3)$ heights $(2,3,2)$, and at $p_\pm$ of $E_7$ give
$(w_1,w_2,v_1,v_2,v_3)$ heights $(2,2,2,3,2)$.
Use the same wall heights over $C^\circ$. On each listed maximal cone
the linear interpolant is integral in the dual quotient lattice
and strictly exceeds the height at each omitted ray, by substitution.
Thus the piecewise linear function $h$ is the minimum of these forms.
The normalized blowup of the ideal of invariant monomials with
exponents $a$ satisfying $\langle a,r\rangle\ge h(r)$ on all rays $r$
has precisely this fan. Indeed, its Newton polyhedron is the convex
hull of the forms plus the dual orthant, since both have minimum
function $h$. On each vertex chart the monomial ratios have exponents
$a-b$ for the corresponding vertex $b$. Saturation gives the dual
semigroup of the cone where $b$ attains the minimum.
On inverting $z$ only the wall inequalities remain, since any monomial
invariant under the transverse stabilizer can be made invariant on
the point slice by multiplying by a suitable power of $z$, arbitrarily
large. For $z^a w^b u_0^c$ the congruence in type $D_5$ is
$2a+3b+3c\equiv0\pmod4$, solvable in $a$ precisely if $b+c$ is even.
In type $E_7$ it is $6a+4b+8c\equiv0\pmod9$, solvable precisely if
$b+2c\equiv0\pmod3$.
The linear forms on cones meeting the wall in a maximal wall cone
restrict to $(0,2),(2,0)$ in type $D_5$ and to $(0,6),(2,2),(6,0)$
in type $E_7$. On a common \'etale refinement, changes of grading slice rescale
the transverse coordinates by units. For example, on $z=1$ over
$C^\circ$ in type $E_7$, the residual $\mu_6/\mu_3$ exchanges the
lifts $(x,y)$ and $(-x,-y)$. Diagonal rescaling of $(w,u_0)$ preserves
the ideal of $\mu_3$-invariant monomials specified by the wall heights.
Hence the ideals descend, agree on overlaps and glue with the unit
ideal off the centres. The isolated modifications are independent.

Over $C^\circ$ both transitions and $g$ preserve the two boundary
directions. The end of the exceptional chain meeting the transform of
$D_\ast$ is distinguished, so its labels cannot reverse. On the open
torus orbits the fibre maps are translations in local coordinates.
Thus the fibre $H_c^\bullet$ forms constant Tate systems with identity
maps on the labelled classes. Compactly supported Leray gives the
product of the fibre invariant and the base character
$\Hd^{C_2}(C^\circ)=(1+t)\one-(\one+\varepsilon)=t\one-\varepsilon$.
Explicitly, for a point or transverse cone of dimension $d'=3$ or $2$
with log-discrepancy form $\ell$, sum over subdivision cones $\sigma$
whose relative interiors lie in the interior of the original cone.
Their orbits form the fibre over the origin. Each contributes
$(t-1)^{d'-\dim\sigma}\prod_{r\in\sigma(1)}[\ell(r)]_t^{-1}$,
where $r$ denotes the primitive ray generator. This includes the
transform of $D_\ast$ when its ray occurs, and auxiliary coordinate
rays of log discrepancy one have factor $1$.

Here is a short way to evaluate all these fibre sums. For a local
quotient $\frac1m(a_1,\ldots,a_{d'})$ set
$N=\ZZ^{d'}+\ZZ(a_1,\ldots,a_{d'})/m$, with the normal coordinate last.
Writing $L_i=\ell(e_i)$, the sum over the indicated cones equals
\[
 (t-1)^{d'}\!\!\sum_{v\in N\cap\RR_{>0}^{d'}} t^{-\ell(v)}
 =\frac{1}{[A]_t}\sum_{k=0}^{m-1} t^{\sum_i L_i\{ka_i/m\}} .
\]
Indeed, in each unimodular cone the relative interior lattice points
are positive integral combinations of its ray generators. Summing
over the coefficients gives the orbit contribution above. Alternatively,
write $v_i=n_i-\{ka_i/m\}$ with $n_i\ge1$. Each lattice point has a
unique such description since the action is faithful. The geometric
series in the $n_i$ give the displayed denominator, as
$(L_1,\ldots,L_{d'})=(1,\ldots,1,A)$. Both sums are expanded at infinity.

The inverse image of the origin splits over the smooth part of the
coarse blowup along $D_\ast$, the open curve $C^\circ$ when present,
and the listed special points. Multiply each base character by its
fibre sum, using $1/[A]_t$ on the smooth part. In the examples
$b_{11}=\dim B_{1,1}$ and $S_x=S_x^{C_2}(1)$.

\begin{example}[$D_5$: $f = x^2 + y^2 + z^4 + zw^2$]
\label{ex:D5}
The primitive weights and parameters are
$w = (4,4,2,3)$, $d = 8$, $W = 13$, $A = 5$, and $2d - W = 3$.
The Jacobian ideal is $(x, y, 4z^3 + w^2, zw)$, so $R_f$ has basis
$1, z, w, z^2, z^3$ of degrees $0, 2, 3, 4, 6$ ($\mu = 5$).
The degree-$3$ piece is $\CC \cdot w$, giving $b_{11} = 1$,
$I_x = 1 + t$, and under $g$ we have $B_{1,1} = \varepsilon$
($I_x^{C_2} = \one + t\varepsilon$). Shifting degrees by $W = 13$ modulo
$d = 8$ gives residues $5, 7, 0, 1, 3 \pmod 8$, so
\[
 \det(\lambda I - T_f \mid H^3(F;\QQ)) = \Phi_1(\lambda)\Phi_8(\lambda).
\]
The five fractions $\alpha \in \mathcal{A}_{\mathrm{all}}$ are:
\begin{itemize}
\item $\alpha \in \{1/4, 3/4\}$: $I = \{1,2\}$ (Case~A),
$Z_I = \{x^2+y^2=0\} \subset \PP(1,1)$ consists of $2$ points
$p_\pm = [1:\pm i:0:0]$ swapped by $g$, so $\Hd^{C_2}(Z_I) = \one + \varepsilon$,
with shifts $\kappa(1/4) = 5$ and $\kappa(3/4) = 2$;
\item $\alpha \in \{1/3, 2/3\}$: $I = \{4\}$ (Case~B),
$Z_I = \{q\}$ ($q = [0:0:0:1]$, fixed by $g$), $\Hd^{C_2}(Z_I) = \one$,
with shifts $\kappa(1/3) = 4$ and $\kappa(2/3) = 3$;
\item $\alpha = 1/2$: $I = \{1,2,3\}$ (Case~A), reduced data
$w'_I = (2,2,1)$, $d'_I = 4$, $W'_I = 5$. Since $d'_I - W'_I = -1 < 0$,
$Z_I = \{x^2+y^2+z^4=0\} \subset \PP(2,2,1)$ is a smooth rational curve
$C \cong \PP^1$ with $\Hd^{C_2}(C) = (1+t)\one$ and shift $\kappa(1/2) = 3$.
\end{itemize}
Evaluating Theorem~\ref{thm:general-r-defect} gives
\begin{align*}
 P_x - \Hd(D_\ast) &= 2(t^2+t^5) + (t^3+t^4) + t^3(1+t)
                    = 2t^2 + 2t^3 + 2t^4 + 2t^5, \\
 S_x &= 1 + t + \frac{t^2 + t^5}{\Phi_5(t)}, \qquad
 \Delta_{\mathrm{loc}} = \frac{t^2 + t^5}{\Phi_5(t)},
\end{align*}
and at $g \in C_2$ (where $Z_{\{1,2\}}$ has trace~$0$),
\[
 S_x^{C_2}(g) = \frac{1 + t^2 + 2t^3 + 2t^4}{\Phi_5(t)},
 \qquad
 \Delta_{\mathrm{loc}}^{C_2}
 = \frac{t^2[4]_t\,\one - t^3[2]_t\,\varepsilon}{\Phi_5(t)}.
\]
In particular, $5 \nmid d = 8$ and $\Phi_5 \nmid \det(\lambda I - T_f)$,
yet $\Delta_{\mathrm{loc}}$ has reduced denominator $\Phi_5(t)$.

\emph{Independent smooth snc resolution check.}
The coarse weighted blowup $\widetilde{X}_{\mathrm{coarse}}$ is smooth
away from the curve $C = \{w=0\}$ (which carries a transverse $A_1$
singularity $\frac{1}{2}(1,1)$ along $C^\circ = C \setminus \{p_+,p_-\}$),
the two points $p_\pm \in C$ of type $\frac{1}{4}(2,3,3)$, and the
isolated point $q$ of type $\frac{1}{3}(1,1,2)$ (all with boundary
$-4D_\ast$, i.e.\ log-discrepancy vector $(1,1,5)$). Smooth unimodular
toric subdivisions of these cones are given by:
\begin{itemize}
\item along $C^\circ$: wall ray $w_1 = (\frac{1}{2},\frac{1}{2})$ (log discrepancy $3$);
\item at $p_\pm$: wall ray $w_1 = (0,\frac{1}{2},\frac{1}{2})$ and
interior ray $v_1 = (\frac{1}{2},\frac{1}{4},\frac{1}{4})$ (log
discrepancy $2$), with $4$ unimodular $3$-cones $(e_1,e_2,v_1)$,
$(e_1,e_3,v_1)$, $(e_2,w_1,v_1)$, $(e_3,w_1,v_1)$;
\item at $q$: interior rays $v_1 = (\frac{1}{3},\frac{1}{3},\frac{2}{3})$
(log discrepancy $4$) and $v_2 = (\frac{2}{3},\frac{2}{3},\frac{1}{3})$
(log discrepancy $3$). The five maximal cones are $(e_1,e_2,v_2)$,
$(e_1,v_2,v_1)$, $(e_2,v_2,v_1)$, $(e_1,e_3,v_1)$, $(e_2,e_3,v_1)$.
\end{itemize}
The construction above gives an orbit-disjoint $C_2$-equivariant smooth
snc log resolution of $X_{\mathrm{loc}}$. At $q$ the $\mu_3$-invariant character
$x/y$ pairs to zero with $v_1$, so it restricts to that ray's orbit,
where $g$ changes its sign. We use the identity on orbit cohomology
with compact supports at $q$ and in the transverse fibres over $C^\circ$,
trace zero over the pair $p_\pm$, and
$\Hd^{C_2}(D_\ast \setminus (C \cup \{q\})) = (t^2 - 1)\one + t\varepsilon$.
For $C^\circ$, each of $p_\pm$, and $q$, respectively, the fibre sums
have numerators $1+t^3$, $1+t^2+t^3+t^5$ and $1+t^3+t^4$ over $[5]_t$.
Thus the stratum sum multiplied by $[5]_t$ is
\[
 \begin{aligned}
 &(t^2-1)\one+t\varepsilon+(t\one-\varepsilon)(1+t^3)\\
 &\qquad+(\one+\varepsilon)(1+t^2+t^3+t^5)+(1+t^3+t^4)\one .
 \end{aligned}
\]
Evaluation at $1$ and $g$ gives the two stated values after division.
\end{example}

\begin{example}[$D_6$: $f = x^2 + y^2 + z^5 + zw^2$]
\label{ex:D6}
Here $w = (5,5,2,4)$, $d = 10$, $W = 16$, $A = 6$, and $2d - W = 4$.
The Jacobian ideal is $(x, y, 5z^4 + w^2, zw)$, with basis
$1, z, z^2, w, z^3, z^4$ of degrees $0, 2, 4, 4, 6, 8$ ($\mu = 6$).
The degree-$4$ piece is $\operatorname{span}\{z^2, w\}$, giving
$b_{11} = 2$, $I_x = 1 + 2t$, and $B_{1,1} = 2\varepsilon$ under $g$
($I_x^{C_2} = \one + 2t\varepsilon$). The shifted degrees modulo $d = 10$
are $6, 8, 0, 0, 2, 4 \pmod{10}$, yielding
\[
 \det(\lambda I - T_f \mid H^3(F;\QQ)) = \Phi_1(\lambda)^2\Phi_5(\lambda).
\]
The seven fractions $\alpha \in \mathcal{A}_{\mathrm{all}}$ are:
\begin{itemize}
\item $\alpha \in \{1/5, 2/5, 3/5, 4/5\}$: $I = \{1,2\}$ (Case~A),
$Z_I = \{p_+, p_-\}$ swapped by $g$, $\Hd^{C_2}(Z_I) = \one + \varepsilon$,
with shifts $\kappa = 6, 5, 3, 2$;
\item $\alpha \in \{1/4, 3/4\}$: $I = \{4\}$ (Case~B),
$Z_I = \{q_0\}$ ($q_0 = [0:0:0:1]$, fixed by $g$), $\Hd^{C_2}(Z_I) = \one$,
with shifts $\kappa = 5, 3$;
\item $\alpha = 1/2$: $I = \{3,4\}$ (Case~A),
$Z_I = \{z(z^4 + w^2) = 0\} \subset \PP(1,2)$ consists of $n(I) = 3$
points $q_0 = [0:0:0:1]$ and $q_{1,2} = [0:0:1:\pm i]$, all fixed by $g$,
so $\Hd^{C_2}(Z_I) = 3\one$ with shift $\kappa(1/2) = 4$.
\end{itemize}
Theorem~\ref{thm:general-r-defect} gives
\begin{align*}
 P_x - \Hd(D_\ast) &= 2(t^2+t^3+t^5+t^6) + (t^3+t^5) + 3t^4
                    = 2t^2 + 3t^3 + 3t^4 + 3t^5 + 2t^6, \\
 S_x &= 1 + 2t, \qquad \Delta_{\mathrm{loc}} = 0.
\end{align*}
Here $5 \mid d = 10$ and $\Phi_5 \mid \det(\lambda I - T_f)$, yet
$S_x = 1 + 2t$ has no pole. At the reflection $g\in C_2$ we obtain
\[
 S_x^{C_2}(g) = \frac{1 - 2t + 2t^2 + t^3}{1 + t^3},
 \qquad
 \Delta_{\mathrm{loc}}^{C_2}
 = \frac{t^2(1+t^2)}{\Phi_2(t)\Phi_6(t)}(\one - \varepsilon).
\]
Thus a singularity with vanishing ordinary defect can acquire nontrivial
cyclotomic poles equivariantly.

\emph{Independent smooth snc resolution check.}
Every singularity of $\widetilde{X}_{\mathrm{coarse}}$ along $D_\ast$ is
isolated: $p_\pm$ of type $\frac{1}{5}(2,4,4)$, $q_0$ of type
$\frac{1}{4}(1,1,3)$, and $q_{1,2}$ of type $\frac{1}{2}(1,1,1)$ (with
log-discrepancy vector $(1,1,6)$). Smooth unimodular toric subdivisions
of these five cones are given by:
\begin{itemize}
\item at $p_\pm$: interior rays $v_1 = (\frac{3}{5},\frac{1}{5},\frac{1}{5})$
(log discrepancy $2$) and $v_2 = (\frac{1}{5},\frac{2}{5},\frac{2}{5})$
(log discrepancy $3$). The five maximal cones are $(e_1,e_2,v_1)$,
$(e_1,e_3,v_1)$, $(e_2,v_1,v_2)$, $(e_3,v_1,v_2)$, $(e_2,e_3,v_2)$;
\item at $q_0$: interior rays $v_1 = (\frac{1}{4},\frac{1}{4},\frac{3}{4})$
(log discrepancy $5$), $v_2 = (\frac{1}{2},\frac{1}{2},\frac{1}{2})$ (log
discrepancy $4$), and $v_3 = (\frac{3}{4},\frac{3}{4},\frac{1}{4})$ (log
discrepancy $3$), with $7$ unimodular $3$-cones $(e_1,e_2,v_3)$,
$(e_1,v_3,v_2)$, $(e_2,v_3,v_2)$, $(e_1,v_2,v_1)$, $(e_2,v_2,v_1)$,
$(e_1,e_3,v_1)$, $(e_2,e_3,v_1)$;
\item at $q_{1,2}$: interior ray $v_1 = (\frac{1}{2},\frac{1}{2},\frac{1}{2})$
(log discrepancy $4$), with $3$ unimodular $3$-cones $(e_1,e_2,v_1)$,
$(e_1,e_3,v_1)$, $(e_2,e_3,v_1)$.
\end{itemize}
Here $g$ preserves each toric orbit over the $q_i$ and acts as the
identity on its $H_c^\bullet$, while the two fibres over $p_\pm$ are
exchanged. With $\Hd^{C_2}(D_\ast \setminus \{p_\pm, q_0, q_{1,2}\})
= (t^2 + t - 3)\one + (2t - 1)\varepsilon$, these yield an orbit-disjoint
$C_2$-equivariant smooth snc resolution whose stratum sum reproduces both
$S_x^{C_2}(1) = 1+2t$ and $S_x^{C_2}(g) = (1-2t+2t^2+t^3)/(1+t^3)$.
\end{example}

\begin{example}[$E_7$: $f = x^2 + y^2 + z^3 + zw^3$]
\label{ex:E7}
Here $w = (9,9,6,4)$, $d = 18$, $W = 28$, $A = 10$, and $2d - W = 8$.
The Jacobian ideal is $(x, y, 3z^2 + w^3, zw^2)$, so $R_f$ has basis
$1, w, z, w^2, zw, w^3, w^4$ (with $3z^2 = -w^3$ and $3z^2 w = -w^4$) of
degrees $0, 4, 6, 8, 10, 12, 16$ ($\mu = 7$). The degree-$8$ piece is
$\CC \cdot w^2$, giving $b_{11} = 1$, $I_x = 1 + t$, and
$B_{1,1} = \varepsilon$ under $g$. Shifting degrees by $W = 28$ modulo
$d = 18$ gives $10, 14, 16, 0, 2, 4, 8 \pmod{18}$ (i.e.\ $0$ together
with the six even residues coprime to $9$), so
\[
 \det(\lambda I - T_f \mid H^3(F;\QQ)) = \Phi_1(\lambda)\Phi_9(\lambda).
\]
Among the $13$ fractions $\alpha \in \mathcal{A}_{\mathrm{all}}$:
\begin{itemize}
\item $\alpha \in \{1/6, 5/6\}$: $I = \{3\}$ (Case~A, $|I|=1$), so
$Z_I = \emptyset$ (contributing $0$);
\item $\alpha \in \{1/9, 2/9, 4/9, 5/9, 7/9, 8/9\}$: $I = \{1,2\}$
(Case~A), $Z_I = \{p_+, p_-\}$ swapped by $g$, $\Hd^{C_2}(Z_I) = \one + \varepsilon$,
with shifts $\kappa = 10, 9, 7, 5, 3, 2$;
\item $\alpha \in \{1/4, 3/4\}$: $I = \{4\}$ (Case~B),
$Z_I = \{q_0\}$ ($q_0 = [0:0:0:1]$, fixed by $g$), $\Hd^{C_2}(Z_I) = \one$,
with shifts $\kappa = 8, 4$;
\item $\alpha \in \{1/3, 2/3\}$: $I = \{1,2,3\}$ (Case~A), reduced data
$w'_I = (3,3,2)$, $d'_I = 6$, $W'_I = 8$. Since $d'_I - W'_I = -2 < 0$,
$Z_I = C \cong \PP^1$ has $\Hd^{C_2}(C) = (1+t)\one$ and shifts
$\kappa = 7, 4$;
\item $\alpha = 1/2$: $I = \{3,4\}$ (Case~A),
$Z_I = \{z(z^2 + w^3) = 0\} \subset \PP(3,2)$ consists of $n(I) = 2$
points $q_0 = [0:0:0:1]$ and $q_1 = [0:0:1:-1]$, both fixed by $g$, so
$\Hd^{C_2}(Z_I) = 2\one$ with shift $\kappa(1/2) = 6$.
\end{itemize}
Theorem~\ref{thm:general-r-defect} gives
\begin{align*}
 P_x - \Hd(D_\ast) &= 2(t^2+t^3+t^5+t^7+t^9+t^{10}) + (t^4+t^8)
                    + (t^4+t^7)(1+t) + 2t^6, \\
 S_x &= 1 + t + \frac{t^2 + t^5}{\Phi_5(t)}, \qquad
 \Delta_{\mathrm{loc}} = \frac{t^2 + t^5}{\Phi_5(t)},
\end{align*}
matching $D_5$ ordinarily (and again $5 \nmid d = 18$ despite the
$\Phi_5$-pole), while at $g \in C_2$ we find
\[
 S_x^{C_2}(g) = \frac{1 - t + t^2 - t^3 + 2t^4}{1 + t^5},
 \qquad
 \Delta_{\mathrm{loc}}^{C_2}(g)
 = \frac{t^2 - t^3 + 2t^4 - t^5 + t^6}{\Phi_2(t)\Phi_{10}(t)}.
\]
Thus $E_7$ carries a $\Phi_5$-pole at $1$ and $\Phi_2\Phi_{10}$-poles at
$g$, so its full $C_2$-character uses all cyclotomic factors of $[10]_t$.

\emph{Independent smooth snc resolution check.}
The singularities of $\widetilde{X}_{\mathrm{coarse}}$ along $D_\ast$ are
the curve $C^\circ = C \setminus \{p_+, p_-\}$ with transverse
$\frac{1}{3}(1,2)$ singularity, the two points $p_\pm \in C$ of type
$\frac{1}{9}(6,4,8)$, the point $q_0$ of type $\frac{1}{4}(1,1,3)$, and
the point $q_1$ of type $\frac{1}{2}(1,1,1)$ (log-discrepancy vector
$(1,1,10)$). Smooth unimodular toric subdivisions are given by:
\begin{itemize}
\item along $C^\circ$: wall rays $w_1 = (\frac{2}{3},\frac{1}{3})$ (log
discrepancy $4$) and $w_2 = (\frac{1}{3},\frac{2}{3})$ (log discrepancy $7$);
\item at $p_\pm$: compatible wall rays $w_1 = (0,\frac{2}{3},\frac{1}{3})$,
$w_2 = (0,\frac{1}{3},\frac{2}{3})$ and interior rays
$v_1 = (\frac{2}{3},\frac{1}{9},\frac{2}{9})$ (log discrepancy $3$),
$v_2 = (\frac{1}{3},\frac{2}{9},\frac{4}{9})$ (log discrepancy $5$),
$v_3 = (\frac{1}{3},\frac{5}{9},\frac{1}{9})$ (log discrepancy $2$),
giving nine maximal cones
\[
 \begin{array}{lll}
 (e_1,e_2,v_3), & (e_1,v_3,v_1), & (e_1,e_3,v_1),\\
 (v_1,v_3,v_2), & (v_1,v_2,e_3), & (e_2,v_3,w_1),\\
 (v_3,v_2,w_1), & (v_2,w_1,w_2), & (v_2,w_2,e_3).
 \end{array}
\]
\item at $q_0$ and $q_1$: the same $7$-cone and $3$-cone unimodular
subdivisions as for $q_0$ and $q_{1,2}$ in Example~\ref{ex:D6} (now with
interior log discrepancies $8, 6, 4$ at $q_0$ and $6$ at $q_1$).
\end{itemize}
Even over the fixed point $[i:0:1:0]\in C^\circ$, the fibre action
need not be pointwise trivial. Grading by $-1$ restores the representative
after reflection and gives $(w,-u_0)$ modulo $\mu_3(1,2)$.
The $\mu_3$-invariant character $w^2/u_0$ on the orbit of $w_2$ changes sign.
We use the identity on the fibre $H_c^\bullet$ of the labelled orbits,
retaining the base character $t\one-\varepsilon$ and the zero trace over
the exchanged pair. With $\Hd^{C_2}(D_\ast \setminus (C \cup \{q_0, q_1\}))
= (t^2 - 2)\one + t\varepsilon$, these produce an orbit-disjoint
$C_2$-equivariant smooth snc resolution whose stratum sum reproduces both
$S_x^{C_2}(1)$ and $S_x^{C_2}(g)$ identically.
\end{example}

Table~\ref{tab:ade-summary} summarizes the three verifications. Together,
Examples~\ref{ex:D5}--\ref{ex:E7} show that a primitive fifth-root
eigenvalue of $T_f$ on $H^3(F;\QQ)$ is neither necessary ($D_5$, $E_7$)
nor sufficient ($D_6$) for a $\Phi_5$-pole in $\Delta_{\mathrm{loc}}$.
This comparison concerns only the fifth cyclotomic factor.

\begin{table}[ht]
\centering
\caption{The two defect columns evaluate the character at the
identity and at the reflection $g\colon x\mapsto-x$, respectively.}
\label{tab:ade-summary}
\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
Type & Weights $(w;d)$ & $A$ & $\det(\lambda I - T_f)$ & $I_x$ & $\Delta_{\mathrm{loc}}^{C_2}(1)$ & $\Delta_{\mathrm{loc}}^{C_2}(g)$ \\
\midrule
$D_5$ & $(4,4,2,3;\,8)$ & $5$ & $\Phi_1\Phi_8$ & $1+t$ & $\dfrac{t^2+t^5}{\Phi_5(t)}$ & $\dfrac{t^2+2t^3+2t^4+t^5}{\Phi_5(t)}$ \\[8pt]
$D_6$ & $(5,5,2,4;\,10)$ & $6$ & $\Phi_1^2\Phi_5$ & $1+2t$ & $0$ & $\dfrac{2t^2(1+t^2)}{\Phi_2(t)\Phi_6(t)}$ \\[8pt]
$E_7$ & $(9,9,6,4;\,18)$ & $10$ & $\Phi_1\Phi_9$ & $1+t$ & $\dfrac{t^2+t^5}{\Phi_5(t)}$ & $\dfrac{t^2-t^3+2t^4-t^5+t^6}{\Phi_2(t)\Phi_{10}(t)}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Free quotients and polynomiality}
\label{sec:bands}

Now let $T \to S = T/G$ be a connected finite \'etale Galois $G$-cover of
smooth projective $s$-folds, and let $X$ be a \emph{projective}
Gorenstein canonical $(r-1)$-fold ($r \ge 4$) with $G$-action whose
singular locus is a finite union of orbits
\[
 \Sing(X) = \bigsqcup_{\nu=1}^k G \cdot x_\nu
\]
of isolated canonical quasihomogeneous hypersurface points. For each
orbit representative $x_\nu$ with stabilizer $G_\nu := \Stab_G(x_\nu)$,
assume that $(X, x_\nu)$ and $G_\nu$ satisfy~\ref{hyp:weights}--\ref{hyp:germ}
with log discrepancy $A_\nu > 0$ and defect numerator
$M_\nu^{G_\nu}(u,v) := [A_\nu]_t \Delta_{\mathrm{loc}}^{G_\nu}(X, x_\nu; u,v)
\in R(G_\nu)[u,v]$ given by Theorem~\ref{thm:general-r-defect}. Set
$Y := (T \times X)/G$.

The basic geometric case below is $K(t) = 1$ and $Y_{\mathrm{stab}} = Y$.
More generally, suppose a projective Gorenstein canonical variety
$Y_{\mathrm{stab}}$ satisfies
$\Hst(Y_{\mathrm{stab}}; u,v) = K(t)\Hst(Y; u,v)$ for a rational factor
$K(t) = A_K(t)/B_K(t)$ with $A_K, B_K \in \ZZ[t]$, $\gcd(A_K, B_K) = 1$,
and $A_K(0) = B_K(0) = 1$ (for example, $Y_{\mathrm{stab}} = Y \times \PP^j$
gives $K(t) = [j+1]_t$). For an arbitrary such rational factor $K(t)$,
Proposition~\ref{thm:general-r-criterion} tests the formal product
$K(t)\Hst(Y;u,v)$ and does \emph{not} construct a geometric variety
realizing it.

Put $U := X_{\mathrm{reg}}$. Choose an orbit-disjoint $G$-equivariant
log resolution $h \colon \widetilde{X} \to X$ that is an isomorphism over
$U$. Because $h^{-1}(G \cdot x_\nu) = \bigsqcup_{g \in G/G_\nu}
g \cdot h^{-1}(x_\nu)$ is a disjoint union of translates and
$G_\nu$-orbits within each $G$-orbit of exceptional components remain
disjoint (Proposition~\ref{prop:free-descent}(3)), additivity on
$X = U \sqcup \bigsqcup_{\nu=1}^k G \cdot x_\nu$ yields
\[
 \Hst^G(X) = \Hd^G(U) + \sum_{\nu=1}^k \Ind_{G_\nu}^G S_{x_\nu}^{G_\nu}.
\]
Let $j$ and $i$ denote the inclusions of $U$ and $\Sing(X)$ into $X$.
The localization triangle for $\mathrm{IC}_X^H[-n]$ has open term
$j_!\QQ_U^H$ and closed term $i_*i^*\mathrm{IC}_X^H[-n]$. It gives
\[
 \IH^G(X) = \Hd^G(U) + \sum_{\nu=1}^k \Ind_{G_\nu}^G I_{x_\nu}^{G_\nu}.
\]
Subtracting the two identities, applying
Proposition~\ref{prop:free-descent}(2) with $W_0 = X$, and using
Frobenius reciprocity
$\pair{V}{\Ind_{G_\nu}^G W} = \pairH{\Res^G_{G_\nu} V}{W}{G_\nu}$
(immediate from $\chi_{\Ind W}(g) = \frac{1}{|G_\nu|}
\sum_{h \in G,\, hgh^{-1}\in G_\nu} \chi_W(hgh^{-1})$ and class-function
invariance of $\chi_V$) yields the global decomposition
\begin{equation}
 \Hst(Y)=\pair{\Hd^G(T)}{\IH^G(X)}
 + \sum_{\nu=1}^k \frac{1}{[A_\nu]_t}
   \pairH{\Res^G_{G_\nu}\Hd^G(T)}{M_\nu^{G_\nu}}{G_\nu}.
 \label{eq:frob-general}
\end{equation}

The first term is $\IH(Y)$. Indeed, the normalized intersection complex
pulls back under the finite \'etale cover $T\times X\to Y$ to the
external product of the constant complex on $T$ with the normalized
intersection complex on $X$. K\"unneth and $G$-invariants give the
pairing. By projectivity and purity this term is a polynomial with
nonnegative coefficients. All possible poles therefore come from
the sum of the paired local defects.

\begin{remark}[A pole on a projective free quotient]
\label{rem:local-vs-global}
Let $X\subset\PP^4$ be the quadric cone $\sum_{i=1}^4z_i^2=0$ with
vertex $[1:0:0:0:0]$. Let $C_2$ act by the reflection of $z_1$ and
act on an elliptic curve $T$ by translation by a nonzero point of
order two. The vertex is the only singularity, and its affine chart
is the node in Remark~\ref{rem:monodromy-discrepancy-distinction}(a).
Translation acts trivially on cohomology. Hence~\eqref{eq:frob-general}
gives
\[
 \Hst(Y)-\IH(Y)
 =\pairH{(1+u)(1+v)\one}{\frac{t^2}{1+t}(\one-\varepsilon)}{C_2}
 =\frac{t^2(1+u)(1+v)}{1+t}.
\]
The numerator is generically nonzero at $v=-1/u$. Thus a pole
survives even though the ordinary local defect vanishes. Replacing
$T$ by $T\times\PP^1$ with trivial action on $\PP^1$ multiplies the
whole formula by $1+t$ and clears the pole. The first quotient is
nonpolynomial, so the pole gives no negative stringy Hodge number.
\end{remark}

Because $T$ and $X$ are projective, $\overline{\Hd^G(T;u,v)} = \Hd^G(T;v,u)$,
$\overline{\IH^G(X;u,v)} = \IH^G(X;v,u)$, and
$\overline{M_\nu^{G_\nu}(u,v)} = M_\nu^{G_\nu}(v,u)$. Since each pairing
in~\eqref{eq:frob-general} has integer coefficients, complex conjugation
of the character sum leaves it unchanged and swaps $u \leftrightarrow v$.
Grouping monomials into bands indexed by $\ell = |p - q|$ therefore yields
\begin{align*}
 \pair{\Hd^G(T)}{\IH^G(X)}
 &= \sum_{\ell \ge 0} u^\ell I_\ell(t) + \sum_{\ell > 0} v^\ell I_\ell(t), \\
 \pairH{\Res^G_{G_\nu}\Hd^G(T)}{M_\nu^{G_\nu}}{G_\nu}
 &= \sum_{\ell \ge 0} u^\ell \mathcal{M}_{\nu,\ell}(t)
  + \sum_{\ell > 0} v^\ell \mathcal{M}_{\nu,\ell}(t),
\end{align*}
with $I_\ell(t), \mathcal{M}_{\nu,\ell}(t) \in \ZZ[t]$. With the
empty least common multiple taken to be $1$, put
\begin{align*}
 L_A(t) &:= \lcm_{\nu=1,\dots,k}\bigl([A_\nu]_t\bigr), \qquad
 Q_\nu(t) := \frac{L_A(t)}{[A_\nu]_t} \in \ZZ[t], \\
 \mathcal{N}_\ell(t) &:= A_K(t)\!\left(L_A(t) I_\ell(t)
   + \sum_{\nu=1}^k Q_\nu(t)\mathcal{M}_{\nu,\ell}(t)\right) \in \ZZ[t].
\end{align*}

\begin{proposition}[Bandwise polynomiality and closed-form coefficients]
\label{thm:general-r-criterion}
Use the coefficients
\[
 \widetilde\mu_{\nu,\ell,n}=[t^n](A_K\mathcal M_{\nu,\ell}),\quad
 \gamma_{\ell,n}=[t^n](A_K I_\ell),
\]
extended by zero at negative indices.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $K(t)\Hst(Y;u,v) \in \ZZ[u,v]$ if and only if
$B_K(t) L_A(t) \mid \mathcal{N}_\ell(t)$ in $\ZZ[t]$ for every
$0 \le \ell \le s + r - 1$. When $B_K(t) = 1$, this holds if and only if
$\Phi_m(t)$ divides
$A_K(t)\sum_{\nu : m \mid A_\nu} Q_\nu(t)\mathcal{M}_{\nu,\ell}(t)$ in
$\ZZ[t]$ for every $m \ge 2$ dividing some $A_\nu$ and every
$0 \le \ell \le s + r - 1$.
\item Assuming~\textup{(1)} with $B_K(t) = 1$, the $(q+\ell, q)$-coefficient
of $K(t)\Hst(Y;u,v)$ \textup{(}equal to $\hst^{q+\ell,q}(Y_{\mathrm{stab}})$
when realized by $Y_{\mathrm{stab}}$\textup{)} is
\begin{equation}
 [u^{q+\ell} v^q]\bigl(K(t)\Hst(Y;u,v)\bigr)
 = \gamma_{\ell,q}
 + \sum_{\nu=1}^k \sum_{j=0}^{\lfloor q/A_\nu \rfloor}
   \bigl(\widetilde{\mu}_{\nu,\ell,q-jA_\nu}
   - \widetilde{\mu}_{\nu,\ell,q-1-jA_\nu}\bigr).
 \label{eq:neg-closed}
\end{equation}
For $B_K(t) = [i]_t$ with $i \ge 1$, assuming the divisibility
in~\textup{(1)} for this $B_K$, with backward difference
$\nabla f_n := f_n - f_{n-1}$ acting on the last index, the coefficient is
\begin{equation}
 [u^{q+\ell} v^q]\bigl(K(t)\Hst(Y;u,v)\bigr)
 = \sum_{a \ge 0} \nabla \gamma_{\ell, q - ai}
 + \sum_{\nu=1}^k \sum_{a,j \ge 0}
   \nabla^2 \widetilde{\mu}_{\nu,\ell, q - ai - jA_\nu}.
 \label{eq:neg-closed-Bk}
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Multiplying by a rational function of $t = uv$ preserves each signed
difference $p - q$, so distinct bands cannot cancel. Since $\dim T = s$,
$\dim X = r - 1$, and $\dim Z_{I(\alpha)} \le r - 3$, every nonzero band
satisfies $0 \le \ell \le s + r - 1$. In band $\ell$ the rational
coefficient of $u^\ell$ (and of $v^\ell$ for $\ell > 0$) is
$\mathcal{N}_\ell(t)/(B_K(t)L_A(t))$. Because $B_K(0) = 1$ and
$L_A(t) = \prod_{m\ge 2,\, \exists\nu:\, m\mid A_\nu}\Phi_m(t)$ is monic
with $L_A(0) = 1$, the denominator $B_K(t)L_A(t) \in \ZZ[t]$ is
primitive. Gauss's lemma therefore equates membership in $\ZZ[t]$ with
integral divisibility $B_K L_A \mid \mathcal{N}_\ell$. When $B_K = 1$,
$L_A$ is a squarefree product of irreducible cyclotomic factors
$\Phi_m(t)$, and modulo $\Phi_m(t)$ both $L_A I_\ell$ and every $Q_\nu$
with $m \nmid A_\nu$ vanish.

(2) Under the polynomiality hypothesis of~(1), the polynomial
coefficients coincide with the Taylor coefficients at $t = 0$. Expanding
$1/[A_\nu]_t = (1-t)\sum_{j\ge 0} t^{jA_\nu}$ and
$1/([i]_t[A_\nu]_t) = (1-t)^2 \sum_{a,j\ge 0} t^{ai + jA_\nu}$ in
$\ZZ[[t]]$ inside~\eqref{eq:frob-general} and extracting $[u^{q+\ell}v^q]$
yields~\eqref{eq:neg-closed} and~\eqref{eq:neg-closed-Bk}.
\end{proof}

\begin{corollary}[Log discrepancy one]
\label{cor:A1-positivity}
For the free quotients $Y = (T \times X)/G$ above, if
$K(t) \in \ZZ_{\ge 0}[t]$ and every singular orbit has $A_\nu = 1$, then
$K(t)\Hst(Y; u,v) \in \ZZ_{\ge 0}[u,v]$.
\end{corollary}

\begin{proof}
When $A_\nu = 1$, we have $[A_\nu]_t = 1$ and $[A_\nu - 1]_t = 0$, so
every local defect $\Delta_{\mathrm{loc}}^{G_\nu} = M_\nu^{G_\nu}$ in
Theorem~\ref{thm:general-r-defect} is a polynomial in $u, v$ whose
coefficients are effective $G_\nu$-representations (by
Lemma~\ref{lem:dichotomy} and purity of $Z_{I(\alpha)}$). Projectivity
and purity likewise make $\Hd^G(T)$ and $\IH^G(X)$ effective, so every
invariant dimension in~\eqref{eq:frob-general} is nonnegative.
Multiplication by $K(t) \in \ZZ_{\ge 0}[t]$ preserves nonnegativity.
\end{proof}

\section{Weight dependence in general \texorpdfstring{$r$}{r} and curve sectors in dimension three}
\label{sec:dim3-weights}

For the trivial group we can recover the entire local defect from
the weights and degree. In dimension three we can also count the
shifts carried by each curve sector.

\begin{proposition}[Weights and curve sectors]
\label{prop:curve-shift-mono}
Assume~\ref{hyp:weights} and $A > 0$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textup{(Weight-only dependence in general $r \ge 4$.)}
At $G = \{1\}$, the ordinary invariants $S_0(u,v)$, $I_0(u,v)$, and
$\Delta_{\mathrm{loc}}(X_{\mathrm{loc}}, 0; u,v)$ depend solely on the
weight-degree tuple $(w_1,\dots,w_r; d)$. In particular, for $r = 4$ the
ordinary defect depends only on $(w; d)$ across all $19$ Yau--Yu
classes~\cite{yauyu}.
\item For $r=4$ index the weights from $0$ to $3$.
Suppose $I=\{0,1,2\}$ has
$M := \gcd(w_0, w_1, w_2) \ge 2$, and set $C_I := Z_I$. Then $M \mid d$
and $\gcd(A, M) = 1$. Every fraction $\alpha = s/M$ ($1 \le s < M$)
satisfies $I(s/M) = \{0,1,2\}$, lies in Case~A with shift
$\kappa(s/M) = \lceil A(M-s)/M \rceil$, and carries $H^{1,0}(C_I)$ of
dimension
\[
 g(C_I) = \#\bigl\{(a_0,a_1,a_2) \in \ZZ_{\ge 0}^3 :
   a_0 u_0 + a_1 u_1 + a_2 u_2 = D - u_0 - u_1 - u_2\bigr\}
\]
\textup{(}where $w_k=M u_k$ for $k\in I$ and $d=M D$\textup{)}. For $j \ge 1$, the
number of sectors $s/M$ ($1 \le s < M$) of shift $\kappa = j$ is
\[
 n_j = \min\bigl(M - 1,\, \lfloor jM/A \rfloor\bigr)
     - \min\bigl(M - 1,\, \lfloor (j-1)M/A \rfloor\bigr),
\]
which satisfies $n_1 \le n_2$ for all $A \ge 2$ \textup{(}with
$n_1 = n_2 = (M-1)/2$ when $A = 2$\textup{)}.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Because $f$ is quasi-smooth, $(\partial_1 f,\dots,\partial_r f)$ is a
homogeneous regular sequence in $\CC[x_1,\dots,x_r]$ of degrees
$d - w_1,\dots,d - w_r$, so the weighted Hilbert series of $R_f$ is
$\prod_{i=1}^r (1 - q^{d-w_i})/(1 - q^{w_i})$. Hence
$\dim B_{r-1-\sigma,\sigma-1} = \dim (R_f)_{\sigma d - W}$ depends only
on $(w; d)$. The set $\mathcal{A}_{\mathrm{all}}$, the subsets
$I(\alpha)$, the Case~A/B dichotomy, the shifts $\kappa(\alpha)$, the
Case~B polynomials $[|I(\alpha)|]_t$, and the Case~A point counts $n(I)$
(Lemma~\ref{lem:dichotomy}(2)) all depend only on $(w; d)$. Finally, for
every Case~A stratum with $|I| \ge 3$, $f_I$ is quasi-smooth by
Lemma~\ref{lem:dichotomy}(2), so $(\partial_i f_I)_{i\in I}$ is a regular
sequence in $\CC[x_i : i\in I]$. Hence the reduced Hilbert series of
$R_{f_I}$ is $\prod_{i\in I} (1 - q^{d'_I - w'_i})/(1 - q^{w'_i})$,
determining $\dim B^{(I)}_{|I|-1-\tau,\tau-1}$ and $\Hd(Z_I)$ purely from
$(w; d)$. By Theorem~\ref{thm:general-r-defect}, $S_0$, $I_0$, and
$\Delta_{\mathrm{loc}}$ depend solely on $(w; d)$.

(2) Since $\gcd(w_0,w_1,w_2,w_3) = 1$, we have $\gcd(w_3, M) = 1$. Thus
for every $1 \le s < M$, $M \nmid s w_3$ while $M \mid s w_i$
($i = 0,1,2$), giving $I(s/M) = \{0,1,2\}$. Because
$|I(1/M)| = 3 > \lfloor 4/2 \rfloor$, Lemma~\ref{lem:dichotomy}(3)
excludes Case~B, forcing $M \mid d$. Hence every $s/M$ is Case~A with
$Z_{I(s/M)} = C_I$ and $A = w_0+w_1+w_2+w_3-d \equiv w_3 \pmod M$, so
$\gcd(A, M) = 1$. For the genus, Theorem~\ref{thm:general-r-defect} gives
$g(C_I) = \dim(R_{f_I})_{D - u_0 - u_1 - u_2}$. Since every generator
$\partial_k f_I$ of the Jacobian ideal has reduced degree
$D - u_k > D - u_0 - u_1 - u_2$ (as $u_0, u_1, u_2 \ge 1$), no element of
$(\partial f_I)$ occurs in degree $D - u_0 - u_1 - u_2$, yielding the
stated lattice-point count.

Setting $\ell := M - s \in \{1,\dots,M-1\}$ and substituting
$d - w_0 - w_1 - w_2 = w_3 - A$ into~\eqref{eq:kappa-def} gives
\[
 \kappa(s/M)
 = A + \frac{s(w_3 - A)}{M} - \left\lfloor\frac{s w_3}{M}\right\rfloor
 = \frac{A\ell}{M} + \left\{\frac{s w_3}{M}\right\}.
\]
Because $\gcd(w_3, M) = 1$ and $1 \le s < M$, we have
$0 < \{s w_3/M\} < 1$, while $A \equiv w_3 \pmod M$ and
$\ell \equiv -s \pmod M$ imply $(A\ell + s w_3)/M \in \ZZ$. Hence
$\kappa(s/M)$ is the unique integer in $(A\ell/M,\, A\ell/M + 1)$, which
is $\lceil A\ell/M \rceil$ since $A\ell/M \notin \ZZ$. Thus $\kappa = j$
corresponds to integers $\ell \in \{1,\dots,M-1\}$ with
$(j-1)M/A < \ell \le jM/A$, giving the formula for $n_j$. When $A = 2$,
$\gcd(2, M) = 1$ forces $M$ odd and $n_1 = n_2 = (M-1)/2$. When $A \ge 3$,
we have $2M/A < M$, so $\lfloor 2M/A \rfloor \le M - 1$, and the
inequality $\lfloor 2x \rfloor \ge 2\lfloor x \rfloor$ yields
$n_2 = \lfloor 2M/A \rfloor - \lfloor M/A \rfloor \ge \lfloor M/A \rfloor = n_1$.
\end{proof}

\paragraph{Disclosure of AI use.}
AI assisted with drafting and checking the manuscript.

\end{document}